\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt,headsep=15pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{182F45}
\definecolor{accent}{HTML}{135B61}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,
  pdftitle={Universal Airy Critical Law for Large-Dimensional Sieves, Extremal Finite Tables, and Exponential-Sum Cutoffs},
  pdfsubject={Resolving Brady's Conjecture 1},
  pdfauthor={Shiwei Chen}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\R}{\mathbb R}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Universal Airy Critical Law for\\[3pt]
Large-Dimensional Sieves, Extremal Finite\\[3pt]
Tables, and Exponential-Sum Cutoffs\par}
\vspace{6pt}
{\large Resolving Brady's Conjecture 1\par}
\vspace{12pt}
{\large Shiwei Chen\par}
\smallskip
{\small Nanjing Tech University, Nanjing 211816, China\\
\href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}\quad
\href{https://orcid.org/0009-0001-2523-700X}{ORCID: 0009-0001-2523-700X}\\[4pt]
December 22, 2026}
\end{center}

\begin{abstract}
We determine both optimal sifting functions in the transition region
\(s=2\kappa+t(\kappa/3)^{1/3}\). Under Brady's individual remainder
bounds they tend to \(1-A(t)\) and \(1+A(t)\), where \(A\) is a one-sided
Fourier extremum. Its last plateau point \(t_*<0\) gives the second term
in the sifting limit and proves Brady's Conjecture~1. Under Ford's
unit-coefficient remainder convention we obtain the same expansion for
the \emph{asymptotic positivity threshold}, with \(z\ge z(\kappa,B,t)\).
The two curves concern Brady's convention; the Ford assertion requires
large \(z\).
The same extremum describes a specified cell of a finite table with
prescribed marginals and the cutoff of a space of exponential sums.
Beyond the transition we determine both sieve errors to relative precision
when \(q=s-2\kappa\), \(q/\kappa^{1/3}\to\infty\) and \(q^2/\kappa\to0\).
\end{abstract}

\section*{The three extremal problems}
Write \(\widehat g(\xi)=\int_{\R}g(u)e^{-iu\xi}\,du\).
The common profile and its plateau are
\[
 A(t)=\max\left\{h(0)\ \middle|\
 \begin{array}{l}
 h\text{ real entire},\quad |h(z)|\le1\ (z\ge0),\\
 \supp\mathcal F_u(e^{2iu^3/3}h(u^2))\subset[t,\infty)
 \end{array}\right\},\quad
 t_*=\max\{t:A(t)=1\}.
\]
Consider a product table with failure probabilities \(0<p_i<1\) and
observation costs \(c_i>0\). With \(\bar p_i=\min(p_i,1/2)\) put
\[
 D=2\sum_i c_i\bar p_i,\qquad
 U^3=\sum_i c_i^3\bar p_i(1-\bar p_i)(1-2\bar p_i).
\]
A competing law agrees with the reference on every marginal of total
cost at most \(B\). When \(\max_i c_i=o(U)\) and \(B=D+tU+o(U)\), the
least and greatest probabilities of all successes, divided by the
reference probability, tend to \(1-A(t)\) and \(1+A(t)\). For \(t<t_*\)
one can actually delete this cell. For \(t>t_*\) its mass is forced.
\[
 \boxed{B_*=D+t_*U+o(U),\qquad
 \beta_\kappa=2\kappa+t_*(\kappa/3)^{1/3}+o(\kappa^{1/3}).}
\]
The link between these thresholds is the cost \(\log p/\log z\) of
testing divisibility by a prime \(p\).
\clearpage

\tableofcontents
\paragraph{From polynomials to weights.}
Duality on finite tables supplies minorants and majorants whose
coefficients stay bounded as the number of primes grows. For sharpness
we put each cell's mass on an integer. A pointwise density bound on the
constructed law enforces even the divisors above the level.

\paragraph{From rates to Fourier support.}
For positive rates \(\lambda_j\) put \(D_e=2\sum_j\lambda_j^{-1}\)
and \(L_e^3=2\sum_j\lambda_j^{-3}\). If \(\max_j\lambda_j^{-1}=o(L_e)\),
the endpoint norm on \([0,D_e+tL_e]\) tends to \(A(t)\).
A rational multiplier encodes the rates and their multiplicities.
This proof uses the continuous theorem alone.

\paragraph{Beyond the transition.}
Either optimal sieve error is asymptotic to
\[
 \frac12\exp\left(-\frac{2q^{3/2}}{\sqrt{3\kappa}}\right)
 \quad\text{if}\quad q/\kappa^{1/3}\to\infty,\quad q/\sqrt\kappa\to0 .
\]
The factor \(1/2\) comes from real oscillations with no surviving higher
harmonics. To recover a point from weak convergence we use a step at
the critical scale and a damped residue at the exponentially small scale.
\clearpage

\part{The Airy profile and finite tables}

\section{The continuous extremal problem}\label{sec:airy}
A spectral condition on a bounded function of a real variable will give
an entire function of its square. The main issue in the converse is to
smooth without losing the bound on an unbounded interval.

We use \(\widehat f(\xi)=\int_{\mathbb R} f(x)e^{-ix\xi}\,dx\). Fourier supports of
bounded functions are distributional. Write \(P(u)=2u^3/3\). For real \(t\), let
\(\mathcal H_t\) be the class of real entire functions \(h\) (real on the real axis) such
that
\begin{equation}\label{airy:1}
|h(z)|\le1\quad(z\ge0),\qquad
       F(u)=e^{iP(u)}h(u^2),\qquad \operatorname{supp}\widehat F\subseteq[t,\infty).
\end{equation}
Define
\[
A(t)=\sup_{h\in\mathcal H_t} h(0).
\]
No sign constraint is imposed on \(h\) except when selecting a maximizer at zero.
\begin{theorem}[Airy extremum]\label{thm:airy}

\par\smallskip\noindent\textup{1.}\quad The maximum is attained. In \eqref{airy:1} it
suffices to assume a measurable bounded even real function of \(u\) in place of
\(h(u^2)\). It then has a unique entire representative of the stated form. The classes are
compact in locally uniform convergence for \(t\) in a fixed lower-bounded range, in the
sense made precise below.
\par\smallskip\noindent\textup{2.}\quad \(A(t)\) is continuous and nonincreasing. It is
positive for every finite \(t\). There exists \(t_*\in(-\infty,0)\) such that \(A(t)=1\)
exactly for \(t\le t_*\).
\par\smallskip\noindent\textup{3.}\quad The same \(A(t)\) is obtained as a supremum over
the normalized smooth Airy superpositions
\begin{equation}\label{airy:2}
h(z)=\int_{\mathbb R} g(r)\operatorname{Ai}(r-z)\,dr,\qquad
      g\in\mathcal S(\mathbb R)\text{ real},\quad
      \operatorname{supp}g\subseteq[t+\delta,\infty)
\end{equation}
for some \(\delta>0\) depending on the superposition, with \(\sup_{z\ge0}|h(z)|\le1\).
\par\smallskip\noindent\textup{4.}\quad For each \(t<t_*\) one can take \eqref{airy:2} with
\begin{equation}\label{airy:3}
h(0)=1,\qquad |h(z)|\le1-c\min(z,1)\quad(z\ge0)
\end{equation}
for some \(c>0\). In particular strictness holds uniformly away from zero and with a
one-sided linear margin at zero.

\end{theorem}

\subsection{Analytic representatives and compactness}\label{sub:airy1}

We use the elementary boundary characterization of bounded analytic functions on the upper
half-plane. If a bounded function \(B\) has Fourier support in \([0,\infty)\), its Poisson
integral is analytic with the same bound. One way to see this is to translate the spectrum
by a positive amount by multiplying by \(e^{i\epsilon x}\). On the shifted support the
Poisson multiplier is \(e^{-y\xi}\), so the Cauchy--Riemann equations hold. The multiplier
assertion can first be tested away from zero. The gap removes the low-frequency piece by
associativity of convolution of an \(L^\infty\) function with two \(L^1\) kernels using a
smooth low-frequency cutoff. Then let \(\epsilon\downarrow0\) by dominated convergence.
The converse for continuous boundary values of a bounded analytic function follows by
shifting the contour against transforms of smooth tests supported in the negative
half-line.

Apply this to \(e^{-itu}F(u)\). The extension of \(e^{-iP(u)}F(u)\) to the upper
half-plane is locally bounded up to the boundary and has real boundary values almost
everywhere. Reflection therefore gives an entire function. For example, glue to the
conjugate reflection below. The distributional Cauchy--Riemann equation across the axis
follows by integrating off \(|\operatorname{Im} u|\le\epsilon\) and letting
\(\epsilon\downarrow0\), since the nontangential boundary values agree in local \(L^1\).
The resulting analytic function is even by the assumed symmetry, so its series gives
\(h(u^2)\) for a real entire \(h\). For \(x\in\mathbb R,\ y\ge0\),
\begin{equation}\label{airy:4}
|h((x+iy)^2)|
    \le \exp\!\left(2x^2y-\tfrac23 y^3-ty\right).
\end{equation}
Conversely this bound and reality imply \eqref{airy:1}, by the same contour shift. In
particular all real derivatives of \(F\) are polynomially bounded, by applying the Cauchy
estimates on circles of radius \((1+|x|)^{-2}\) and using reflection.

Bound \eqref{airy:4} and reflection give uniform bounds on compact subsets for \(t\)
bounded below. Thus if \(t_j\to t\) and \(h_j\in\mathcal H_{t_j}\), a subsequence
converges locally uniformly to a member of \(\mathcal H_t\). This proves attainment and
upper semicontinuity. The classes are nested, so \(A\) is nonincreasing.

\subsection{The Airy transform}\label{sub:airy2}

We use the conventional normalization
\[
\operatorname{Ai}(x)=\frac1{2\pi}
    \int_{\mathbb R}\exp(i(y^3/3+xy))\,dy
\]
in the oscillatory sense. A function of the form \eqref{airy:2} is entire and for \(z\) real equals
\begin{equation}\label{airy:5}
h(z)=\frac1{2\pi}\int_{\mathbb R} f(y)e^{i y^3/3-izy}\,dy,\qquad
    f(y)=\int g(r)e^{iry}\,dr.
\end{equation}
This is Schwartz on the real axis by Fourier inversion. Entirety also follows by
integrating the Airy function in \eqref{airy:2} on compact subsets of the \(z\)-plane,
using its exponential decay at positive infinity in a sector. The Fourier support
statement has a useful direct explanation. In \(e^{iP(u)}h(u^2)\) put \(y=u+v\). Then
\[
y^3/3-u^2y+2u^3/3=v^3/3+u v^2.
\]
Testing the Fourier transform against a compactly supported smooth function \(\gamma\) gives
\begin{equation}\label{airy:6}
\int_{\mathbb R}g(r)\int_{\mathbb R}e^{i(v^3/3+rv)}\gamma(r+v^2)\,dv\,dr.
\end{equation}
Indeed first truncate \(v\), use \eqref{airy:5}, insert \(f\), and integrate \(u\) by
Fourier inversion. The original untruncated integral against \(\widehat\gamma\) is
absolutely convergent since \(f\) is Schwartz. On the right only bounded \(v\) and bounded
\(r\) occur because \(r\) is bounded below. This proves the assertion. In particular any
such superposition with \(g\ge0\) supported sufficiently far to the right and
\(g\not\equiv0\) gives \(h(0)>0\) and may be normalized, establishing \(A(t)>0\).

The inverse Airy transform has the same support constraint. For \(h\in\mathcal H_t\),
define the tempered distribution
\begin{equation}\label{airy:7}
f(y)= e^{-iy^3/3}\int_{\mathbb R}h(z)e^{iyz}\,dz.
\end{equation}
Indeed \(h\) is bounded on the whole real axis by \eqref{airy:4} at \(x=0\) and \eqref{airy:1}. Then
\begin{equation}\label{airy:8}
\operatorname{supp}\widehat f\subseteq[t,\infty).
\end{equation}

Here is a contour proof, including the growth needed for a distributional boundary. For
\(y=a+ib,\ b>0\), \eqref{airy:7} is absolutely convergent, defines an analytic function,
and extends the formula in the distributional sense described below. Move the
\(z\)-contour to the horizontal line \(\operatorname{Im}z=2ab\). This is valid by
\eqref{airy:4}, since for any fixed bounded range of imaginary parts the right tail of
\(h\) grows at most like \(\exp(O(\sqrt{\operatorname{Re}z}))\) and the left tail decays
like \(\exp(-\Omega(|\operatorname{Re}z|^{3/2}))\). On that line write \(z=(r+i\ell)^2\)
with \(\ell\ge0,\ r\ell=ab\). The bound for the modulus of the entire integrand simplifies
to
\begin{equation}\label{airy:9}
\boxed{\quad
    \exp\!\left(-b(r-a)^2-\frac{(\ell-b)^2(2\ell+b)}3-t\ell\right).
       \quad}
\end{equation}
This follows by adding the exponent in \eqref{airy:4}, \(-b(r^2-\ell^2)-2ar\ell\), and
\(a^2 b-b^3/3\), then using \(r\ell=ab\). The length element on this horizontal line is
bounded by \(2|r|\,|dr|+2\ell\,|d\ell|\), with \(r,\ell\) monotone on the two
corresponding ranges. At \(a=0\) use the two real half-lines separately.

For \(b\ge1\), complete a square in \(\ell-b\) in \eqref{airy:9}. The cost of the linear
term beyond \(-tb\) is at most \(C t^2/b\). The two Gaussian integrals give
\[
|f(a+ib)|\le C_t(1+|a|+b)^C e^{-tb}\quad(b\ge1).
\]
For \(0<b\le1\), use the cubic decay for large \(\ell\) and the Gaussian in \(r-a\), to
get \(C_t(1+|a|+1/b)^C\). These bounds imply convergence to a tempered boundary value.
Explicitly, pair with any Schwartz function of \(a\) and expand the pairing in \(b\) by
Taylor's formula with integral remainder from \(b=1\). An \(m\)-th derivative in \(b\) may
be integrated by parts \(m\) times onto the test function in \(a\) by analyticity. Thus
its pairing is \(O(b^{-C})\) with the same exponent \(C\) for every \(m\), and with a
continuous Schwartz seminorm depending on \(m\). Taking \(m>C+1\) gives an integrable
remainder to zero. On compactly supported tests the boundary agrees with \eqref{airy:7},
by first taking the limit of the transform of \(h(z)e^{-bz}\), then multiplying by
\(e^{-iy^3/3}\) on the compact set. This identifies the tempered limit.

For a smooth compactly supported test \(\gamma\) on \((-\infty,t)\), shift the contour of
\(f(y)\widehat\gamma(y)\) from any positive height to a height tending to infinity. The
transformed test decays faster than any power along each horizontal line, with vertical
growth at most a polynomial times \(\exp(b\max\operatorname{supp}\gamma)\), by integration
by parts. The bound just proved makes the pairing zero. Passing to the boundary gives
\eqref{airy:8}.

\subsection{Approximation preserving the global bound}\label{sub:airy3}

For \(h\in\mathcal H_t\) let \(k_\epsilon\ge0\) be a smooth probability density supported
on \([\epsilon,2\epsilon]\). Replacing \(h\) by \(h*k_\epsilon\) multiplies \(f\) in
\eqref{airy:7} by \(K_\epsilon(y)=\int k_\epsilon(r)e^{iyr}\,dr\). Thus
\(f_1=fK_\epsilon\) has Fourier support in \([t+\epsilon,\infty)\). On \(z\ge2\epsilon\),
\(|(h*k_\epsilon)(z)|\le1\), and on \(0\le z\le2\epsilon\) it is at most \(1+o(1)\). The
convergence to \(h\) is locally \(C^1\) on the real line.

We still need to smooth the distribution \(f_1\). Take an even nonnegative smooth
probability density \(\rho_\delta\) supported on \([-\delta,\delta]\), and replace \(f_1\)
by \(f_2=\rho_\delta*f_1\). This is Schwartz, since \(f\) is tempered and \(K_\epsilon\)
is Schwartz. For example bound each derivative at \(y\) by a Schwartz seminorm of
\(K_\epsilon(x)\rho_\delta^{(j)}(y-x)\) in \(x\). The support of \(\widehat f_2\) stays in
\([t+\epsilon,\infty)\) by multiplication. The conjugate symmetry of \(f\) is preserved.
Therefore \eqref{airy:5} with \(f_2\) gives a function of the form \eqref{airy:2}, with
\(g=\widehat f_2/(2\pi)\) real.

To check a uniform bound for this second smoothing, for real \(v\) let \(k_{\epsilon,v}\)
have transform \(K_\epsilon(y)e^{ivy^2}\) in the positive-sign convention. Inverting the
cubic phase after convolution gives exactly
\begin{equation}\label{airy:10}
h_2(z)=\int \rho_\delta(v)e^{iv^3/3-ivz}
    (h*k_{\epsilon,v})(z-v^2)\,dv.
\end{equation}
This is the expansion of \((y+v)^3/3\) after changing variables. All distributional
pairings are against Schwartz functions. For fixed \(\epsilon\), \(k_{\epsilon,v}\to
k_\epsilon\) in the Schwartz topology as \(v\to0\), and translations by \(v^2\) do as
well. Since \(h\) is bounded on \(\mathbb R\), \eqref{airy:10} differs uniformly in real
\(z\) from
\[
(h*k_\epsilon)(z)\int\rho_\delta(v)e^{iv^3/3-ivz}\,dv
\]
by \(o_{\delta\to0}(1)\). The integral factor has modulus at most one and tends to one
locally in \(C^1\). The error also tends to zero locally in \(C^1\), by differentiating
\eqref{airy:10}, placing derivatives on the convolution kernel. Taking first small
\(\epsilon\) and then small \(\delta\) gives superpositions bounded by \(1+o(1)\) on the
positive ray, with values at zero converging to \(h(0)\). Rescale to unit bound. This
proves assertion 3. It also proves right continuity of \(A\). Monotonicity and upper
semicontinuity give left continuity.

\subsection{The plateau and its strict version}\label{sub:airy4}

The set \(A(t)=1\) is nonempty. One direct example is a fixed smooth superposition as in
\eqref{airy:2} with positive value at zero. Its absolute value has a positive maximum on
the entire real axis, by Schwartz decay. Translate a maximum to zero and choose the sign
and normalization. A translation of \(h(z)\) changes the support endpoint of \(g\) by a
finite shift, so this gives a finite \(t\) with \(A(t)=1\).

On the other hand \(A(0)<1\). If \(h(0)=1\) in \(\mathcal H_0\), \(F\) is a bounded
analytic contraction in the upper half-plane with \(F(0)=1\) and \(F'(0)=0\). For a
nonconstant such function the positive harmonic function \(1-\operatorname{Re} F\) is
bounded below at \(iy\) by a positive constant times \(y\) as \(y\downarrow0\), by the
Poisson integral over any interval of boundary values with positive real deficit. This
contradicts the derivative. The constant \(F=1\) would violate reality and evenness of
\(h(u^2)\). Compactness and continuity give a finite \(t_*<0\) with the claimed plateau.

For strictness take \(t<t_*\), \(h\in\mathcal H_{t_*}\), \(h(0)=1\). Fix \(t<s_1<s_2<t_*\)
and a nonzero function \(g_0\ge0\) smooth and supported in \([s_1,s_2]\). Let \(h_0\) be
its superposition \eqref{airy:2}. For large positive \(R\), \(h_0(-R)>0\), and
\begin{equation}\label{airy:11}
\eta_R=\frac{h(-R)}{h_0(-R)}
    =O\!\left(R^{1/4}e^{-(t_*-s_2)\sqrt R}\right).
\end{equation}
Indeed use \eqref{airy:4} on the imaginary axis and the positive-argument asymptotic of
the Airy function \cite{Airy}, uniformly on the fixed support of \(g_0\). The latter lower
estimate also follows by shifting the Airy contour to height \(\sqrt{R+r}\) and rescaling
the Gaussian. Put
\[
h_1(z)=\frac{h(z)-\eta_R h_0(z)}
    {(1-\eta_R h_0(0))(1+z/R)} .
\]
The pole at \(-R\) is removable. The corresponding \(e^{-is_1 u+iP(u)}h_1(u^2)\) is
bounded in the upper half-plane, since the numerator gives a bounded function there after
multiplication by the phase, and the only upper pole at \(i\sqrt R\) cancels. Thus its
Fourier support has the required lower endpoint \(s_1\).

For \(z\ge0\) the normalized numerator, before division by \(1+z/R\), is bounded in
modulus by \(1+C|\eta_R|\min(z,1)\). For \(z\le1\) subtract \(h(z)\) and use the vanishing
of the difference at zero and bounded derivatives on that interval. For \(z\ge1\) use
boundedness. By \eqref{airy:11} this proves \eqref{airy:3} for \(h_1\), for all
sufficiently large fixed \(R\), with some positive constant depending on \(R\). In
particular \(h_1'(0)<0\).

Apply the two smoothings in Section~\ref{sub:airy3} to \(h_1\) and divide by the new value
at zero. The strict bound persists with a smaller positive constant. On a small fixed
neighborhood of zero this follows by local \(C^1\) convergence, positivity there and the
strict derivative. Outside that neighborhood the gap is uniform, and convolution with
\(k_\epsilon\) followed by the uniform estimate \eqref{airy:10} preserves it for small
enough parameters. The resulting superposition has support separated from \(t\) and
satisfies \eqref{airy:3}. This proves assertion 4 and completes the proof of
Theorem~\ref{thm:airy}. \qed

\section{The Fourier constraint for a single word}\label{sec:word}
The objective is a single designated word under exact low-cost marginal observations.
Passing to a continuum of frequencies loses a point of measure zero. We recover that point
by an additional step-function probe with a genuine boundary term. This argument gives the
difficult direction of the universal critical profile.

\subsection{Statement and normalization}\label{sub:word1}

\begin{theorem}[A single word]\label{thm:word}
For finite, arbitrarily varying Bernoulli product references \(\pi\), take positive costs
\(c_i\), failure probabilities \(0<p_i<1\), and put
\[
b=\max c_i,\qquad \bar p_i=\min(p_i,1/2),\qquad
  D=2\sum_i c_i\bar p_i,\qquad U^3=\sum_i c_i^3\bar p_i(1-\bar p_i)(1-2\bar p_i).
\]
Let \(\mu\) be any probability law with exactly the reference marginals on all subsets of
cost at most \(B\). Suppose
\[
U/b\to\infty,\qquad (B-D)/U\to t\in\mathbb R .
\]
Here \(0\) denotes the all-success word. Then every subsequential limit of
\(\mu(0)/\pi(0)-1\) is \(h(0)\) for some \(h\in\mathcal H_t\) of Section~\ref{sec:airy}.
In particular
\begin{equation}\label{word:1}
\limsup \big|\mu(0)/\pi(0)-1\big|\le A(t).
\end{equation}
\end{theorem}

\noindent\emph{Proof.} Divide all costs and the budget by \(b\). Condition on success at
all sites with \(p_i\ge1/2\), reserving their total cost. This is permissible for large
indices since the remaining \(D\) is at least \(2U^3\). Those sites have the prescribed
product marginal and the conditional law on the remaining ones matches at every remaining
allowable cost. The target ratio is unchanged. Thus assume \(c_i\le1,\ p_i<1/2,\
U\to\infty\) and write
\[
v_i=p_i(1-p_i),\quad d_i=c_i(1-2p_i),\quad
 \lambda=\sum c_i p_i,\quad \sigma^2=\sum v_i c_i^2,\quad L=\sigma/U,\quad a=\pi(0).
\]
In particular \(L\ge\sqrt U\to\infty\). Write \(N=\sum X_i,\ Y=\sum c_i X_i,\ Z=\sum d_i
X_i\), with \(X_i\) failure indicators. Write \(A\) for an exact failure set, \(m=|A|\).
Use the cost transform \(P_f\) defined below, the expectation \(\mathbb E=\mathbb E_\pi\),
and the real deviations \(w_A=\mu(A)/\pi(A)-1\).

Here are the transform and the identities used throughout the proof. For a subset \(S\),
abbreviate its cost by \(c(S)\). Set
\[
P_f(X)=a\sum_S f(c(S))\prod_{i\in S}\frac{p_i-X_i}{1-p_i}.
\]
Only sets in the cost support of \(f\) occur. Put \(X_J=\prod_{i\in J} X_i\), \(\Delta_i
f(y)=f(y+c_i)-f(y)\), and \(Y_{-J}=\sum_{i\notin J}c_i X_i\). Then
\begin{equation}\label{word:T}
\begin{aligned}
 a^{-1}\mathbb E_\pi X_J |P_f|^2
   &=\prod_{i\in J}v_i\cdot\mathbb E_\pi
    \left|\left(\prod_{i\in J}\Delta_i\right)f(Y_{-J})\right|^2,\\
 P_f(A)&=\prod_{i\in A}(1-p_i)
    \sum_{S\subseteq A}(-1)^{|S|}\mathbb E_\pi f(Y_{-A}+c(S)).
 \end{aligned}
\end{equation}
In the first identity, setting \(X_i=1\) on \(J\) supplies the finite differences up to a
sign. On all other sites the centered factors are orthogonal with squared norms
\(p_i/(1-p_i)\), which produces the product expectation. The second identity follows by
grouping terms at a specified word. In particular the map is an isometry up to \(\sqrt
a\), and \(P_f(\varnothing)=\mathbb E_\pi f(Y)\).

\subsection{Bounded deviations suffice on the relevant patterns}\label{sub:word2}

Consider the region
\[
\mathcal E=\{N\le\sigma^2/\sqrt U,\quad Z\le\sqrt{\sigma U}\}.
\]
On it
\begin{equation}\label{word:2}
-1\le w_A\le 1+o(1)
\end{equation}
uniformly. Indeed \(B-c(A)=2\lambda_{-A}-Z(A)+(t+o(1))U\), where \(\lambda_{-A}=\mathbb E
Y_{-A}\) and the complementary variance is at least \(\sigma^2-m/4\). The probability
\[
q_A=\Pr_\pi\{Y_{-A}\le (B-c(A))/2\}
\]
is \(1/2+o(1)\) by the bounded-summand normal approximation, since \(Z(A)=o(\sigma)\) and
\(U=o(\sigma)\). The cutoff is positive for large indices. The individual square
\(X_A(P^{(-A)}_{1_{\{y\le (B-c(A))/2\}}}/q_A)^2\) has value one at \(A\), is nonnegative
everywhere, costs at most \(B\), and has expectation \(\pi(A)/q_A\). This proves
\eqref{word:2}, including at the empty set.

For a function \(g:\mathbb R\to\mathbb R\) write \(G=P_{g((\,\cdot-\lambda)/U)}\). We use two kinds of test.

\par\smallskip\noindent\(\bullet\)\quad A real \(g\in C_c^\infty((-\infty,t/2))\).
Occasionally replace it by \(g_n=g*T_n\), where \(T_n\) is the distribution of a variable
with density \(T_0\), divided by \(U\) on the spatial axis. This changes the support by at
most \(1/U\). The transforms have the additional multiplier \(D_0(u/U)\), of modulus at
most one and converging uniformly to one on compact sets.
\par\smallskip\noindent\(\bullet\)\quad A smooth real step \(h(x)=\int_x^\infty k(r)\,dr\)
with \(k\in C_c^\infty((-\infty,t/2))\), \(\int k=1\). Write
\(H=P_{h((\,\cdot-\lambda)/U)}\).

Here \(T_0\) is the mixture of the triangular probability densities
\(c_i^{-1}(1-|x|/c_i)_+\) with weights \(v_i c_i^2/\sigma^2\), and \(D_0\) its Fourier
transform. Use also an even smooth cutoff \(\chi\) valued in \([0,1]\), equal to one on
\([-1/8,1/8]\) and zero outside \([-1/4,1/4]\).

All the tests vanish in cost above \(\lambda+(t/2-\epsilon)U\) for some fixed
\(\epsilon>0\) once the test functions are fixed, for sufficiently large indices.
Consequently the expectation under \(\mu\) of every product of two such tests is correct,
even after multiplication by any single bit. For every such test \(V\), including the
step, we have under either probability
\begin{equation}\label{word:3}
\mathbb E NV^2\ll a L,\qquad \mathbb E ZV^2\ll a U/L .
\end{equation}
Indeed the difference in the \(i\)-th coordinate of the input to the transform is
\(O(c_i/U)\), supported on an interval of length \(O(U)\) near \(\lambda\), which has
product probability \(O(U/\sigma)\). Apply \eqref{word:T} with one index. Summation gives
\eqref{word:3} since \(\sum v_i c_i^2=\sigma^2\), \(\sum v_i c_i^2 d_i=U^3\). This
concerns the derivative of the input, so the noncompact left tail of the step causes no
problem.

Put \(d_A'=w_A1_{\mathcal E}(A)\). By \eqref{word:3}, for each test \(V\) the contribution
of \(\mathcal E^c\) to its squared norm under either law is at most
\[
O\big(a L\sqrt U/\sigma^2+a U/(L\sqrt{\sigma U})\big)=o(a/L).
\]
For any two of the tests \(G,H\), Cauchy--Schwarz and the matched expectation give
\begin{equation}\label{word:4}
\frac L a\,\mathbb E_\pi[d'_A G(A) H(A)]=o(1).
\end{equation}
Throughout \eqref{word:4} the normalization is \(L/a\) even when one test is a step. The
use of the first moments of \(N,Z\) against both squared tests is what justifies this
precision.

\subsection{Frequency variables and the two diagonals}\label{sub:word3}

Define
\[
\xi_u(A)=\sqrt{\pi(A)/a}\ P_{\exp(iu(\,\cdot-\lambda)/U)}(A),
    \quad
  K_n(u,v)=\sum_A d'_A\,\xi_u(A)\xi_v(A).
\]
This is a bilinear product, with no conjugation. Applying \eqref{word:T} one site at a time gives
\[
|\xi_u(A)|^2=\nu_u(A),\qquad
    \nu_u=\bigotimes_i\operatorname{Bernoulli}(q_i(u)),\qquad
    q_i(u)=4v_i\sin^2(c_i u/(2U)).
\]
Consider the two real even functions
\[
\alpha_n(u)=\sum_A d'_A(-1)^{|A|}\nu_u(A),\qquad
       \beta_n(u)=\sum_A d'_A\nu_u(A).
\]
Along any subsequence on which \(w_\varnothing\to d\), pass to a further subsequence with
weak-star limits \(\alpha,\beta\) in \(L^\infty(\mathbb R)\). They are real, even and
bounded in modulus by one, by \eqref{word:2}.

We claim that on compact frequency sets, in distributions,
\begin{equation}\label{word:5}
\frac L{\sqrt{2\pi}}K_n(u,v)\ \longrightarrow\
    F(u)\delta(v-u)+\beta(u)\delta(v+u),\qquad
    F(u)=e^{2iu^3/3}\alpha(u).
\end{equation}
Here and below \(n\) indexes the finite systems. No convergence of their individual coordinates is assumed.

For \(a_1=|u|,a_2=|v|\) in a fixed compact interval, the total absolute product without \(d'_A\) is
\[
J(u,v)=\sum_A|\xi_u(A)\xi_v(A)|
      =\prod_i\cos(\theta_i(a_1)-\theta_i(a_2)),\qquad
  \theta_i(x)=\arcsin(2\sqrt{v_i}\sin(c_i x/(2U))).
\]
The derivative of \(\theta_i(x)\) is \(\sqrt{v_i}c_i U^{-1}(1+O(U^{-2}))\) uniformly
there. Thus \(J\le e^{-cL^2(a_1-a_2)^2}\), and if \(a_2-a_1=z/L\) for bounded \(z\), then
\(J=e^{-z^2/2}(1+o(1))\). To obtain the latter statement, use \(\log\cos
x=-x^2/2+O(x^4)\). The maximum single angle difference is \(O(1/\sigma)\).

Assume now \(a_1,a_2\) bounded away from zero and \(z\) bounded. Under the probability
measure with weights \(|\xi_u(A)\xi_v(A)|/J\), the bits are independent with probabilities
\[
p_i'=\frac{\sin\theta_i(a_1)\sin\theta_i(a_2)}
    {\cos(\theta_i(a_1)-\theta_i(a_2))}.
\]
Its total variation distance to \(\nu_x\), \(x=(a_1+a_2)/2\), tends to zero uniformly. Indeed
\[
|p_i'-q_i(x)|\le C v_i c_i^2 U^{-2}(a_1-a_2)^2,\qquad
       q_i(x)\asymp v_i c_i^2 U^{-2}.
\]
These follow by the product formula for sines about the midpoint and the cosine
denominator. The sum of \((p_i'-q_i(x))^2/(q_i(x)(1-q_i(x)))\) is
\(O(L^2(a_1-a_2)^4)=o(1)\). The product chi-square bound and Cauchy--Schwarz prove the
assertion.

Under \(\nu_x\), \(Z/U=x^2+o_{\mathbb P}(1)\). Indeed \(\mathbb E_{\nu_x} Z=U
x^2(1+O(U^{-2}))\) and \(\operatorname{Var}_{\nu_x} Z\le\mathbb E_{\nu_x}Z\). Under the
normalized absolute product law the same convergence follows. The uniform phase expansion
gives, for \(u\ne0\)
\begin{equation}\label{word:6}
\arg\xi_u(A)= -\operatorname{sgn}(u)\pi |A|/2+
    \frac{u Z(A)}{2U}-\frac{u^3}{6}+o_{\mathbb P}(1).
\end{equation}
For the expansion, a present site contributes the phase of \(1-e^{iw}\), equal to
\(-\operatorname{sgn}(w)\pi/2+w/2\) for small nonzero \(w=c_i u/U\). An absent site
contributes the phase of \(1-p_i+p_i e^{iw}\), equal to
\[
p_i w-\tfrac16 v_i(1-2p_i)w^3+O\big(v_i(1-2p_i)|w|^5\big).
\]
Uniformity follows from the identity
\[
 \frac{d}{dw}\arg(1-p_i+p_i e^{iw})-p_i
 =-\frac{2v_i(1-2p_i)\sin^2(w/2)}{1-4v_i\sin^2(w/2)} .
\]
Summing and subtracting the centering phase gives \eqref{word:6}.
\par The deleted part of the third cumulant is at most \(Z(A)/4=O_{\mathbb P}(U)\). The
fifth-order error is \(O(U^{-2})\) for bounded \(u\). Hence the phases of the two factors
sum, modulo \(2\pi\), to \(\pi|A|+2\operatorname{sgn}(u)x^3/3+o_{\mathbb P}(1)\) for the
same signs, and \(o_{\mathbb P}(1)\) for opposite signs. In particular for the same signs
the normalized kernel equals \(e^{2i\operatorname{sgn}(u)x^3/3}\alpha_n(x)+o(1)\), and for
opposite signs it equals \(\beta_n(x)+o(1)\). The absolute bound \eqref{word:2} permits
replacing the normalized product law by \(\nu_x\) and the phases by their limits.

In each quadrant change variables to \(x=(a_1+a_2)/2,\ z=L(a_2-a_1)\). The Jacobian is
\(1/L\). Use the Gaussian bound to truncate \(z\), then weak-star convergence in \(x\).
The region \(x\le\epsilon\) has total scaled integral \(O(\epsilon)\) on compact sets by
the Gaussian bound. This proves \eqref{word:5} with the stated factor.

\subsection{Application to compactly supported probes}\label{sub:word4}

We detail why \eqref{word:5} can be tested against the Fourier transforms in
\eqref{word:4}, with no implicit interchange at distant resonances. For a compactly
supported probe \(g\) the transformed vector is
\[
\sqrt{\pi(A)/a}\,G(A)=(2\pi)^{-1}\int \widehat g(u)\xi_u(A)\,du .
\]
With the optional smoothing include \(D_0(u/U)\). Cut the integrand by the smooth
multiplier \(\chi(u/U)\) defined above. The inverse transform of the discarded scalar
multiplier times \(\widehat g\) is at most \(C_j U^{-j}(1+|x|)^{-2}\) for any fixed \(j\),
by two integrations by parts and rapid decay. The optional smoothing is a convolution by a
probability on \([-1/U,1/U]\), which preserves this estimate with a changed constant. Thus
the discarded vector has squared norm \(O_j(U^{-2j}/L)\) by \eqref{word:T} and
concentration on intervals of size \(U\). The whole compact probe has squared norm
\(O(1/L)\). Cauchy--Schwarz handles any discarded term when both probes are compact.

On the retained range the same angle derivative is comparable to its value at zero and
gives \(|K_n(u,v)|\le C\exp(-cL^2(|u|-|v|)^2)\). After scaling by \(L\), the integrals
outside any fixed large square tend uniformly to zero as the square grows, by rapid decay.
This proves that \eqref{word:5} applies to compact probes in \eqref{word:4}. We obtain for
all real \(g,h\in C_c^\infty((-\infty,t/2))\)
\begin{equation}\label{word:7}
\int_{\mathbb R}\widehat g(u)\big[\widehat h(u)F(u)
    +\widehat h(-u)\beta(u)\big]\,du=0.
\end{equation}
Equivalently, as distributions on the open quadrant \(x,y<t/2\),
\begin{equation}\label{word:8}
\widehat F(x+y)+\widehat\beta(x-y)=0.
\end{equation}
Indeed \eqref{word:7} specifies \eqref{word:8} on all tensor product tests, which
determine a distribution by density. Under \(s=x+y,\ r=x-y\) the region is \(s<t-|r|\).
Differentiating in \(r\) on small rectangles shows that \(\widehat\beta\) is constant on
the entire real line, since every \(r\) occurs. A constant Fourier transform of a bounded
function must be zero, since its inverse is a multiple of the point mass at zero. Thus
\(\beta=0\), and \eqref{word:8} gives \(\operatorname{supp}\widehat
F\subseteq[t,\infty)\).

By Section~\ref{sub:airy1} there exists \(h_*\in\mathcal H_t\) with \(\alpha(u)=h_*(u^2)\)
almost everywhere. In particular \(F\) has an entire representative. To prove that
\(h_*(0)=d\), we must still recover the value at a single point.

\subsection{A step recovers the missing point}\label{sub:word5}

Take a real compact probe \(g\) as before with \(\widehat g(0)\ne0\), and smooth it by
\(T_n\). For \(H\) take the step of Section~\ref{sub:word2}. Distributionally its scalar
Fourier transform is
\[
\widehat h(v)=\pi\delta_0(v)+i\widehat k(v)\operatorname{pv}(1/v).
\]
Indeed \(h\) is the convolution of the negative-half-line indicator with \(k\). The
constant \(1/2\) yields the vector \(\tfrac12 1_{\{A=\varnothing\}}\), because \(P_1\) is
the no-failure indicator with the transform used here. Also
\begin{equation}\label{word:9}
L G(\varnothing)\to\widehat g(0)/\sqrt{2\pi}.
\end{equation}
This follows by the bounded-summand Berry--Esseen estimate applied to
\(g_n((Y-\lambda)/U)\), of uniformly bounded variation. The error \(O(1/\sigma)\) becomes
\(O(1/U)\) after scaling by \(L\). The rescaled normal integral tends to the displayed
value. Likewise \(H(\varnothing)=1/2+o(1)\).

We justify the principal-value limit in \eqref{word:4} with these probes. The entire
contribution from \(A=\varnothing\) to the \emph{nonconstant} step term after scaling is
\(L d'_\varnothing G(\varnothing)(H(\varnothing)-1/2)=o(1)\). We may therefore sum only
over \(N>0\) for this term. On compact frequency sets bounded away from both axes deletion
of the empty pattern changes nothing in \eqref{word:5}, since
\(\nu_u(\varnothing)\le\exp(-cL^2 u^2)\) there.

First discard the part of the step with \(1-\chi(v/U)\). The scalar inverse transform has
the same estimate \(C_j U^{-j}(1+|x|)^{-2}\) as above, since the singularity is cut away.
This costs \(o(1)\) after scaling by \(L\), by the norm of the compact probe. To bound all
large \(u\), even at exact resonances, put
\[
r(u)=\left(\sum_i q_i(u)\right)^{1/2},\quad
 J_+(u,v)=\sum_{A\ne\varnothing}|\xi_u(A)\xi_v(A)|.
\]
The triangular mixture has precisely \(D_0(u/U)=r(u)^2/(L^2u^2)\), continuously
interpreted at zero. We have \(r(u)\le L|u|\). The product of the one-coordinate
affinities is at most \(\exp[-(r(u)-r(v))^2/2]\) by the squared distance of the vectors
with entries \(\sqrt{q_i}\). Cauchy--Schwarz also gives \(J_+\le\min(1,r(v))\). On
\(0<v\le U/4\) we have \(r(v)\asymp Lv\) and \(r'(v)\asymp L\) by differentiating its
square. Take the geometric mean of the two bounds. Substitution \(y=r(v)\), \(z=r(u)\)
gives
\[
\int_0^{U/4}J_+(u,v)\frac{dv}{v}
 \ll\int_0^\infty e^{-(z-y)^2/4}\min(1,y)^{1/2}\frac{dy}{y}
 \ll \frac1{1+z}.
\]
For \(z>2\) split at \(z/2\), and for \(z\le2\) use integrability at zero. Consequently
\[
LD_0(u/U)\int_0^{U/4}J_+(u,v)\frac{dv}{v}
 \ll\frac{r(u)^2}{L u^2(1+r(u))}\le |u|^{-1}.
\]
This proves uniform tail control by \(\int_{|u|>R}|\widehat g(u)|\,du/|u|\) and justifies
dropping \(|u|\ge U/4\). No power bound on \(L\) in terms of \(U\) is required.

It remains to justify passage at zero for \(|u|,|v|\le U/4\). Pair the positive and
negative halves of each Fourier integral, since all probes are real. For \(u,v>0\) the
compact factor is a real part of \(\widehat g(u)D_0(u/U)\xi_u\). The step factor is a
signed imaginary part of \(\widehat k(v)\xi_v\) divided by \(v\). The imaginary parts of
the transforms of the two real scalar functions are \(O(u)\) and \(O(v)\) near zero.
Separating even and odd cardinalities using \eqref{word:6} bounds the absolute sum over
\(N>0\) of the paired integrands by
\begin{equation}\label{word:10}
C_j(1+u)^{-j}(1+v)^{-j}\,e^{-c L^2(u-v)^2}\,
 \frac{(u+v)uv+v^3+v+(u^3+u)\min(1,L^2uv)}{v}.
\end{equation}
Indeed the phase error after the parity term is at most \(C(u Z/U+u^3)\). The affinity
weighted by \(Z/U\) is at most \(Cuv e^{-cL^2(u-v)^2}\), and the affinity on nonempty
patterns is bounded by \(C\min(1,L^2uv)e^{-cL^2(u-v)^2}\). This proves \eqref{word:10},
with the linear contributions from the imaginary parts just described.

After multiplication by \(L\), \eqref{word:10} has uniformly small tails at infinity by
rapid decay and the integral bound below. The same integral on \(\min(u,v)\le\epsilon\) is
\(O(\epsilon)+o_{L\to\infty}(1)\) for fixed \(0<\epsilon<1\). To see this first integrate
on \(u\le2\epsilon\), using
\[
\int_0^\infty e^{-cL^2(u-v)^2}\min(1,L^2uv)\frac{dv}{v}
    \ll (1+Lu)^{-1}.
\]
The terms with \(u+u^3\) cost at most \(C L\int_0^{2\epsilon}(u+u^3)/(1+Lu)\,du\). All
other terms are Gaussian convolutions of polynomials with integrable weights. The part
\(u>2\epsilon,\ v\le\epsilon\) tends to zero by the Gaussian tail, using
\(\min(1,L^2uv)\le L^2uv\). This proves the principal-value passage, by first staying on
compact sets away from the axes and then removing symmetric cutoffs. Formula
\eqref{word:5} there follows with smooth cutoffs. Sharp ones can also be obtained by the
Gaussian bounds.

As \(\beta=0\), the limit of \eqref{word:4}, multiplied by \((2\pi)^{3/2}\), is thus
\begin{equation}\label{word:11}
0=\pi d\,\widehat g(0)
    +\operatorname{pv}\int_{\mathbb R}
    \widehat g(u)\,i\widehat k(u)F(u)\,\frac{du}{u}.
\end{equation}
In particular \eqref{word:9} supplies the constant in front of \(d\). An identical
equation holds with \(F(0)\) in place of \(d\), without taking a limit. In fact
\(F\widehat g\) is Schwartz by Section~\ref{sub:airy1}, and its Fourier transform is
supported on \([t-\max\operatorname{supp}g,\infty)\), since the Fourier transform of
\(\widehat g\) is \(2\pi g(-\,\cdot\,)\). This support is disjoint from that of the step
\(h\). Pairing \(F\widehat g\) with \(\widehat h\) gives zero, exactly the same expression
as \eqref{word:11} with \(F(0)\).

Subtracting proves \(d=F(0)=h_*(0)\). This proves \eqref{word:1}, including the individual
word and without any symmetry assumption on the competing law. \qed

\section{Exact realization and deletion}\label{sec:table}
The one-sided Fourier condition of Section~\ref{sec:word} is sufficient as well as
necessary. The converse argument below preserves every prescribed marginal \emph{exactly}.
It also works for the strict finite event of deleting one word. Relative convergence to
zero on its own would be insufficient for deletion.

\subsection{Statement}\label{sub:table1}

A finite reference law \(\pi\) has independent failure bits, of probabilities \(0<p_i<1\)
and arbitrary costs \(c_i>0\). Costs of sets add. A law \(\mu\) is admissible at \(B\ge0\)
if it agrees with \(\pi\) on the full marginal of every set of cost at most \(B\).
Identify a word with its failure set. Let \(a=\pi(\varnothing)\),
\[
m(B)=\min_\mu\frac{\mu(\varnothing)}a,\qquad
 M(B)=\max_\mu\frac{\mu(\varnothing)}a,\qquad
 B_*=\min\{B:m(B)>0\}.
\]
All extrema here are attained, by finite-dimensional compactness and finiteness of the subset costs. Put
\[
b=\max c_i,\qquad \bar p_i=\min(p_i,1/2),\qquad
 D=2\sum_i c_i\bar p_i,\qquad
 U^3=\sum_i c_i^3\bar p_i(1-\bar p_i)(1-2\bar p_i).
\]
Let \(A(t)\) be the maximum of \(h(0)\) over the real entire functions satisfying
\[
|h(z)|\le1\ \ (z\ge0),\qquad
  \operatorname{supp}\mathcal F_u[e^{2iu^3/3}h(u^2)]\subseteq[t,\infty),
 \qquad t_*=\max\{s:A(s)=1\}.
\]
The transform convention is \(\mathcal F f(\xi)=\int f(y)e^{-i\xi y}\,dy\). By
Section~\ref{sec:airy}, \(A\) is continuous, positive, nonincreasing, and
\(-\infty<t_*<0\).

\begin{theorem}[Finite tables and exact deletion]\label{thm:tables}
For every sequence with \(U/b\to\infty\) and \((B-D)/U\to t\in\mathbb R\),
\begin{equation}\label{table:1}
\boxed{\qquad m(B)\longrightarrow1-A(t),\qquad
    M(B)\longrightarrow1+A(t).\qquad}
\end{equation}
Even if one adds \(0\le\mu\le2\pi\) to the constraints, the same limits hold. If
\(t<t_*\), for all sufficiently large indices one can take \(\mu(\varnothing)=0\) exactly,
with that same domination. It follows, with no assumption on \(B\), that as
\(U/b\to\infty\)
\begin{equation}\label{table:2}
\boxed{B_*=D+t_*U+o(U).}
\end{equation}
All assertions with bounded scaled level in \eqref{table:1} are uniform on compact sets of
levels, by continuity and subsequences. \end{theorem}
The arrays need no common lattice or positive lower bounds on the costs or probabilities.
This includes a mixture with arbitrarily many sites of bias above one half. A finite
alphabet with a designated letter at each coordinate gives the identical problem by taking
failure bits, then independently resampling each failed letter according to its
conditional reference law.

\subsection{An exact signed perturbation}\label{sub:table2}

\noindent\emph{Proof of Theorem~\ref{thm:tables}.} The outer bounds of \eqref{table:1}
follow from Section~\ref{sec:word}, with boundedness of the target ratios supplied by
\eqref{word:2}. To attain the opposite bounds, take any smooth superposition of
\eqref{airy:2} with \(\sup_{z\ge0}|h(z)|\le1\). Write
\[
f(y)=\int g(r)e^{iry}\,dr,\qquad
 h(z)=\frac1{2\pi}\int f(y)e^{iy^3/3-izy}\,dy
\]
on the real line, where \(g\) is real Schwartz, supported in \([t+\delta,\infty)\) for a
fixed \(\delta>0\). The function \(f\) is analytic in the open upper half-plane,
continuous to its boundary and rapidly decreasing on every closed horizontal strip there.
This follows by integration by parts, using the lower support endpoint of \(g\).

For the disk automorphisms used below, set
\[
\begin{gathered}
x_i=c_i/U,\quad \epsilon=\max_i x_i,\quad
 r_i=\min(1,p_i/(1-p_i)),\\
\alpha_i=(1-r_i)/(1+r_i)=1-2\bar p_i,\qquad
 z_A=\sum_{i\in A}\alpha_i x_i .
\end{gathered}
\]
In particular
\begin{equation}\label{table:3}
\sum_i(1-\alpha_i)x_i=D/U,\qquad
    \sum_i\alpha_i(1-\alpha_i^2)x_i^3=4.
\end{equation}
Define \(V_i(w)=(r_i+w)/(1+r_iw)\), with \(V_i\equiv1\) for \(r_i=1\), and put
\begin{equation}\label{table:4}
\begin{gathered}
R_i(y)=e^{-i\alpha_i x_i y}V_i(e^{ix_i y}),\qquad
 T_A=\frac1{2\pi}\int f(y)e^{-iz_Ay}\prod_{i\notin A}R_i(y)\,dy,\\
H_A=(-1)^{|A|}\Big(\prod_{i\in A}r_i\Big)T_A.
\end{gathered}
\end{equation}
Conjugate symmetry gives real values. For any \(J\) of cost at most \(B\),
\begin{equation}\label{table:5}
\sum_{A\supseteq J}H_A=0.
\end{equation}
Indeed the integrand after removing the factor \(f/(2\pi)\) is
\[
e^{-iy\sum_i\alpha_i x_i}\prod_{j\in J}(-r_j)
    \prod_{i\notin J}(V_i(e^{ix_i y})-r_i).
\]
A free site with \(r_i=1\) makes it zero. Otherwise each free factor has an absolutely
convergent Fourier series with frequencies \(x_i,2x_i,\dots\). Each term in the product
has frequency
\(\xi\ge(D-c(J))/U\ge-t+o(1)\), after including the exponential. Its integral against
\(f/(2\pi)\) is \(g(-\xi)=0\) for large enough indices. These are finite families at each
index, so absolute convergence at each index suffices. This proves \eqref{table:5}
including \(J=\varnothing\).

\subsection{Convergence simultaneously for every word}\label{sub:table3}

On the real axis \(|R_i|=1\). For \(|x_i y|\le1\), write \(w=x_i y\). The log derivative
of \(R_i\) with respect to \(w\) is
\[
\frac{i\alpha_i(1-\alpha_i^2)\sin^2(w/2)}
 {\cos^2(w/2)+\alpha_i^2\sin^2(w/2)} .
\]
The expansion gives
\begin{equation}\label{table:6}
\log R_i(y)=\frac{i}{12}\alpha_i(1-\alpha_i^2)x_i^3 y^3+
    O\big(\alpha_i(1-\alpha_i^2)x_i^5|y|^5\big).
\end{equation}
The constant is uniform in \(\alpha_i\in[0,1]\), since after removal of the displayed
factor the logarithmic derivative has uniformly bounded analytic coefficients near zero.
Choose the logarithm vanishing at zero. Put \(\gamma_A=\sum_{i\notin
A}\alpha_i(1-\alpha_i^2)x_i^3/12\). Then
\begin{equation}\label{table:7}
0\le\gamma_A\le1/3,\qquad 0\le1/3-\gamma_A\le \epsilon^2 z_A/12,\qquad
 T_A=\frac1{2\pi}\int f(y)e^{i\gamma_A y^3-iz_Ay}\,dy+o(1) .
\end{equation}
The error is uniform by \eqref{table:3}, \eqref{table:6} on compact sets and the
integrable tail of \(f\). For bounded \(z_A\) this gives \(T_A=h(z_A)+o(1)\). For
\(z_A\to\infty\) the integral tends uniformly to zero, since \(f(y)e^{i\gamma y^3}\) runs
through a compact subset of \(L^1\) for \(0\le\gamma\le1/3\). Equivalently one integration
by parts gives a uniform \(O_f(1/z_A)\) bound.

Thus \(T_\varnothing\to h(0)\) and \(C_n=\max(1,\sup_A|T_A|)=1+o(1)\). The two measures
\begin{equation}\label{table:8}
\pi(A)\ \pm\ aH_A/C_n
\end{equation}
are nonnegative and bounded by \(2\pi(A)\), since \(\pi(A)=a\prod_{i\in A}p_i/(1-p_i)\).
They have total mass one and exactly the prescribed marginals by \eqref{table:5} and
inclusion-exclusion. Their target ratios converge to \(1\pm h(0)\). Taking the supremum in
Section~\ref{sec:airy} proves \eqref{table:1}, including the version with domination.
Convex mixtures give the whole intervening interval.

\subsection{Finite deletion with no limit interchange at zero}\label{sub:table4}

If \(t<t_*\), take a superposition with \(h(0)=1\) and \(|h(z)|\le1-c\min(z,1)\) from
\eqref{airy:3}. We prove the \emph{exact} comparison \(|T_A|\le T_\varnothing\). For
\(z_A\ge\eta\), any fixed \(\eta>0\), it follows from \eqref{table:7} and strictness, for
sufficiently large indices. Near zero define
\[
H_n(z)=\frac1{2\pi}\int f(y)e^{-izy}\prod_i R_i(y)\,dy .
\]
This converges to \(h(z)\) locally in \(C^1(\mathbb R)\) by \eqref{table:6} and
integrability of \((1+|y|)f(y)\). Thus for a fixed small \(\eta>0\), \(H_n\ge1/2\) and
\(H_n'\le-c/2\) on \([0,\eta]\) eventually. Also \(H_n(0)=T_\varnothing\).

We give the strip estimate, since the denominators could be arbitrarily small on the
boundary. For \(y=u+iv\), \(0\le v\le1\), the maximum modulus of \(V_i\) on a centered
circle occurs at the positive real point by differentiation with respect to the cosine of
the angle. Hence
\[
|R_i(y)|\le e^{\alpha_i x_i v} V_i(e^{-x_i v})
   \le \exp(C\alpha_i(1-\alpha_i^2)x_i^3)
\]
by \eqref{table:6}. On \(y=u+i\),
\[
|R_i(u+i)-1|\le C\alpha_i(1-\alpha_i^2)x_i^3(1+|u|)^4 .
\]
For \(|x_i y|\le1\) this follows from \eqref{table:6}. Otherwise \(x_i(1+|u|)\ge1\). If
\(r_i\ge1/2\), put \(w=e^{ix_i y}\) and use \(|V_i(w)-1|\le
2(1-r_i)/(1-e^{-x_i})\ll\alpha_i/x_i\) and \(|e^{-i\alpha_i x_i y}-1|\ll\alpha_i x_i
|y|\). If \(r_i<1/2\), use \(|V_i(w)-w|\le4r_i\) and \(|e^{i(1-\alpha_i)x_i y}-1|\ll r_i
x_i |y|\), with \(\alpha_i(1-\alpha_i^2)\asymp r_i\). These prove the stated estimate.

For \(0\le z_A\le\eta\) move the contours for \(T_A\) and \(H_n(z_A)\) to \(y=u+i\). By
the preceding estimates and \eqref{table:3} every subproduct is bounded on the strip by an
absolute constant, and on the shifted line
\[
\sum_{i\in A}|R_i(u+i)-1|
      \le C(1+|u|)^4\sum_{i\in A}\alpha_i(1-\alpha_i^2)x_i^3
      \le C(1+|u|)^4\epsilon^2 z_A .
\]
These estimates include \(r_i=1\) by the convention in \eqref{table:4}. A telescoping sum,
the strip decay of \(f\) and \(e^{z_A}\le e^\eta\) now give
\[
|T_A-H_n(z_A)|\le C_f\epsilon^2 z_A .
\]
This proves the comparison, even if the smallest positive \(z_A\) is arbitrarily small.
When \(z_A=0\) the deleted factors are all identically one. Replace \(C_n\) by
\(T_\varnothing\) in \eqref{table:8}, using the negative sign. This gives the required
exact zero. With the positive sign the ratio is exactly two. Squeezing \(B_*\) between
\(D+(t_*\pm\eta)U\), for every fixed \(\eta>0\), proves \eqref{table:2}.

One can also arrange strict inequalities \(0<\mu(A)<2\pi(A)\) at every nonempty pattern
when deleting. For each finite family decrease each \(r_i\) slightly so that
\(0<r_i<\min(1,p_i/(1-p_i))\). Recompute all the \(\alpha_i,z_A,R_i\), keeping \(x_i\)
unchanged. Choose the perturbation small enough that the changes of the two sums in
\eqref{table:3} are at most \(1/n\) at sequence index \(n\). Then \eqref{table:5} still
holds thanks to \(\delta\). In \eqref{table:7} replace \(1/3\) by
\(\gamma_\varnothing=1/3+o(1)\), with \(0\le\gamma_\varnothing-\gamma_A\le\epsilon^2
z_A/12\). All comparison estimates persist. The strict odds bounds give the stated strict
inequalities. \qed

\subsection{Bernoulli and Poisson specializations}\label{sub:table5}

\subsubsection*{Equal Bernoulli biases}

In the notation of Benjamini, Gurel-Gurevich and Peled \cite[\S4.9]{Independent}, let
\(p\in[1/2,1)\) now denote the probability of \emph{success}, \(q=1-p\), and \(n_c(k,p)\)
the least number of \(k\)-wise independent bits allowing the all-ones word to be absent.
Unit costs give \(D=2nq,\ U^3=npq(2p-1)\). In the full range \(k(2p-1)\to\infty\),
allowing \(p\) to vary,
\begin{equation}\label{table:9}
\boxed{\quad 2q\,n_c(k,p)-k=
    (-t_*+o(1))\big(kp(2p-1)/2\big)^{1/3} .\quad}
\end{equation}
Indeed put \(L_k=(kp(2p-1)/2)^{1/3}\) and take the integers nearest to
\((k+(-t_*\pm\eta)L_k)/(2q)\) for small fixed positive \(\eta\). They have \(U/L_k\to1\),
since rounding changes \(2nq\) by at most one. At the smaller length exact deletion is
impossible by \eqref{table:1}, and at the larger it is possible by
Section~\ref{sub:table4}. Adjoining independent bits preserves deletion. This proves
\eqref{table:9}. At fixed scaled level \eqref{table:1} also gives both minimal and maximal
all-ones probabilities divided by \(p^n\). Along bounded \(k(2p-1)\) the continuous limit
need not apply. The case of exact fairness is outside the growing third-cumulant regime.

\subsubsection*{The discrete Poisson moment problem}

Let \(R\ge1\) be an integer and let \(v>0\). Consider probability distributions on
\(\mathbb Z_{\ge0}\) matching the moments through order \(R\) of \({\rm Pois}(v)\). Their
infimum and supremum of mass at zero, divided by \(e^{-v}\), have the limits \(1-A(t)\)
and \(1+A(t)\) as \(v\to\infty\), \((R-2v)/v^{1/3}\to t\). For \(t<t_*\) there is an exact
deletion for all sufficiently large indices.

Here are details on the order of limits. At fixed \(R,v\) use \(n\) bits of probability
\(v/n\), \(n>2v+R\), then let \(n\to\infty\). By symmetrizing, admissible laws are exactly
count distributions matching the first \(R\) factorial moments of \({\rm Bin}(n,v/n)\),
lifted uniformly on each count layer. The two laws \eqref{table:8} and the deletion laws
are bounded by twice their binomial references, so along subsequences their count laws
converge with all fixed moments to laws bounded by twice the Poisson reference. The
explicit construction works for all sufficiently large outer indices and then all
sufficiently large \(n\). Otherwise select an increasing sequence of offending indices
with \(n\) large enough that \(U/v^{1/3}\to1\), contradicting
Sections~\ref{sub:table2}--\ref{sub:table4} for that sequence. For each accuracy use one
fixed superposition, followed by arbitrarily large \(n\).

Conversely any Poisson moment competitor at fixed \(R,v\) can be approximated in mass at
zero by such \emph{moment-matching binomial competitors}, without requiring domination in
this direction. Mix in an arbitrarily small positive proportion of the reference, truncate
above \(n\), and correct the moment errors of orders \(0,\ldots,R\) on the fixed nodes
\(0,\ldots,R\). The moment matrix there is invertible, the desired binomial moments
converge, and truncation errors tend to zero by finiteness of the \(R\)-th moment. The
corrections tend to zero, leaving the mixed masses nonnegative. At each outer index make
the mixing and correction errors arbitrarily small relative to the fixed \(e^{-v}\). A
diagonal choice of \(n\) now proves the outer bounds by \eqref{table:1}.

For Selberg's equal-size model \cite[pp.~2--3]{Model} write \(v_R\) for the last
nonnegative value of the normalized lower polynomial problem, with \(\theta(0)=1,\
\theta(j)\le0\) on positive integers, \(\deg\theta\le R\). Then
\begin{equation}\label{table:10}
\boxed{\quad v_R=\frac R2-\frac{t_*}{2}
    \left(\frac R2\right)^{1/3}+o(R^{1/3}).\quad}
\end{equation}
For the strict forcing side, at fixed sufficiently large outer index with scaled level
tending to \(t>t_*\), all sufficiently large binomial models have minimum mass at least
\(c_t e^{-v}\). By finite linear programming duality there are degree-\(\le R\)
polynomials \(\theta_n\) below the zero indicator on the grid \(0,\ldots,n\) with this
mean. Their positive parts are bounded by the zero indicator, so the expected absolute
values are at most two. The first \(R+1\) nodes have limiting positive masses, hence
bounded values there and bounded coefficients at fixed \(R,v\). Pass to a subsequence. All
integer inequalities survive, and the Poisson expectation is positive by moment
convergence. Divide by \(\theta(0)>0\) to normalize. On the deletion side every such
normalized polynomial has nonpositive Poisson expectation, by evaluating it under the
matching law missing zero.

To justify the endpoint convention, for each fixed \(v,R\) a maximizing normalized
polynomial exists by the same interpolation bound on any level set bounded below in mean.
For each feasible polynomial \(e^v\mathbb E_v\theta=1+\sum_{j\ge1}\theta(j)v^j/j!\) is
strictly decreasing for \(v>0\), since at least one term is strictly negative. Attainment
makes the optimized expression strictly decreasing as well. Hence a nonpositive upper
bound on it at \(v\) gives \(v_R\le v\). Apply the two tests at
\(v=(R-(t_*\pm\eta)(R/2)^{1/3})/2\) and let \(\eta\downarrow0\). This proves
\eqref{table:10}. We distinguish the normalized lower polynomial value, which can be
negative, from the probability infimum, which is always nonnegative.

\clearpage
\part{Optimal sieves and exponential sums}

\section{Optimal sifting bounds in large dimension}\label{sec:sieve}
Selberg's large-dimensional upper bound for the sifting limit is
\(2\kappa+0.4454\) \cite[eq.~(14.40)]{Selberg}; see also
\cite[pp.~37--38]{Ford}. Brady \cite[p.~3, Conjecture~1]{Thesis}
asked whether some absolute \(\varepsilon>0\) gives
\(\beta_\kappa\le2\kappa-\varepsilon\kappa^{1/3}\) for every sufficiently
large real \(\kappa\). The equal-size model \cite{Model} suggests the
scale. Related approaches use Poisson moment matching \cite{Poisson},
iteration \cite{Iterations} and semidefinite constraints \cite{SDP}.
Here the optimization ranges over all admissible data. The sifting
limits of particular weight constructions, such as the sieves of
Diamond, Halberstam and Richert \cite{Diamond} and the
\(\Lambda^2\Lambda^-\) sieve \cite{Franze}, concern restricted families.

\subsection{Conventions and result}\label{sub:sieve1}

Use Brady's convention \cite[Ch.~6, (6.1), pp.~80--81]{Thesis}. Fix a multiplicative \(K\)
with \(g(p)=K(p)/p\in[0,1)\),
\[
A_0(x)=\sum_{p\le x}g(p)\log p=(\kappa+o(1))\log x.
\]
Use nonnegative real weights on integers, \(y=z^s\), and require
\begin{equation}\label{eq:individual}
 |A_d-yg(d)|\le K(d)=dg(d)
 \qquad\left(d\mid\prod_{p<z}p,\ \text{including }d=1\right).
\end{equation}
There is no restriction to integers at most \(y\). Here \(A_d\) is the weight divisible by
\(d\), \(S\) is the weight divisible by none of these primes, and
\(V(z)=\prod_{p<z}(1-g(p))\). The functions \(f_\kappa(s),F_\kappa(s)\) are the optimal
asymptotic bounds for \(S/(yV(z))\) as \(z\to\infty\) at fixed \(\kappa,K,s\). More
explicitly, take the lower limit of the infima and the upper
limit of the suprema over admissible weights as \(z\to\infty\).
The lower and upper estimates below apply for every fixed \(K\), including
when a different fixed \(K\) is chosen at each outer index. Thus they apply
also to the best bounds common to all such \(K\). The starting point in
\(z\) may depend on \(K\).

\begin{theorem}[Brady's conjecture and the two sifting functions]\label{thm:brady}
Write \(L_\kappa=(\kappa/3)^{1/3}\). For any real \(t\), as \(\kappa\to\infty\) through
real values and \((s_\kappa-2\kappa)/L_\kappa\to t\),
\begin{equation}\label{sieve:1}
\boxed{\qquad f_\kappa(s_\kappa)=1-A(t)+o(1),\qquad
    F_\kappa(s_\kappa)=1+A(t)+o(1).\qquad}
\end{equation}
Here \(A,t_*\) are exactly the one-sided Fourier extremum and its last plateau point in
Section~\ref{sec:airy}. For the sifting limit \(\beta_\kappa=\inf\{s:f_\kappa(s)>0\}\),
\begin{equation}\label{sieve:2}
\boxed{\qquad\beta_\kappa=2\kappa+t_* L_\kappa+o(L_\kappa).\qquad}
\end{equation}
Since \(t_*<0\), this proves Conjecture~1, for instance with
\(\varepsilon=-t_*/(2\sqrt[3]{3})\).
\end{theorem}

\paragraph{The unit-coefficient convention.}
We use Ford's dimension condition \cite[pp.~18, 37, Definition~2]{Ford}.
Use \(P(z)=\prod_{p\le z}p\), \(r_d=A_d-Xg(d)\) and multiplicative
\(g\) with \(0\le g(p)<1\). For a fixed finite \(B\) assume
\begin{equation}\label{sieve:3}
\sum_{u\le p\le w}\ell_p\le \kappa\log\frac{\log w}{\log u}+\frac B{\log u},
  \qquad \ell_p=-\log(1-g(p)),\qquad 2\le u\le w\le z.
\end{equation}
Define \(\beta_\kappa^{\rm as}\) as the infimum of the exponents for
which a positive constant independent of the sieve gives the following
type of lower bound for each fixed finite \(B\) and all sufficiently
large \(z\). We allow the starting point to depend on \(B\).

\begin{theorem}[Asymptotic positivity with unit error coefficients]\label{thm:ford}
For every \(t>t_*\), all sufficiently large \(\kappa\), every fixed
finite \(B\) and \(z\ge z(\kappa,B,t)\), one has
\begin{equation}\label{sieve:4}
S\ \ge\ c_{\kappa,t}XV(z)-
    \sum_{\substack{d\le z^{2\kappa+tL_\kappa}\\d\mid P(z)}}|r_d|,
    \qquad c_{\kappa,t}>0.
\end{equation}
Here \(X>0\) is the mass parameter, \(S\) is the sifted weight and
\(V\) uses \(p\le z\). Both \(g\) and the sieve may vary with \(z\). The sum includes \(d=1\). The asymptotic
positivity threshold satisfies
\[
 \beta_\kappa^{\rm as}=2\kappa+t_* L_\kappa+o(L_\kappa).
\]
This assertion is for large \(z\), without uniformity down to small
\(z\). The two optimal curves in \eqref{sieve:1} are for \eqref{eq:individual} alone.
\end{theorem}

\subsection{A two-sided transfer with coefficient control}\label{sub:sieve2}

\noindent\emph{Proof of Theorems~\ref{thm:brady} and~\ref{thm:ford}.} Fix \(\kappa\) large, \(\delta=\kappa^{-3}\) and
\(H_0=3\kappa\log\kappa+1\). On the large-prime band \(c_p=\log p/\log z>\delta\) set
\[
H=\sum\ell_p,\qquad \lambda=\sum c_p\ell_p,\qquad W^3=\sum c_p^3\ell_p,\qquad
  a_b=e^{-H}.
\]
We use \(H\le H_0\), established in Section~\ref{sub:sieve3}. Round \(c_p\) up on a fixed
grid \(r_1,\ldots,r_J\) inside \([\delta,1]\) of mesh at most \(1/(1+H_0)\) containing the
endpoints. Round ties consistently. Write \(j(p)\) for the assigned group. The total
additional Poisson mean must vanish. Take \(\rho=1/\kappa\) and
\begin{equation}\label{sieve:5}
\begin{gathered}
\theta_j=\rho/J+\sum_{j(p)=j}\ell_p,\quad
   H'=H+\rho,\\
\lambda'=\sum_j r_j\theta_j=\lambda+O(1),\qquad
   (W')^3=\sum_j r_j^3\theta_j=W^3+O(1).
\end{gathered}
\end{equation}
The errors are absolute, by the Lipschitz bound three on \(x^3\) on the price interval.

At fixed data approximate each independent \({\rm Pois}(\theta_j)\) by \(n\) failure bits
of bias \(\theta_j/n\) and cost \(r_j\). Take \(n\to\infty\). Then \(D=2\lambda'\) for
large \(n\), \(U^3\to(W')^3\), and the zero mass \(a_n\to e^{-H'}\). Take the budget
\(u=s_\kappa-1\), using all sets of total cost at most \(u\) with
no rounding of the budget. Suppose that, in the outer limit, \(W'\to\infty\) and
\begin{equation}\label{sieve:6}
(u-2\lambda')/W'\to t'.
\end{equation}
Finite linear programming duality supplies multilinear polynomials of cost \(\le u\) below
and above the zero indicator whose expectations are the exact minimum and maximum mass at
zero in the matching problem. Indeed the monomial indexed by \(J_0\) records its
all-failure intersection, and these observations determine the prescribed
marginals. By Theorem~\ref{thm:tables}, any inner cluster values of the
two expectations divided by \(a_n\) tend respectively to \(1-A(t')\) and
\(1+A(t')\) as the outer index increases. Indeed at outer index \(j\)
choose \(n\) so large that each ratio under consideration is within
\(1/j\) of its cluster value and \(|U^3-(W')^3|\le1/j\). The resulting
diagonal sequence satisfies the hypotheses of that theorem.

Symmetrize each polynomial within groups to obtain polynomials of the counts, as sums of
\(\prod_j\binom{y_j}{m_j}\) with \(\sum r_jm_j\le u\). The ordinary degree is at most
\(K_0=\lceil u/\delta\rceil\). The lower test has mean at least zero and positive part
bounded by the zero indicator, so its expected absolute value is at most \(2a_n\). The
upper test is nonnegative with expectation at most one. On the grid \(\{0,\ldots,K_0\}^J\)
each reference probability is bounded below by a positive constant at fixed
\(\kappa,s_\kappa\), uniformly in \(H\le H_0\) and in the group contents, for large \(n\).
This follows directly from \(\rho/J\le\theta_j\le H_0+1\). Interpolation gives a uniform
bound on every coefficient. Thus at fixed data along a subsequence the coefficients
converge, yielding
\[
\Phi^-(y)\le1_{\{y=0\}}\le\Phi^+(y)
    \qquad(y\in\mathbb Z_{\ge0}^J).
\]
Indeed every fixed grid point eventually lies in the binomial support. Expectations
converge by factorial moments. In particular under the independent Poisson counts the two
mean ratios relative to \(e^{-H'}\) have exactly the limits specified after
\eqref{sieve:6}. The coefficient bound is valid even in instances outside the scale
\eqref{sieve:6}.

To return to the original events use independent \(Y_p\sim{\rm Pois}(\ell_p)\),
\(Y'_j\sim{\rm Pois}(\rho/J)\), \(T_j=Y'_j+\sum_{j(p)=j}Y_p\). Conditional on the failure
bits \(X_p\), take \(Y_p=0\) at success and take a positive-truncated Poisson at failure.
At an impossible failure with \(\ell_p=0\) prescribe one. Set
\[
Q_b^-=e^\rho\mathbb E[\Phi^-(T)\mid X],\qquad
       Q_b^+=e^{\rho}\mathbb E[\Phi^+(T)\mid X].
\]
These bracket the large-band success indicator \(I_b\) pointwise. A nonempty failure set
forces \(T\ne0\), and at the empty pattern the probability of \(T=0\) is \(e^{-\rho}\).
Thus the factor \(e^\rho\) on both sides preserves the inequalities and exactly cancels
the change in the reference mass. Under the product law of the original bits,
\begin{equation}\label{sieve:7}
\frac{\mathbb E Q_b^-}{a_b}\to1-A(t'),\qquad
    \frac{\mathbb E Q_b^+}{a_b}\to1+A(t')
\end{equation}
by the Poisson mean identities.

To bound the coefficients, use the conditional binomial moment generating function
\[
\mathbb E\!\left[\prod_j(1+w_j)^{T_j}\mid X\right]
    =e^{(\rho/J)\sum w_j}
    \prod_p\left(1+X_p\frac{e^{\ell_p w_{j(p)}}-1}{1-e^{-\ell_p}}\right)
\]
with the quotient interpreted as \(w_{j(p)}\) at zero. Each selected position costs at
least one degree of its own group, so the Boolean tests have actual cost at most \(u\).
The series for each quotient has nonnegative coefficients and sums to \(e^{\ell_p}\) at
one. Thus each Boolean coefficient is bounded by \(e^{H+2\rho}\) times the uniform bound
for the binomial-basis coefficients, independent of the number of primes, \(z\), or the
least positive probability. This point is necessary for the original arithmetic
remainders.

\subsection{The direct inequalities}\label{sub:sieve3}

For Brady's hypothesis the jump at \(p\) in \(A_0(x)\) implies \(g(p)\to0\). By partial
summation at each fixed \(\kappa\), on the large band
\[
H=\kappa\log(1/\delta)+o_z(1),\qquad
      \lambda=\kappa(1-\delta)+o_z(1),\qquad
      W^3=\kappa(1-\delta^3)/3+o_z(1).
\]
For instance the measure \(\sum_{p}g(p)c_p\delta_{c_p}\) on \([\delta,1]\) converges
weakly to \(\kappa\,dx\) there, and replacing \(g\) by \(\ell\) changes the mass by
\(o_z(1)\). These facts and \eqref{sieve:5} imply \eqref{sieve:6} with \(t'=t\) in the
successive limits. Every use of a sequence here can take \(z\) so large at the fixed outer
data that all three displayed errors have absolute value below \(1/\kappa\). The same
holds for a sequence witnessing an alleged violation of an asymptotic bound, by taking
arbitrarily large violating \(z\)'s at the fixed data. Hence \eqref{sieve:7} gives the
required two-sided product bounds uniformly in this order of limits.

For Ford, \eqref{sieve:3} gives \(H\le H_0\) eventually and the following bounds uniformly
in the profiles at fixed \(\kappa,B\):
\begin{equation}\label{sieve:8}
\lambda\le\kappa(1-\delta)+o_z(1),\qquad
 W^3\le\kappa(1-\delta^3)/3+o_z(1),\qquad
 \lambda-W^3\le\kappa\int_\delta^1(1-r^2)\,dr+o_z(1).
\end{equation}
For a proof, bound the mass of every subinterval \([a,b]\subset[\delta,1]\) for
\(\sum\ell_p\delta_{c_p}\) by \(\kappa\log(b/a)+B/(a\log z)\). Use upper sums on any fixed
partition for the nonnegative weights \(r,r^3,r-r^3\), then refine after taking the
limsup. Boundary repetitions only enlarge the upper sums.

Fix \(t>t_*\) and \(s_\kappa=2\kappa+t L_\kappa\). If
\(\lambda\le\kappa-(|t|+2)L_\kappa\), the elementary ramp described below already gives a
lower test of cost at most \(2\lambda'+3<u\) with mean at least \(a_b\kappa^{-4}\). This
uses the same interpolation and coefficient bounds as above, or simply the optimal lower
test since it does at least as well as the ramp. Otherwise \eqref{sieve:8} gives
\(W^3=\kappa/3+O_t(L_\kappa+1)\) and all cluster values in \eqref{sieve:6} are finite and
at least \(t\). By continuity and monotonicity of \(A\), \eqref{sieve:7} gives a lower
ratio at least \((1-A(t))/2>0\) eventually. This is uniform by subsequences, taking \(z\)
sufficiently large at each fixed \(\kappa,B\). Thus we have a lower ratio at least
\(\kappa^{-4}\) in either case.

For the ramp calculation, in the approximating Bernoulli model let \(Y\) be total cost,
\(N\) the failure count and \(f(y)=(\lambda'+1-y)_+/(\lambda'+1)\). Use \((1-N)P_f^2\), a
pointwise minorant of the zero indicator. Its expectation divided by the product success
probability is, by \eqref{word:T},
\[
\mathbb E f(Y)^2-\sum_i v_i \mathbb E|\Delta_i f(Y_{-i})|^2
 \ \ge\ \mathbb E f(Y)^2+\frac{\operatorname{Cov}(Y,f(Y))}{\lambda'+1}
 =\frac{\mathbb E f(Y)}{\lambda'+1}\ge(\lambda'+1)^{-2}.
\]
Indeed \(0\le-\Delta_i f\le c_i/(\lambda'+1)\) and the covariance is \(\sum_i v_i
c_i\mathbb E\Delta_i f(Y_{-i})\). The cost is at most \(2\lambda'+3\).

Partition \(0<c_p\le\delta\) into \(\delta 2^{-j-1}<c_p\le\delta 2^{-j}\), \(j\ge0\). With
\(n_j\) failures in block \(j\), put
\[
\begin{gathered}
k_j=2\lceil\kappa^2\rceil(j+1),\quad
 U_j=\sum_{l=0}^{k_j}(-1)^l\binom{n_j}l,\quad
 D_j=\binom{n_j}{k_j+1},\\
U_s=\prod_j U_j,\quad
 D_s=\sum_j D_j\prod_{i\ne j} U_i.
\end{gathered}
\]
Bonferroni gives \(0\le U_j-1_{\{n_j=0\}}\le D_j\). Products and telescoping give the
pointwise estimates below. Supports in the Boolean expansion of \(D_s\) have exactly one
exceptional block of size \(k_j+1\). This explains the coefficient bound. The cost is at
most \(\delta\sum_j 2^{-j}(k_j+1)\). For \(L_j=\sum_{p\text{ in block }j}\ell_p\),
\[
\frac{\mathbb E D_s}{\mathbb E U_s}\le
 \sum_j e^{L_j}L_j^{k_j+1}/(k_j+1)! .
\]
For each fixed block, \(\limsup_{z\to\infty}L_j\le\kappa\log2\). All blocks are bounded at
fixed input, by \eqref{sieve:3} for Ford and by \(\sum_{\sqrt w<p\le w}g(p)\le2A_0(w)/\log
w\), \(\ell_p\ll_K g(p)\) for Brady. The factorial gives summable domination, so the
limsup is bounded by the series with \(L_j=\kappa\log2\), giving the claimed decay.

Thus, for both conventions, the small-prime factors satisfy
\[
0\le U_s-I_s\le D_s,\qquad
 \mathbb E D_s/\mathbb E U_s\le \exp(-c\kappa^2\log\kappa),
 \qquad {\rm cost}\le O(1/\kappa)
\]
for large enough \(z\) after fixed \(\kappa\), where \(I_s\) is success in the small
blocks. Both have coefficients of modulus at most one. Their supports use disjoint sets of
variables from the large band. Consequently
\begin{equation}\label{sieve:9}
U_s Q_b^--D_s\le I_s I_b\le U_s Q_b^+
\end{equation}
at cost at most \(s_\kappa-1/2\) eventually, with coefficients bounded by
\(C_{\kappa,t}\ge1\) independent of \(z\) and the profile (allow dependence on the fixed
level). In the product mean divided by \(V(z)\), the additive loss from \(D_s\) is at most
\(2\exp(-c\kappa^2\log\kappa)/a_b=o(\kappa^{-4})\) since \(a_b\ge e^{-1}\delta^\kappa\).
The multiplicative error of \(U_s\) tends to zero as well.

In Brady's case the arithmetic remainders divided by \(yV(z)\) cost at most
\[
\frac{C_{\kappa,t} z^{s_\kappa-1/2}}{yV(z)}
    \prod_{p<z}(1+g(p))=o_z(1)
\]
by partial summation, with \(y=z^{s_\kappa}\) and \(V(z)=(\log z)^{-\kappa+o(1)}\). We
used \(K(d)=dg(d)\) over the squarefree products. This proves the lower bound for
\(f_\kappa\) and upper bound for \(F_\kappa\) in \eqref{sieve:1}. In Ford's case divide
the lower polynomial in \eqref{sieve:9} by \(C_{\kappa,t}\). It remains a minorant with
expectation at least \(V(z)/(2C_{\kappa,t}\kappa^4)\) and all coefficients of modulus at
most one. Substitution gives \eqref{sieve:4}.

\subsection{Sharpness and actual deletion}\label{sub:sieve4}

For Brady take any fixed \(K\) as above. On all primes below \(z\), with \(p_i=g(p)\),
\(c_i=c_p\), omit zero-probability events. For fixed \(\kappa\)
\[
D=2\kappa+o_z(1),\qquad U^3=\kappa/3+o_z(1)
\]
by partial summation of \(A_0\). For each fixed dimension, \(g(p)\to0\), so one can
replace the clipped bias and third cumulant by \(g(p)\) here with an error tending to
zero. Each fixed initial set of primes contributes a vanishing amount. Apply
Section~\ref{sec:table} at budget \(s_\kappa\), choosing both competitors bounded by twice
the product law. For the sequential limit the supremum and infimum with this extra bound
can be used directly. Multiply the pattern probabilities by \(y\), placing the mass
\(y\mu(A)\) at the integer \(\prod_{p\in A}p\), with empty product 1. For a squarefree
product \(d\) of these primes, \(d\le y\) gives zero remainder. At \(d>y\) the domination
gives \(|r_d|\le yg(d)\le K(d)\). Products containing an omitted prime have zero mass and
zero main term. All of \eqref{eq:individual} holds, so these examples give the opposite
bounds in \eqref{sieve:1}.

For \(t<t_*\), Section~\ref{sub:table4} gives a law missing the zero word for all
sufficiently large \(\kappa\) and then all sufficiently large \(z\) at budget
\(2\kappa+tL_\kappa\). The same law works at every smaller nonnegative budget. In the
realization above the mass multiplier \(y=z^s\) is changed with that budget. This makes
the optimal lower bound exactly zero up to the indicated level. For Ford, take
\(g(p)=\kappa/p\) for \(p>2\kappa\), zero otherwise, satisfying \eqref{sieve:3} for some
fixed \(B=B(\kappa)\) by the prime harmonic sum estimate with error \(O(1/\log u)\) and
the summable correction \(O_\kappa(\sum_{p\ge u} p^{-2})\). Use the very same deletion at
the inclusive endpoint, adjoining independent events beyond \(z\) if necessary. All
remainders up to the indicated level vanish while \(S=0\).

Squeezing with \(t=t_*\pm\eta\) for every fixed \(\eta>0\) proves \eqref{sieve:2} in both
conventions. Positivity gives the upper bound on the threshold. Exact deletion,
rather than convergence of the minimum to zero, gives the lower bound.
\qed

\clearpage
\section{Exponential sums and cutoff times}\label{sec:rates}
The analytic theorem of Section~\ref{sec:airy} also describes a
finite-dimensional norm problem. Here a rational multiplier takes the
place of the product of Bernoulli factors. Its poles record the rates,
and its inverse leaves a function supported on a half-line.

\subsection{Endpoint and norming conventions}\label{sub:rates1}

Let \(\lambda_j\), \(1\le j\le N\), be a multiset closed under conjugation. Allow
repetitions. Suppose that for a fixed \(\theta<\pi/6\)
\[
|\arg\lambda_j|\le\theta,\qquad \lambda_j\ne0 .
\]
Write \(V\) for the real span of the real and imaginary parts of
\(x^k e^{-\lambda x}\), \(0\le k<m_\lambda\), where \(m_\lambda\) is the multiplicity in the list. Define
\[
E(S)=\max\{p(S):p\in V,\ |p(x)|\le1\text{ on }[0,S]\},\qquad
 T=\sup\{S>0:E(S)=1\} ,
\]
using 0 if the set is empty. For \(S>0\) the maximum is attained since a compact interval
defines a norm on the finite-dimensional space. By translation invariance, \(E\) is
nonincreasing. Let \(T_0\) denote the smallest length giving
\(\|p\|_{[0,T_0]}=\|p\|_{[0,\infty)}\) for all \(p\in V\), which exists by continuity and
compactness. Always \(T_0\le T\), since a global maximum strictly after \(T\) would give
equality \(E=1\) there. We will prove the asymptotic for both conventions without
requiring an implication from a tie to a strict maximum. In all cases \(T<\infty\) since
the unit ball for \([0,1]\) tends uniformly to zero at infinity.

In Protasov and Kamalov \cite[Theorem~3]{Cutoff}, a cutoff time for a Hurwitz matrix is
characterized by the reciprocal of \(E(S)\), with the space of scalar solutions of the
minimal polynomial. Use \(-\lambda_j\) equal to its roots with their multiplicities in
that polynomial, not the characteristic polynomial unless the two agree.

Put
\[
a_j=1/\lambda_j,\qquad D=2\sum_j\Re a_j,\qquad
        L^3=2\sum_j\Re(a_j^3),\qquad\epsilon=\max_j |a_j|/L .
\]
\begin{theorem}[Endpoint norm and cutoff]\label{thm:rates}
For every sequence of such spaces with \(\epsilon\to0\),
\begin{equation}\label{rates:1}
\boxed{\quad E(D+t_n L)\ \longrightarrow A(t)\quad(t_n\to t\in\mathbb R),
       \qquad T=D+t_* L+o(L).\quad}
\end{equation}
The shortest norming length has the same expansion:
\(T_0=D+t_*L+o(L)\).
\end{theorem}
In particular for \(p(x)=e^{-x}P(x)\) of degree at most \(n\) in the polynomial factor, the endpoint is
\[
2(n+1)+t_*(2(n+1))^{1/3}+o(n^{1/3}).
\]
Under \(r=e^{-x}\), the real-rate case also gives the shortest terminal interval
\([e^{-T_0},1]\) for the associated powers \(r^{\lambda_j}\), with logarithmic factors for
repeated exponents. Complex rates in \eqref{rates:1} need no separation or
commensurability.

For the weight \(e^{-x}\) this is a last-contact problem of the type
studied by Saff and Varga \cite[\S4]{Contact}. Their monic
\emph{error} problem \cite[(4.12)]{Contact} belongs to the Gaussian
theory of Lubinsky and Saff \cite[Theorem~3.2]{Gaussian}: substitution
\(x=y^2\) and taking the even part reduce it to the monic problem of
degree \(2n\) with weight \(e^{-y^2}\). The uniform closure question
for two varying endpoint orders \cite[Conjecture~4.2]{Electrostatic}
was settled by He and Li \cite[Theorem~1(ii)]{Jacobi}. The quantity
here is the value at a moving endpoint of the unit ball.

\subsection{A centered rational transform}\label{sub:rates2}

We use the Fourier convention of Section~\ref{sec:airy}. Put \(d_j=a_j/L,\ M=D/L=2\sum_j d_j\), which is real. Then
\[
2\sum_j d_j^3=1,\qquad \sum|d_j|^3\le(2\cos(3\theta))^{-1},\qquad
 M\ge \cos(\theta)/\epsilon^2\longrightarrow\infty .
\]
Define a multiplier and its inverse Fourier transform
\[
B(y)=e^{iMy}\prod_j\frac{1-i d_j y}{1+i d_j y},\qquad
       K=\mathcal F^{-1}B .
\]
On the real axis \(|B|=1\) by conjugation of the list. Its logarithmic derivative is
\begin{equation}\label{rates:2}
B'(y)/B(y)=2i\sum_j \frac{d_j^3 y^2}{1+d_j^2 y^2}.
\end{equation}
Thus \(B\to e^{iy^3/3}\) locally uniformly on the complex plane as \(\epsilon\to0\), since
the poles go to infinity and the error in the logarithm on fixed compacts is
\(O(\epsilon^2)\). On the real line each fixed number of derivatives of \(B\) and
\(B^{-1}\) is bounded by a fixed polynomial in \(1+|y|\), uniformly over the lists with
\(\epsilon\) small. Indeed \(|1+d_j^2 y^2|\gg_\theta 1+|d_j y|^2\), so this follows by
differentiating \eqref{rates:2} and using the cubic sum bound.

For \(p\in V\) extend \(p\) by zero to \(x<0\), and set
\[
P(x)=1_{\{x\ge-M\}}p(D+Lx),\qquad
       G=\mathcal F^{-1}\big(B^{-1}\widehat P\big).
\]
Two elementary rational-transform facts are
\begin{equation}\label{rates:3}
\operatorname{supp}G\subseteq(-\infty,0],\qquad
     K=(-1)^N\delta_{-M}+1_{\{x\ge-M\}}\,q(D+Lx)
    \quad \text{for some }q\in V.
\end{equation}
In fact, \(\widehat P\) is \(e^{iMy}\) times a proper rational function with denominator
\(\prod_j(1+i d_j y)\) and numerator of degree at most \(N-1\). Dividing by \(B\) replaces
the denominator by \(\prod_j(1-i d_j y)\). Inverse transforming by partial fractions gives
an integrable sum of polynomial times exponential terms on the negative half-line, proving
the assertion about \(G\). Dividing the numerator of the uncentered product by the
denominator gives the constant \((-1)^N\) plus a proper rational function of the first
kind, proving the other assertion. In particular \(P=K*G\). These are ordinary
convolutions with a finite signed measure at each fixed index.

If \(\|P\|_\infty\le1\), the family of \(G\)'s is bounded in tempered distributions, even
though a uniform \(L^1\) bound is not needed. To see this, pair with a Schwartz function.
After Fourier transformation the test is multiplied by the reflected inverse multiplier,
which has uniform polynomial derivative bounds. The \(L^1\) norm of its transformed test
is controlled by a fixed finite Schwartz seminorm, for instance using two integrations by
parts. The bound follows from the uniform bound on \(P\).

\subsection{Kernel convergence past the center}\label{sub:rates3}

For each fixed \(R>0\) the kernels \(K\), on \(x\ge-R\) and for all sufficiently small
\(\epsilon\), are smooth functions. On this half-line,
\begin{equation}\label{rates:4}
K(x)\longrightarrow \operatorname{Ai}(x)
        \quad\text{with every fixed derivative and every polynomial weight}.
\end{equation}
There is also convergence locally uniformly on complex compact sets of their analytic
continuations from \(x>-M\). To obtain bounds uniform over very disparate rates we deform
the Fourier inversion contour. Bounds on the real line alone would not justify
\eqref{rates:4}.

Take \(0<\gamma<1\) so small that \(3\theta+2\arctan(2\gamma)<\pi/2\). Use the contour
\(y=u+iv\), \(v=1+\gamma |u|\). For \(|u|\ge1/\gamma\) and \(0\le v'\le v\), let
\(w=u+iv'\). Uniformly over \(j\),
\begin{equation}\label{rates:5}
\Re\left(\frac{d_j^3 w^2}{1+d_j^2 w^2}\right)
 =\frac{\Re(d_j^3 w^2)+|d_j|^4|w|^4\Re d_j}{|1+d_j^2 w^2|^2}
 \ \ge\ c_\theta\frac{|d_j|^3 u^2}{1+|d_j|^2 u^2}.
\end{equation}
For negative \(u\) take the argument of \(w\) modulo \(\pi\) before squaring. The two
summands in the numerator both have the asserted positive margin. This also keeps the
deformation away from poles and zeros there. For bounded \(u\) there are no poles in the
strip of deformation once \(\epsilon\) is small. By \eqref{rates:2} and integration in the
vertical direction from the real axis,
\begin{equation}\label{rates:6}
|B(u+iv')|\le
    \exp\!\left(-c_\theta v'\frac{u^2}{1+\epsilon^2 u^2}\right).
\end{equation}
Here we used \(\sum|d_j|^3\ge1/2\).

Consequently for any fixed \(R\), all small enough \(\epsilon\), and \(x\ge-R\),
\begin{equation}\label{rates:7}
K(x)=\frac1{2\pi}\int_{\text{contour}} B(y)e^{ixy}\,dy .
\end{equation}
For a distributional justification pair the real-axis inversion with a smooth compactly
supported test on \((-R-1,\infty)\). Its transform at \(-y\) is
\(O_m((1+|y|)^{-m}e^{(R+1)\Im y})\) for \(\Im y\ge0\). On the vertical ends
\eqref{rates:6} dominates this growth for \(|u|\) sufficiently large and \(\epsilon\)
sufficiently small. Sending the ends to infinity proves \eqref{rates:7} for the pairing.
The bent contour integral converges absolutely, so it gives the ordinary kernel on this
region. Increasing \(R\) slightly covers endpoints.

More explicitly, for any fixed \(C>0\), outside a sufficiently large fixed interval on the
contour the coefficient \(c_\theta u^2/(1+\epsilon^2 u^2)\) exceeds \(C\) for every
sufficiently small \(\epsilon\). Thus for \(x\ge-R\), any fixed number of differentiations
only costs a polynomial, with an integrable majorant even after extracting \(e^{-x}\). On
complex compact sets the additional \(\exp(|u||\Im x|)\) can be absorbed by choosing \(C\)
larger. Dominated convergence, \eqref{rates:2}, and the Airy integral with the same
contour give \eqref{rates:4}. The limit contour identity follows by the same test-function
deformation for \(e^{iy^3/3}\), whose modulus at \(u+iv'\) is \(e^{-u^2v'+(v')^3/3}\).
This also proves the claimed complex convergence. In particular for \(x\ge0\) the needed
real derivatives are bounded by constants times \(e^{-x}\), uniformly for small
\(\epsilon\).

\subsection{Compactness and the half-line norm}\label{sub:rates4}

Let \(P_n\) be as in Section~\ref{sub:rates2} with \(\|P_n\|_\infty\le1\). Extract a
weakly convergent subsequence \(G_n\to G\) in tempered distributions using the common
seminorm bound and separability. The limit is real and supported on \((-\infty,0]\). For
\(x\) in any fixed real compact set,
\begin{equation}\label{rates:8}
P_n(x)\longrightarrow P(x)
    =\left\langle G(v),\operatorname{Ai}(x-v)\right\rangle .
\end{equation}
The test in \(v\) is multiplied throughout by a fixed smooth cutoff equal to one on a
neighborhood of \((-\infty,0]\) and zero on \([1,\infty)\). This makes it Schwartz. Indeed
the point mass in \eqref{rates:3} does not enter this pairing for large indices, since it
would require \(v=x+M>0\). The convergence in \eqref{rates:4} with weights and derivatives
gives convergence of the cutoff tests in the Schwartz topology, uniformly on compact sets
of \(x\). This proves \eqref{rates:8} locally uniformly, also for the analytic extensions
by \eqref{rates:7}, and gives an entire \(P\). For compact complex \(x\) the same
estimates apply with \(\Re(x-v)\) bounded below and \(\Im(x-v)\) bounded. Furthermore
\begin{equation}\label{rates:9}
|P_n(x)|\le C_\theta e^{-x}\quad(x\ge0)
\end{equation}
for all sufficiently large indices. Use the common Schwartz seminorm bound on \(G_n\) and
the derivative estimates from Section~\ref{sub:rates3}, observing that \(e^v\) absorbs any
fixed polynomial in \(v\le1\).

Equations \eqref{rates:8}--\eqref{rates:9} bound the whole half-line norm uniformly whenever
\(|p|\le1\) on \([0,D+t_n L]\) and \(t_n\to t\). If it were false along a sequence, divide
by the diverging whole norm. A point of modulus one for the rescaled functions lies to the
right of \(t_n\) in scaled coordinates, and by \eqref{rates:9} lies in a fixed compact
set. But \eqref{rates:8} gives an entire limit vanishing on \((-\infty,t)\), hence
vanishing identically, a contradiction. Thus \eqref{rates:8} applies also to the original
bounded-prefix extremizers, after a common constant rescaling.

We check exactly which continuous class occurs. For a limit in \eqref{rates:8} one has
\(|P(x)|\le1\) on \(x\le t\). Write \(h(z)=P(t-z)\). We claim
\begin{equation}\label{rates:10}
h\in\mathcal H_t .
\end{equation}
Approximate \(G\) in tempered distributions by real smooth compactly supported functions
supported in \((-\infty,0]\), by cutoff at the left followed by convolution with a smooth
probability on a short negative interval. The approximants can be chosen uniformly bounded
in a common finite Schwartz seminorm on tests. For example use cutoffs \(\chi(v/m)\) equal
to one on \([-m,m]\) and convolution at scale \(1/m\). For each approximant \(G_m\),
changing variable \(r=t-v\) in \eqref{rates:8} gives a smooth Airy superposition with
spectral support \(r\ge t\). Thus \eqref{airy:6} gives the one-sided support in
\eqref{rates:10}, independently of the norm of the approximant. This support passes to the
limit. Indeed \(\operatorname{Ai}\) and all fixed derivatives decay rapidly at positive
infinity and grow at most polynomially at negative infinity by the standard Airy
asymptotics \cite{Airy}. Consequently the seminorm of the cutoff test
\(\operatorname{Ai}(t-u^2-v)\) as a function of \(v\) is at most polynomial in \(u\).
Split at \(v=-2(1+|t|+u^2)\) to see this directly. The approximating functions converge
pointwise with a uniform polynomial majorant, hence in tempered distributions after
multiplication by \(e^{2iu^3/3}\). This proves \eqref{rates:10}. By
Section~\ref{sec:airy}, every subsequential extremal limit at \(t\) is at most \(A(t)\).

\subsection{Realizing smooth profiles with the prescribed rates}\label{sub:rates5}

Take \(h\) as in \eqref{airy:2}, with spectral density \(g\) supported on
\([t+\delta,\infty)\), and set \(G(v)=g(t-v)\). This is Schwartz supported in
\((-\infty,-\delta]\). Define on the whole real line
\[
P_n=K_n*G .
\]
By \eqref{rates:3}, its restriction to \(x\ge-M_n\) comes exactly from a member of \(V_n\)
under \(x\mapsto D_n+L_nx\). Indeed the point mass gives \(G(x+M_n)=0\), and in the
remaining integral \(x-v>-M_n\) for every \(v\) in the support. Translating polynomial
times exponential functions leaves the same space, and the integrals of their coefficients
converge since \(\Re\lambda_j>0\) and \(v\) is negative. There is no approximation of the
prescribed list of exponents.

Since \(\widehat G\) is Schwartz and \(B_n\) has modulus one on the real axis, dominated
convergence on that line gives
\[
P_n(x)\longrightarrow \int G(v)\operatorname{Ai}(x-v)\,dv
    = h(t-x)
\]
uniformly on the real line with every fixed derivative. Hence
\[
 \sup_{-M_n\le x\le t_n}|P_n(x)|\le1+o(1),
 \qquad P_n(t_n)\to h(0).
\]
Divide by the
larger of one and the prefix norm. The smooth approximation part of Section~\ref{sec:airy}
gives \(\liminf E(D+t_n L)\ge A(t)\). Together with \eqref{rates:10} this proves the first
limit in \eqref{rates:1}.

If \(t<t_*\), choose the strict \(h\) of \eqref{airy:3}. The profile \(h(t-x)\) is
positive and strictly increasing on a fixed neighborhood of \(t\), with derivative bounded
below by a positive constant, and its modulus has a uniform gap from one on \(x\le
t-\eta\) for any fixed \(\eta>0\). Uniform \(C^1\) convergence shows that the maximum of
\(|P_n|\) on \([-M_n,t_n]\) occurs at \(t_n\) and is immediately exceeded to the right.
Thus the interval ending at \(D_n+t_n L_n\) is strictly too short, even in the norming
convention. For \(t>t_*\), \(E(D+t_n L)<1\) for large indices by \eqref{rates:1}.
Squeezing at \(t_*\pm\eta\) proves
\[
T_0=D+t_* L+o(L),\qquad T=D+t_* L+o(L).
\]
The strict slope at the endpoint is what excludes a tie on the shorter interval. \qed

\subsection{Comparison of the three limits}\label{sub:rates6}

The equality of the profiles is a limiting statement. For instance a single real rate
gives a strictly decreasing exponential, whereas a single bit has a budget with a
discontinuous transition. The exact common object appears after centering and taking the
specified limits. For arbitrary sequences satisfying the hypotheses of
Section~\ref{sec:table} and of this theorem, at corresponding levels \(B=D_{\rm
bit}+tU_{\rm bit}+o(U_{\rm bit})\) and \(S=D_{\rm exp}+t L_{\rm exp}+o(L_{\rm exp})\),
\[
\frac{M(B)-m(B)}{2}=E(S)+o(1),\qquad
        \frac{B_*-D_{\rm bit}}{U_{\rm bit}}-\frac{T-D_{\rm exp}}{L_{\rm exp}}\to0 .
\]
The same identity with \((F_\kappa(s)-f_\kappa(s))/2\) follows from
Section~\ref{sec:sieve}. At angle \(\pi/6\), conjugate pairing can make the cubic sum
vanish. The angular margin in \eqref{rates:5} keeps this degeneracy out of the
norm limit.

\clearpage
\part{Supercritical deviations and tails}
\section{Logarithmic recovery beyond the critical window}\label{sec:moderate}
Keep the notation of Theorem~\ref{thm:tables}. Let \(b_0\) denote the
largest cost among the sites with \(p_i<1/2\); here \(U>0\).
In Part~III we use \(s=B-D\) for the excess in a table, and \(s_\kappa\)
for the level of a sieve. In particular a growing level in the
normalization of Part~I is \(t=s/U\).

\begin{theorem}[Logarithmic recovery]\label{thm:log}
Suppose \(s>0\) and
\[
 s/U\to\infty,\qquad h b_0\to0,\qquad h=\sqrt{s/U^3}.
\]
For each of \(E=1-m(B)\) and \(E=M(B)-1\),
\begin{equation}\label{mod:1}
 -\log E=(2/3+o(1))(s/U)^{3/2}.
\end{equation}
The same holds with the extra constraint \(0\le\mu\le2\pi\).
\end{theorem}

The dominant exponent can be read from a single analytic inequality
under this extra constraint. To bound unrestricted laws we divide the
cubic mass into blocks and assign levels recursively. Only the sum of the
levels is constrained.

\subsection{A finite estimate under domination}

Condition on success at all sites with \(p_i\ge1/2\), subtracting their total cost from
\(B\) and \(D\). That joint marginal is measured, and the conditioned law has all required
remaining marginals at the reduced budget. The target ratio is unchanged. Conditioning
preserves domination when present. For any converse construction on the reduced list with
deviation \(\Delta\), take its product as a signed measure with the one-site deviations
\[
    (1-p_i)(\delta_0-\delta_1)
\]
on the charged sites. Add or subtract the resulting signed measure from the original
product. Indeed a measured intersection missing any charged site annihilates the signed
part. An intersection containing all of them leaves a measured support on the remaining
list. Domination by the product for the absolute signed measure is preserved, as is the
relative deviation at the empty word. Hence we work below half.

For a signed \(\Delta=\mu-\pi\) with all measured intersections zero and
\(|\Delta|\le\pi\) pointwise, write \(r_i=p_i/(1-p_i)\). For every \(v>0\),
\begin{equation}\label{mod:3}
\boxed{\displaystyle
  |\Delta(\varnothing)|/a\ \le\
   \exp\{-Bv+\mathcal L(v)\},\quad
  \mathcal L(v)=\sum_i\log\frac{1+r_i e^{vc_i}}{1+r_i e^{-vc_i}} .}
\end{equation}
To prove it, put \(w_i=e^{c_i(z-v)}\), \(\rho_i=e^{-vc_i}\), and
\[
 f_{i,0}=(1+r_i w_i)^2,\qquad
 f_{i,1}=(1-w_i/\rho_i)(1-\rho_i w_i),\qquad
 C_i=(1+r_i/\rho_i)(1+r_i\rho_i).
\]
The function
\[
    P(z)=\frac{1}{a}\sum_A \Delta(A)\prod_i \frac{f_{i,1_{\{i\in A\}}}}{C_i}
\]
is a finite exponential sum. Expanding each numerator as
\(f_{i,0}+X_i(f_{i,1}-f_{i,0})\), the difference has no constant term in \(w_i\). Thus
every surviving exponential has frequency strictly above \(B\), by the vanishing
intersections. For \(\Re z=v\),
\[
    |f_{i,0}|+r_i|f_{i,1}|=
    |1+r_i w_i|^2+r_i(\rho_i+\rho_i^{-1}-2\Re w_i)=C_i.
\]
Hence \(|P|\le1\) on that line. The function \(e^{-B(z-v)}P(z)\) is bounded in the left
half-plane and is bounded there by one by the maximum principle for bounded analytic
functions. At \(z=0\), \(f_{i,1}=0\) and \(\prod_i (f_{i,0}/C_i)=e^{-\mathcal L(v)}\). This
proves \eqref{mod:3}. In particular no commensurability is needed.

For \(v b_0\le 1/2\),
\begin{equation}\label{mod:4}
\mathcal L(v)=D v+U^3v^3/3+O(U^3v^3(v b_0)^2).
\end{equation}
With \(x=vc_i\), \(\alpha_i=1-2p_i\), the summand is
\(x-2\operatorname{artanh}(\alpha_i\tanh(x/2))\). Its derivative minus \(1-\alpha_i\) is
\(\alpha_i(1-\alpha_i^2)\tanh^2(x/2)/(1-\alpha_i^2\tanh^2(x/2))\).
This proves \eqref{mod:4}, including arbitrarily near-fair biases.

At \(v=h\) this gives the desired upper estimate for the dominated problem. It also gives
the elementary right-hand bound
\begin{equation}\label{mod:5}
c(1+t)^{-1/4}e^{-2t^{3/2}/3}\ \le A(t)\le e^{-2t^{3/2}/3}
    \qquad(t\ge0).
\end{equation}
Indeed take a sequence of, say, bias \(1/4\) unit-cost arrays with \(U\to\infty\),
\(B=D+tU\), and the dominated extremizers of Theorem~\ref{thm:tables}. In \eqref{mod:3}
use \(v=\sqrt t/U\), interpreting zero by continuity. For the opposite direction use
\(h_0(z)=\operatorname{Ai}(t-z)/\|\operatorname{Ai}\|_{\infty,\mathbb R}\) in
Section~\ref{sec:airy}, by approximating the point mass at \(t\) by smooth probabilities
supported just to its right. Then use positivity and the standard real Airy asymptotic, or
translate the Airy contour to height \(\sqrt t\) and rescale the Gaussian.

\subsection{A uniform bound at high levels}\label{sub:rough}

The block argument below uses the critical theorem at finitely many
levels per block. A single block, however, may be assigned almost the
whole budget. We first give a bound valid at arbitrarily high levels.

\begin{lemma}\label{lem:rough}
For \(p_i<1/2\), \(b_0=\max c_i\), and \(s\ge C(U+b_0)\), every law
admissible at \(B=D+s\) satisfies
\begin{equation}\label{eq:rough}
 \left|\frac{\mu(\varnothing)}{\pi(\varnothing)}-1\right|
 \le C\exp\left\{-c\,\frac{s}{b_0}
    \log(1+b_0\sqrt{s/U^3})\right\}.
\end{equation}
The constants are absolute.
\end{lemma}

\begin{proof}
Rescale to \(b_0=1\). Use \(d_i=c_i(1-2p_i)\), \(v_i=p_i(1-p_i)\),
\(Z(A)=\sum_{i\in A}d_i\), and let
\[
 w=s/32,\quad h_*=s/16,\quad
 m_*=\left\lfloor\tfrac18\min(s,(s/U)^{3/2})\right\rfloor,\quad
 \rho=\frac{\eta w^2}{m_*U^3},\quad \ell=\log(1+\rho).
\]
Take \(\eta>0\) sufficiently small and then the constant in the lower
bound on \(s\) sufficiently large. In particular \(m_*\ge1\).

\emph{A pair of tests on any complement.}
In this paragraph \(\pi',a',Y,\lambda,\sigma,U'\) refer to an arbitrary
sublist, with \(a'=\pi'(\varnothing)\), \(Y\) its random cost,
\(\lambda=\mathbb E Y\), \(\sigma^2=\operatorname{Var}Y\) and
\((U')^3=\sum d_i v_i c_i^2\le U^3\). Put \(l=\min(1,w/\sigma)\),
taking \(l=1\) at \(\sigma=0\). Convolve a fixed even smooth probability
density supported on \([-3/4,3/4]\) and positive in its interior with
\(m_*\) uniform probabilities on \([-1/(8m_*),1/(8m_*)]\).
The resulting density \(\varphi\) is uniformly positive on
\([-1/2,1/2]\) and has bounded seminorms at each fixed order.
Write \(\varphi_w(x)=w^{-1}\varphi(x/w)\). With the triangular mixture
\(T_0\) of Section~\ref{sub:word2} for the sublist (a point mass at zero
if \(\sigma=0\)), set
\[
 g=w\varphi_w*T_0,\qquad h(x)=\int_x^\infty\varphi_w(y)\,dy,\qquad
 G=P_{g(\cdot-\lambda)},\quad H=P_{h(\cdot-\lambda)} .
\]
Here the transform is on the sublist. We shall use
\begin{align}
 G(\varnothing)H(\varnothing)&\asymp l,\qquad \mathbb E G^2\ll a'l,
 \label{eq:pairmean}\\
 \frac1{a'}\sum_{A\ne\varnothing}\pi'(A)|G(A)H(A)|
 &\ll l\big((U/w)^3+w^{-3}\big).
 \label{eq:pairabs}
\end{align}
Indeed the concentration function on intervals of length \(O(w)\) is
\(O(l)\). For large \(\sigma\), the Berry--Esseen error is
\(O(1/\sigma)\), so the interval of radius \(w/4\) at the mean has
probability \(\gg l\) and the half-line to the left of the mean has
probability \(\gg1\). For bounded \(\sigma\) use Chebyshev on the
central interval. These estimates and \eqref{word:T} give
\eqref{eq:pairmean}.

For \eqref{eq:pairabs} we give the scaling details of the parity argument
of Section~\ref{sub:word5}. Use physical frequencies \(u,v\), so that
the factors of \(\xi_u\) there now involve \(c_i u\).
Off the empty word the normalized vectors for \(G,H\) are respectively
\[
 \frac1\pi\int_0^\infty w\widehat\varphi(wu)D_0(u)\Re\xi_u\,du,\qquad
 -\frac1\pi\int_0^\infty\widehat\varphi(wv)\Im\xi_v\,\frac{dv}{v}.
\]
On \(0<u,v\le1/4\) the affinity, its version weighted by \(Z\) and
its restriction to nonempty words are bounded respectively by
\[
 C e^{-c\sigma^2(u-v)^2}
 \left(1,\ (U')^3uv,\ \min(1,\sigma^2uv)\right)
\]
componentwise, by fixing one failure as in \eqref{word:10}.
The phase after the parity term is \(O(uZ+(U')^3u^3)\).
There is no imaginary part from the even bump. With \(x=wu,y=wv\)
and \(r=\sigma/w\), factor out \(C(U/w)^3\). The remaining integral
is bounded by the integral of
\[
 e^{-cr^2(x-y)^2}
 \left((x+y)x+y^2+x^3\min(1,r^2xy)/y\right)
\]
against rapidly decreasing weights on the positive quadrant. It is
\(O(l)\): for \(r\le1\) the last term is at most \(x^4\); for \(r>1\)
the integral in \(y\) of the Gaussian times \(\min(1,r^2xy)/y\) is
\(O((1+rx)^{-1})\), as above.

Cut off the step smoothly at \(v=1/4\), retaining it on
\([0,1/8]\). The discarded scalar function is
\(O_j(w^{-j}(1+|x|)^{-2})\) by integration by parts. Its squared
norm divided by \(a'\) is \(O_j(w^{-2j}l)\) by \eqref{word:T}
and concentration; pair with \eqref{eq:pairmean}. For \(u\ge1/4\)
and \(0<v\le1/4\) use the nonempty affinity \(J_+\) as in
Section~\ref{sub:word5}. When \(\sigma>w\) the same substitution
by the square root of the sum of the failure parameters gives
\[
 D_0(u)\int_0^{1/4}J_+(u,v)\frac{dv}{v}\ll(\sigma u)^{-1}.
\]
When \(\sigma\le w\) integrate \(\min(1,\sigma v)\) against
\(|\widehat\varphi(wv)|\,dv/v\) instead. Rapid decay of
\(w\widehat\varphi(wu)\) on the high range proves \eqref{eq:pairabs}.

\emph{Mixed differences.}
On the same sublist define
\[
 W=\sum_{j=0}^{m_*}\rho^j\sum_{|J|=j}\prod_{i\in J}d_iX_i .
\]
For \(1\le j\le m_*\),
\[
 \|g^{(j)}\|_\infty+\|h^{(j)}\|_\infty
 \le C(C\sqrt{m_*j}/w)^j.
\]
Partition the uniforms into \(j\) groups as equal as possible and
differentiate each group once. Before scaling by \(w\), a group of
\(k\) uniforms has a symmetric unimodal density with maximum
\(O(m_*/\sqrt k)\). Unimodality is preserved by centered interval
averaging. The maximum bound for \(k\ge2\) follows by Fourier inversion
from \(\int|\sin x/x|^k\,dx\ll k^{-1/2}\), using Gaussian decay near
zero and an integrable square with geometric gain elsewhere. For \(k=1\)
it is immediate. The variation of the derivative measure is twice the
maximum. Convolve against the bounded initial bump or its primitive.

The difference over \(J\) is an integral of this derivative over a box
with sides \(c_i\); it vanishes unless the full cost, with the deleted
bits restored, lies within \(w+1+j=O(w)\) of its mean.
Consequently \eqref{word:T} gives
\[
 \frac{\mathbb E X_J(G^2+H^2)}{a'l}
 \le C(Cm_*j/w^2)^j\prod_{i\in J}v_i c_i^2.
\]
Summing, using \(j!\ge(j/e)^j\), gives
\begin{equation}\label{eq:weighted}
 \frac{\mathbb E(G^2+H^2)(W-1)}{a'l}
 \le C\sum_{j=1}^{m_*}(C\rho m_* U^3/w^2)^j\ll\eta.
\end{equation}

At a word with \(Z=z\), we have
\begin{equation}\label{eq:weightlower}
 2W\ge e^{\ell\min(z,h_*)},\qquad
 \ell h_*\asymp_\eta s\log(1+\sqrt{s/U^3}).
\end{equation}
Reduce the entries \(d_iX_i\in[0,1]\) to total \(z_0=\min(z,h_*)\).
The full product of \(1+\rho d_iX_i\) is at least
\((1+\rho)^{z_0}\) by concavity of the logarithm.
If \(s\le U^3\), then \(\rho h_*\le m_*/2\). Normalizing the product
expansion defines independent selections with expected count at most
\(\rho z_0\); Markov's inequality retains at least half its mass.
If \(s\ge U^3\), move pairs of entries of fixed sum towards the endpoints.
This decreases their product and cannot increase any elementary symmetric
function. At the end at most \(\lceil z_0\rceil\le m_*\) entries are
positive and the whole product is retained. The comparison for \(\ell h_*\)
follows from \(\rho\asymp\eta\sqrt{s/U^3}\) in the first range and
\(\rho\asymp\eta s/U^3\) in the second. We may assume
\(e^{\ell h_*}\ge4\).

\emph{Contraction over exact cells.}
For each \(A\) with \(Z(A)\le h_*\) use the tests on its complement.
Put \(t_A=GH/(G(\varnothing)H(\varnothing))\) and
\(K_A(B')=\pi'(B')|t_A(B')|/a'\).
By \eqref{eq:pairmean}--\eqref{eq:weightlower},
\[
 \sum_{B'\ne\varnothing}K_A(B')e^{\ell\min(Z(B'),h_*)}
 \le C\big((U/w)^3+w^{-3}+\eta\big)\le1/2.
\]
Use \(2|GH|\le G^2+H^2\) only on the part with \(W-1\).
For any admissible law write \(d(A)=\mu(A)/\pi(A)-1\).
On \(h_*<Z(A)\le2h_*\) the complementary square in
Section~\ref{sub:word2} gives \(|d(A)|\ll1\): the cutoff
\(\lambda_{-A}+(s-Z(A))/2\) has probability bounded below by
Berry--Esseen at large variance and Chebyshev otherwise.

On \(Z(A)\le h_*\), the mean of \(X_A t_A\) matches. Its cost, even
for \(X_A(G^2+H^2)(W-1)\), is at most
\[
 c(A)+2\lambda_{-A}+2w+2+m_*=D+Z(A)+2w+2+m_*\le D+s .
\]
Thus the contribution from \(B'\) with \(Z(A\cup B')>2h_*\) to the
absolute deviation identity, divided by \(\pi(A)\), is
\(O(e^{-\ell h_*})\). Indeed \(W(B')-1\ge e^{\ell h_*}/4\) on those
cells. Bound \(|d|\) by \(1+\mu/\pi\) and use the matched nonnegative
square with \(W-1\), then \eqref{eq:weighted}. The remaining terms give
\[
 |d(A)|\le Ce^{-\ell h_*}+
 \sum_{\substack{\varnothing\ne B'\subseteq A^c\\ Z(A\cup B')\le2h_*}}
 K_A(B')|d(A\cup B')|.
\]
Multiply by \(e^{\ell(h_*-Z(A))_+}\); the ratio to the multiplier at
\(A\cup B'\) is at most \(e^{\ell\min(Z(B'),h_*)}\). The maximum over
\(Z(A)\le2h_*\) of the rescaled deviations is bounded by a constant
plus half itself. At the empty word this gives \eqref{eq:rough} after
rescaling.
\end{proof}

\subsection{A product lemma with only a total budget}

We give a product estimate that does not require a separate budget in each block.
Partition the variables into \(m_0\) blocks. On block \(i\) consider an indicator \(I_i\)
of positive reference mean \(a_i\). At each level \(j=0,1,\ldots,K\) let \(P_{ij}^-\le
I_i\le P_{ij}^+\) be polynomials of cost at most \(D_i+j d\) for \(d>0\). Polynomial cost
is the maximum total price of a monomial support. Suppose
\[
  \mathbb E(P_{ij}^+-P_{ij}^-)/a_i\le 2e_{ij},\qquad
    e_{ij}\le C_0\exp(g_i-\lambda j),\quad e_{i0}\le C_0,
 \qquad g_i\ge0,\quad \lambda>0,\quad C_0\ge1.
\]
Expectations are taken in each reference. Any law agreeing on all marginals through \(\sum_i D_i+Kd\) satisfies
\begin{equation}\label{mod:6}
\left|\frac{\mathbb E_\mu\prod_i I_i}{\prod_i a_i}-1\right|
 \le 2m_0\binom{K+m_0}{m_0}
       (4C_0+2)^{m_0}\exp\left(\sum_i g_i+\lambda m_0-\lambda K\right).
\end{equation}

To see this, set \(V_{i0}=P_{i0}^+\) and \(V_{ij}=P_{ij}^+-P_{i,j-1}^+\) for \(j\ge1\),
and \(W_{ij}=P_{ij}^+-P_{ij}^-\). Then \(0\le I_i\le V_{i0}\), \(|V_{ij}|\le
W_{ij}+W_{i,j-1}\) for \(j>0\), and
\[
    I_i=\sum_{j=0}^k V_{ij}+R_{ik},\qquad |R_{ik}|\le W_{ik}.
\]
Starting at block one expand to the whole remaining level \(k\) in each branch, starting
with \(K\). The branch using \(V_{ij}\) continues with \(k-j\); the remainder terminates
that branch. Each completed term is a polynomial of affordable cost. In a remainder at
block \(i\), bound all earlier factors as above, the remainder by \(W_{ik}\), and every
later indicator by \(V_{l0}\). The resulting product is nonnegative, and its cost is still
affordable because the sum of the earlier levels and \(k\) is exactly \(K\). Its
expectation under \(\mu\) is therefore exactly its product expectation. The normalized
factors cost at most \(1+2C_0\) at level zero, \(4C_0e^{g_i+\lambda-\lambda j}\) on a
positive-level increment, and \(2C_0 e^{g_i-\lambda k}\) on a remainder. At each
terminating block there are at most \(\binom{K+m_0}{m_0}\) earlier level choices. The two
expectations of the polynomial part cancel and we pay for the remainders under both laws.
This is \eqref{mod:6}. In particular independence of the \emph{competing} law across
blocks is never assumed.

In the opposite direction suppose there are signed deviations \(\Delta_i\) dominated in
modulus by the local reference, vanishing on every marginal through \(D_i+v_i\) on their
respective blocks. Then
\begin{equation}\label{mod:7}
\pi\pm\bigotimes_i\Delta_i
\end{equation}
are admissible through \(\sum_i(D_i+v_i)\). Every support of that total cost has at least
one affordable block, giving zero there. The relative deviations at the joint target
multiply. In applications the local signed deviations need only attain the specified local
deviation in modulus.

\subsection{The sharp finite exponent without domination}

\noindent\emph{Proof of Theorem~\ref{thm:log}.} Put \(R=sh=U^3h^3=(s/U)^{3/2}\to\infty\).
Fix a sufficiently large number \(L\) independently of this limit. Partition the sites
below half into \(m_0=\lfloor R/L\rfloor\) blocks of nearly equal cubic mass, so that
\begin{equation}\label{mod:8}
U_i^3h^3=L+o(1),\qquad U_i/b_i\to\infty,
    \qquad b_i=\max\{c_l:l\text{ in block }i\}.
\end{equation}
These estimates hold uniformly in the block index for fixed \(L\). Indeed split the
ordered list at the first partial sums of cubic mass times \(h^3\) reaching multiples of
\(R/m_0\). Each overshoot is at most \((hb_0)^3=o(1)\). The quantity \(D\) is additive
across the blocks. Choose
\[
    d=L^{1/3}/h,\qquad K=\lfloor s/d\rfloor .
\]

Use the optimal polynomial brackets for the all-success indicator in each block at level
\(D_i+j d\). These exist by finite linear programming duality, since monomials record
failure intersections and the latter determine the prescribed marginals. Take \(e_{ij}\)
to be the larger of the two normalized deviations. We claim that for a numerical constant
\(C_0\), independent of the large fixed \(L\), eventually
\begin{equation}\label{mod:9}
e_{i0}\le C_0,\qquad
    e_{ij}\le C_0\exp(L/3-jL^{1/3})\quad(j\ge0).
\end{equation}
First take any fixed large constant \(C_1\) and \(j\le C_1L^{2/3}\). At fixed \(L\) there
are only finitely many such indices. By \eqref{mod:8} and Theorem~\ref{thm:tables}, their
limits are \(A(j)\), uniformly in the choice of block by subsequences. By \eqref{mod:5}
and the supporting tangent to the convex function \(2x^{3/2}/3\) at \(L^{2/3}\),
\[
    A(j)\le e^{-2j^{3/2}/3}\le \exp(L/3-jL^{1/3}).
\]
The rightmost number is a positive constant at each fixed \(L,j\), so \(C_0=2\) suffices
in this range after the inner limit.

For the remaining levels use the rough bound from Lemma~\ref{lem:rough}, with absolute \(c,C>0\),
\[
    e_{ij}\le C\exp\{-c (u/b_i)\log(1+b_i\sqrt{u/U_i^3})\},
    \qquad u=j d\ge C(U_i+b_i).
\]
For \(j>C_1L^{2/3}\), the last condition holds. Also \(\sqrt{u/U_i^3}\ge\sqrt{C_1/2}\,h\)
eventually. Since \(b_i h\le b_0 h\to0\), choose \(C_1\) sufficiently large to make the
exponent in absolute value at least \(2hu\). This uses monotonicity of the logarithm, with
\emph{no upper restriction on \(j\)}. It proves \eqref{mod:9} with \(C_0=\max(2,C)\). This
part of the proof addresses the possibility that almost the entire budget is spent on a
single block. Applying a fixed-window limit to all these levels would be invalid.

Use \eqref{mod:6} with \(g_i=L/3,\ \lambda=L^{1/3}\). Since \(K L^{1/3}=R+O(L^{1/3})\) and \(K/m_0\to L^{2/3}\),
\[
      \limsup\frac{\log E}{R}
       \le -\frac23+L^{-2/3}
    +O\!\left(\frac{\log(2+L)}{L}\right).
\]
Here \(\binom{K+m_0}{m_0}\le[e(1+K/m_0)]^{m_0}\). Let \(L\to\infty\).

For the reverse use exactly the same partition with excess \(s/m_0\) per block. Its scaled
local level is \(L^{2/3}+o(1)\). By Theorem~\ref{thm:tables} there is a dominated signed
deviation on each block of relative size at least \(A(L^{2/3})/2\) at the target,
eventually uniformly in the block. The two signs in \eqref{mod:7} have the required exact
total budget. Using \eqref{mod:5},
\[
        \liminf \frac{\log E}{R}\ge
    L^{-1}\log(A(L^{2/3})/2)
    \ge -\frac23-O\!\left(\frac{\log(2+L)}{L}\right).
\]
Letting \(L\to\infty\) proves \eqref{mod:1} for both signs and both classes of
competitors. Large costs on the charged sites were handled in Section~\ref{sec:moderate}.
\qed

\section{An exterior saddle for exponential sums}\label{sec:outer}
In this section \(D,L\) refer to the rates of Section~\ref{sec:rates}.
The leading factor depends on the shape of a real phase on its entire
range, while its exponential scale is determined at a single imaginary
saddle. This distinction matters even for equal rates.
\subsection{The outer factor}

Use a conjugation-closed finite multiset of rates in a fixed sector
\(|\arg\lambda_j|\le\theta<\pi/6\), all nonzero, and its space \(V\) of real exponential
sums, with the usual powers \(x^k\) up to multiplicity minus one. Set
\[
 D=2\sum_j\lambda_j^{-1},\quad L^3=2\sum_j\lambda_j^{-3},\quad
 d_j=(L\lambda_j)^{-1},\quad \epsilon=\max|d_j|,\qquad M=D/L .
\]
The two sums are real and positive. Write \(E(S)=\sup\{p(S):p\in V,\ |p|\le1\text{ on
}[0,S]\}\). For a real parameter \(h\to\infty\) impose either of the following conditions:
\begin{itemize}
\item all rates real positive and \(\epsilon h\le\rho\) for \emph{any fixed} \(\rho<1\);
\item rates in the indicated sector and \(\epsilon h\le\rho_\theta\) for a sufficiently
small positive constant depending only on \(\theta\).

\end{itemize}
Define, along the real axis before the poles, with logarithms continued from zero,
\begin{equation}\label{outer:1}
\begin{aligned}
 \Gamma(h)&=\sum_j\left(\log\frac{1+d_j h}{1-d_j h}-2d_j h\right),&
 t&=\Gamma'(h),\qquad I=h t-\Gamma(h),\qquad v=\Gamma''(h)/h,\\
 \chi(u)&=2\sum_j\frac{d_j^3 u^2}{1+(h d_j)^2 u^2},&
 b(u)&=\chi'(u)=4\sum_j\frac{d_j^3 u}{(1+(h d_j)^2 u^2)^2}.
 \end{aligned}
\end{equation}
The derivatives of \(\Gamma\) hold the list fixed.
\begin{theorem}[Exterior evaluation]\label{thm:outer}
Under these hypotheses,
\begin{equation}\label{outer:2}
\boxed{\displaystyle E(D+Lt)=
       \frac{e^{-I}}{2\sqrt v}\,
       \exp\left\{\frac{1}{2\pi}\int_{\mathbb R}
    \frac{\log b(|u|)}{1+u^2}\,du\right\}(1+o(1)).}
\end{equation}
The same value holds for the supremum over the unit ball on the entire half-line. No
separation, common scale, or control of the number of rates is required. If \(t\to\infty,\
\epsilon\sqrt t\to0\), the equation \(\Gamma'(h)=t\) has a unique small-relative solution
\(h\sim\sqrt t\), and
\begin{equation}\label{outer:3}
E(D+Lt)=(1/2+o(1))e^{-I},\qquad
    I=2t^{3/2}/3+O(\epsilon^2t^{5/2}).
\end{equation}
\end{theorem}
Thus replacement of \(I\) by \(2t^{3/2}/3\) in a relative asymptotic needs control of the
higher terms. For example, if all rates are equal, put \(a=h(2N)^{-1/3}\) with \(N=\dim
V\). The factor multiplying \(e^{-I}\) in \eqref{outer:2} reduces to \((1-a)/(2(1+a))\).
This retains information invisible on the critical scale.

\noindent\emph{Proof of Theorem~\ref{thm:outer}.} Write \(R=h^3\), \(\gamma=t/h^2\). We
suppress the sequence index when unambiguous. Constants below may depend on the fixed
sector or on \(\rho\). Along any subsequence pass to a further one such that \(\chi,b\)
have smooth limits \(\chi_*,b_*\) on real compact sets, and \(v\to v_*\). The following
uniform bounds justify the extraction and later passages:
\begin{equation}\label{outer:4}
0<c\le v,\gamma,I/R\le C,\qquad
    \frac{c u}{(1+u^2)^2}\le b(u)\le C u\quad(u>0),\quad |\chi(u)|\le C u^2.
\end{equation}
Indeed \(2\sum d_j^3=1\), \(\sum |d_j|^3\le1/(2\cos(3\theta))\). The arguments of
\(d_j^3/(1+(hd_j u)^2)^2\) lie between \(-\arg d_j\) and \(3\arg d_j\), with the interval
reversed for a negative argument. These estimates and differentiation give the asserted
compactness. For real rates, the series of \(\Gamma\) has positive coefficients starting
with \(h^3/3\); all three estimates at \(h\) follow termwise since \(hd_j\le\rho<1\). For
the sector use the same series with the higher terms bounded by \(O_\theta((\epsilon
h)^2)\) after scaling. The \(t\)-inversion in \eqref{outer:3} follows from the same
expansion and positivity of \(\Gamma''\) throughout the indicated small-relative range.

\subsection{A transform with a one-sided support}

Put \(\phi(u)=\int_0^u\chi(r)\,dr\) on the real axis. The centered multiplier
\[
       B(y)=e^{iMy}\prod_j\frac{1-i d_j y}{1+i d_j y}
\]
has modulus one on the real axis, \(B(ih)=e^{\Gamma(h)}\), and \(B(hu)=\exp(iR\phi(u))\).
The latter follows by logarithmic differentiation. For \(p\) of half-line norm at most
one, extend it by zero to negative times and write
\[
    P(x)=1_{\{x\ge-M\}}p(D+Lx),\quad
    \widehat G=B^{-1}\widehat P,\quad H_n(u)=h^{-1/2}\widehat G(hu).
\]
Our convention is \(\widehat P(y)=\int P(x)e^{-ixy}\,dx\). Partial fractions show \(G\) is
integrable and supported on \((-\infty,0]\), by \eqref{rates:3}. In particular \(H_n\) has
nonnegative Fourier support. With \(K=\mathcal F^{-1}B\), \(P=K*G\). Rescaling gives
\begin{equation}\label{outer:5}
P(-h^2 r)=\frac{\sqrt R}{2\pi}
    \int H_n(u)e^{iR(\phi(u)-ru)}\,du ,
\end{equation}
in distributions. The subscript \(n\) in \(H_n\) indexes the varying systems.

These \(H_n\) are uniformly bounded in the space of tempered distributions. For a Schwartz
test \(\psi\), a change of variables gives
\begin{equation}\label{outer:6}
\langle H_n,\psi\rangle=
       \sqrt R\int_{\mathbb R}P(-h^2r)
    \int_{\mathbb R}\psi(u)e^{iR(ru-\phi(u))}\,du\,dr.
\end{equation}
The \(L^1\) norm of a Fourier transform is at most \(C\|f\|_2^{1/2}\|f'\|_2^{1/2}\) by
splitting frequencies and Cauchy--Schwarz. Thus
\begin{equation}\label{outer:7}
|\langle H_n,\psi\rangle|
    \le C\|\psi\|_2^{1/2}
    (\|u^2\psi\|_2+R^{-1}\|\psi'\|_2)^{1/2}.
\end{equation}
Take a subsequential limit \(H\) in distributions. The same estimate without the
derivative term shows that \(H\) is locally \(L^2\), with no point mass at zero. Its
Fourier support is still nonnegative. In particular the distributions \(G_n^\circ=\mathcal
F^{-1}H_n\) are supported on the nonpositive half-line and are uniformly bounded by a
fixed Schwartz seminorm. This use of a weak limit avoids assuming a uniform \(L^1\) norm
for the individual \(G\)'s.

\subsection{Reality and the loss of all higher harmonics}\label{sub:harmonics}

For \(r\) in a compact subinterval of \((0,\sup_{u>0}\chi_*(u))\), write
\(y_n(r)=\chi^{-1}(r)>0\) and \(\Theta_n(r)=r y_n(r)-\phi(y_n(r))\) for large \(n\). All
fixed derivatives are uniformly bounded, \(\Theta_n'=y_n\), and \(y_n\) is bounded away
from zero there. Extract weak-star limits \(A_m(r)\) of
\[
    P(-h^2r)e^{imR\Theta_n(r)}\qquad(m\in\mathbb Z)
\]
on all such compacts. Reality gives \(A_{-m}=\overline{A_m}\).

We claim \(A_m=0\) for every \(m\ge2\). Test \eqref{outer:5} against
\(a(r)e^{imR\Theta_n(r)}\) for smooth \(a\) compactly supported in this range. The
integral has phase
\[
    \phi(u)-ru+m\Theta_n(r).
\]
Outside a small fixed neighborhood of \(u=m y_n(r)\) on the support, integrate by parts in
\(r\). This yields \(O(R^{-j})\) in any prescribed Schwartz seminorm in \(u\), for any
\(j\), by taking more integrations to absorb fixed derivatives and polynomial weights.
Here \(|m y_n-u|\gg1+|u|\) on that complement with a constant depending on the
neighborhood, and the derivatives of \(\phi\) have uniform polynomial bounds on the real
line by \eqref{outer:1}. Insert a smooth cutoff for the neighborhood. There \(\chi(u)-r\ge
c>0\) uniformly, since \(\chi(m y_n)-\chi(y_n)\) has a positive minimum by
\eqref{outer:4}. In the pairing with \(G_n^\circ(w)\) the phase acquires the term
\(-wu/R\). For \(w\le0\), its \(u\)-derivative is at least \(c+|w|/R\). Integrate by parts
in \(u\) arbitrarily often, multiplying the resulting function of \(w\) by a smooth cutoff
equal to one for \(w\le0\) and zero for \(w\ge1\). The resulting bounds are
\(O_j((R+|w|)^{-j})\) for any fixed number of \(w\)-derivatives, since the \(u\)-range is
compact. These estimates and \eqref{outer:7} absorb the prefactor \(\sqrt R\). This proves
the claim.

For every real trigonometric polynomial \(Q\ge0\), test the inequality
\[
    -Q(R\Theta_n)\le P(-h^2r)Q(R\Theta_n)\le Q(R\Theta_n)
\]
against nonnegative smooth functions of \(r\). Each nonconstant harmonic of
\(Q(R\Theta_n)\) tends weakly to zero by integration by parts. Applying the inequality to
the translates of the nonnegative Fej\'er kernels and passing to the limit in their orders
gives, almost everywhere,
\begin{equation}\label{outer:8}
|A_0(r)+2\Re(e^{i\alpha}A_1(r))|\le1
    \quad(\alpha\in\mathbb R),\qquad |A_1|\le1/2.
\end{equation}
One may use only rational angles and then continuity. Bounding just the first coefficient
of an arbitrary real function of modulus one would give a weaker constant. The exclusion
of the other harmonics is essential.

For a smooth \(\psi\) supported on a compact subinterval of \(u>0\), apply stationary
phase in the inner integral of \eqref{outer:6}. Its leading term, after multiplication by
\(\sqrt R\), is
\[
    (2\pi/b(y_n(r)))^{1/2}\psi(y_n(r))
    e^{iR\Theta_n(r)-i\pi/4}.
\]
This holds with error \(o(1)\) in \(L^1(dr)\). Indeed enlarge the support interval
slightly with a margin on each side. Outside its image under \(\chi\), nonstationary
integration by parts twice gives a rapidly vanishing integrable bound. Inside, the second
derivative has a uniform margin from zero by \eqref{outer:4}, and all derivatives are
bounded on a slightly larger compact. The usual quadratic change at the stationary point,
with a smooth cutoff of fixed small width, then gives the uniform expansion even where
\(\psi\) vanishes. Passing to the limit and changing variables \(r=\chi_*(u)\) yields
\[
      H(u)=\sqrt{2\pi b_*(u)}e^{-i\pi/4} A_1(\chi_*(u)) \quad (u>0)\text{ a.e.}
\]
Together with symmetry and \eqref{outer:7} this proves the boundary estimate
\begin{equation}\label{outer:9}
|H(u)|\le m(u):=\sqrt{\pi b_*(|u|)/2}\quad\text{a.e.}
\end{equation}

\subsection{Evaluation at the exterior saddle}

The exact value at the growing level is recovered from one interior value of the limiting
analytic function. We detail the uniformity since \(M\) and the number of small rates have
no prescribed upper bounds. For a fixed smooth cutoff \(\zeta(w)\) equal to one near
\((-\infty,0]\), zero for \(w\ge1\), the following convergence holds in Schwartz space:
\begin{equation}\label{outer:10}
\sqrt h\, e^I K(t-w/h)\zeta(w)
    \longrightarrow (2\pi v_*)^{-1/2} e^w\zeta(w).
\end{equation}
In the inversion integral use \(y=h z\). At \(z=i\) the exponent \(iR(\phi(z)+\gamma z)\)
is \(-I\), its derivative vanishes, and its second derivative is \(-Rv\), because
\(\chi(i)=-\gamma\) and \(b(i)=iv\). The remaining factor is \(e^{-iwz}\). All third
derivatives of the exponent divided by \(R\) are uniformly bounded near the saddle.

Here is a contour and global bound. Take \(z=u+i\) for \(|u|\le C_2\), bending up to
height \(1+\alpha(|u|-C_2)\) outside, for a fixed small \(\alpha>0\) and sufficiently
large fixed \(C_2\). For a real list, the loss in \(\log|B|\) relative to \(z=i\) on the
horizontal portion is
\[
   \frac12\sum_j\log\left(\frac{1+(x_j u/(1-x_j))^2}{1+(x_j u/(1+x_j))^2}\right)
    \ge c R u^2/(1+u^2),\qquad x_j=h d_j .
\]
Indeed \(\log(a/b)\ge(a-b)/a\) for \(a\ge b>0\), and \(\sum x_j^3=R/2\). For the sector,
first fix \(C_2,\alpha\) as below, then make \(\rho_\theta\) small enough. On the fixed
horizontal segment \(\phi(z)\) is \(z^3/3\) up to a function with \(C^2\) norm
\(O_{C_2,\theta}(\rho_\theta^2)\) by the power series. The real part of \(i\phi(u+i)\) has
derivative zero at zero and second derivative \(-2+O_{C_2,\theta}(\rho_\theta^2)\). This
gives the required strict loss on that segment as well.

Choose \(\alpha\) and \(C_2\) so \(3\theta+2\arctan(\alpha+1/C_2)<\pi/2\). For \(|u|\ge
C_2\) and \(z=u+ia\) from height zero to the bent contour, each term of
\[
     \Re \chi(z)=2\sum_j
       \frac{\Re(d_j^3 z^2)+h^2 |d_j|^4|z|^4\Re d_j}
    {|1+(hd_j)^2 z^2|^2}
\]
is positive. In fact \(\Re\chi(z)\gg_\theta u^2/(1+(\epsilon h)^2u^2)\), by the positive
angular margin and \(\sum |d_j|^3\ge1/2\). The formula includes the real-rate case. No
poles or zeros are crossed in these zones. In the central rectangle, for real rates the
poles lie above height one, and for the other lists the smallness of \(\rho_\theta\)
suffices. By integrating \(\partial_a\log|B(h(u+ia))|=-R\Re\chi(u+ia)\), and using
\(\gamma\gg1\), the bent portions have exponential loss at least \(cR(1+|u|-C_2)\) for the
full integrand relative to the saddle, apart from the factor \(e^{a w}\). In particular
the horizontal estimate at \(|u|\ge C_2\) needed here follows directly by integrating the
positive lower bound from height zero to one and using \(\Gamma(h)>0\). The equality of
the contour integral and \(K\) in this region follows by pairing first with smooth
compactly supported tests of the spatial variable in \(x>0\). Their transforms decay to
all orders on the vertical ends with no exponential growth at positive height. Then pass
to the absolutely convergent integral as in Section~\ref{sub:rates3}.

The factor \(e^{a w}\) and its derivatives in \(w\) are harmless for \(w\le1\) since
\(a\ge1\). After removing \(e^{-I}\) and including the inversion prefactor \(h\sqrt
h/(2\pi)=\sqrt R/(2\pi)\), put \(u=x/\sqrt R\) on the central segment. The Gaussian
integral yields \eqref{outer:10} uniformly with each fixed number of \(w\)-derivatives on
compact sets. All such expressions are bounded by \(C_j e^w\) for \(w\le0\) by the same
contour estimates, proving convergence with all polynomial weights.

Since \(G_n^\circ(w)=(h\sqrt h)^{-1}G(w/h)\), the convolution \(P=K*G\) gives
\begin{equation}\label{outer:11}
e^I P(t)\longrightarrow
       \frac{1}{\sqrt{2\pi v_*}}\langle\mathcal F^{-1}H(w),e^w\zeta(w)\rangle
       =\frac{H(i)}{\sqrt{2\pi v_*}}.
\end{equation}
Here \(H(z)\) on the open upper half-plane is the Fourier--Laplace extension of its
boundary distribution. The convention in \eqref{outer:11} uses \(e^{-izw}\) on the support
\(w\le0\). The point mass in \(K\) at \(-M\) is outside every evaluation in
\eqref{outer:10}.

By \eqref{outer:9} and the one-sided Fourier support, \(H(z)/(1-iz)^2\) is bounded
analytic with its indicated boundary function. For clarity, multiplication by
\((1-iu)^{-2}\) preserves nonnegative spectrum, by convolution against a reflected
exponentially decaying function under the inverse transform. The boundary quotient is
bounded by \eqref{outer:4} and \eqref{outer:9}, so its Poisson extension is bounded
analytic by Section~\ref{sub:airy1} and agrees with the Fourier--Laplace extension. The
submean inequality for the logarithm of a bounded analytic function gives
\begin{equation}\label{outer:12}
|H(i)|\le \exp\left\{\frac1\pi\int
    \frac{\log m(u)}{1+u^2}\,du\right\}.
\end{equation}
Indeed map the half-plane to the disk with \(i\) at the center, use Jensen's inequality
for \(\log|\cdot|\) on concentric circles, then apply reverse Fatou using boundedness
above. The subtracted logarithm \(2\log|1-iu|\) has Poisson mean \(2\log2\) at \(i\), so
cancels. The bounds \eqref{outer:4} ensure integrability of \(\log m\) with that weight.
Equations \eqref{outer:11} and \eqref{outer:12} give the upper bound in \eqref{outer:2}
for the half-line unit ball. By Theorem~\ref{thm:rates} the prefix and half-line unit
balls already coincide for all sufficiently large indices at this level, since
\(\epsilon\to0\) and \(t\to\infty\).

\subsection{Sharpness with exactly the prescribed rates}\label{sub:amplitude}

Take a fixed smooth boundary function \(H^\circ\) with
\(H^\circ(-u)=\overline{H^\circ(u)}\), nonnegative Fourier support, \(|H^\circ|\le m\),
vanishing to order at least two at zero and decaying with its derivatives at least as
\(O((1+|u|)^{-6})\). Such functions have \(H^\circ(i)\) arbitrarily near the right side of
\eqref{outer:12}, real positive. Explicitly take
\[
     H_0(z)=c\,(-iz)^2/(1-iz)^8 .
\]
By \eqref{outer:4} a sufficiently small \(c>0\) makes \(m_0=|H_0|\le m\) on the boundary.
For any even smooth \(f\) supported in a compact set away from zero with \(0\le
f\le\log(m/m_0)\), take
\[
    H^\circ(z)=H_0(z)\exp\left(\frac1{\pi i}
    \int_{\mathbb R}\frac{f(u)}{u-z}\,du\right).
\]
The exponential has boundary modulus \(e^{f}\), is bounded analytic, and has real positive
value at \(i\) by symmetry. Boundary smoothness follows by differentiating the principal
value after subtracting the local constant, or by Fourier inversion of the
positive-frequency part of \(f\). At infinity the Cauchy integral and its derivatives have
inverse-power decay. Use even cutoffs exhausting \(\mathbb R\setminus\{0\}\) times
\(\log(m/m_0)\), which is smooth there by \eqref{outer:4}. The mean of \(\log m_0\) is
\(\log H_0(i)\), using the same elementary logarithmic integrals as in \eqref{outer:12}.
Dominated convergence proves the assertion on \(H^\circ(i)\).

Set
\[
 p_n^\circ(-h^2 r)=\frac{\sqrt R}{2\pi}\int_{\mathbb R}
    H^\circ(u)e^{iR(\phi(u)-ru)}\,du .
\]
In the centered variable \(x=-h^2r\), restriction to \(x\ge-M\) belongs exactly to \(V\)
after the change to time \(D+Lx\). In fact this is \(K*G^\circ\), with \(G^\circ(w)=h\sqrt
h\,(\mathcal F^{-1}H^\circ)(hw)\) continuous, rapidly decaying and supported on \(w\le0\).
In particular it vanishes at zero. The point mass of \(K\) therefore gives zero for
\(x\ge-M\). The remaining partial fractions of \(K\) give the prescribed
polynomial-exponential space by translation. Only this restriction is used as the
competitor. For its exterior evaluation use this convolution with \(G^\circ\) directly in
\eqref{outer:10}, since the arbitrary extension to \(x<-M\) need not be the zero
extension. This gives \eqref{outer:11} with \(H^\circ\).

We verify
\begin{equation}\label{outer:13}
\sup_{r\in\mathbb R}|p_n^\circ(-h^2 r)|\le1+o(1).
\end{equation}
On each dyadic interval \([a,2a]\), \(a>0\), the second derivative bound \eqref{outer:4}
and the elementary van der Corput estimate bound the corresponding contribution by
\[
    C\frac{1+a^2}{\sqrt a}
    \left(\sup|H^\circ|+\int_a^{2a}|(H^\circ)'|\right),
\]
independently of \(R,r\). For instance split where the absolute first derivative is below
\(\sqrt{\inf b/R}\), using monotonicity on this interval, and integrate by parts on the
two other intervals. This proves the estimate. At zero the bound is \(O(a^{3/2})\), and at
infinity it is \(O(a^{-7/2})\) or smaller. The reflected intervals have the same bounds.
Thus both tails can be made uniformly small, also with smooth dyadic cutoffs. On the
remaining compact annulus the two stationary points have conjugate contributions. The same
uniform stationary phase as in \eqref{outer:6}, now with the opposite sign, gives modulus
at most
\[
    \frac{2|H^\circ(y_n(r))|}{\sqrt{2\pi b(y_n(r))}}+o(1)
    \ \le 1+o(1)
\]
where there is a stationary point in the enlarged positive annulus. A cutoff of modulus at
most one retains the estimate, and outside the enlarged image nonstationary integration by
parts is uniform. This proves \eqref{outer:13} by removing the annular cutoffs last.

Normalize the competitor by \(\max(1,\|p_n^\circ\|_\infty)\) on the permitted interval.
Equations \eqref{outer:11}--\eqref{outer:13} give the reverse estimate on the chosen subsequence, on
letting \(H^\circ(i)\) increase to the bound in \eqref{outer:12}. The log integral for
\(b\) converges to that for \(b_*\) by \eqref{outer:4}, whose majorants are integrable
against the Poisson density. The factor is bounded above and away from zero. Since every
subsequence admits this argument, \eqref{outer:2} holds on the whole sequence. \qed

\subsection{The moderate range and the equal-rate case}

If \(\epsilon h\to0\) then \(b_*(u)=2u\) on \(u>0\) and \(v_*=2\). The mean of \(\log
|u|\) for the Poisson density at \(i\) is zero by the change of variable \(u\mapsto1/u\);
this yields the factor \(1/2\). With equal real rates, \(b(u)=2u/(1+a^2u^2)^2,\
v=2/(1-a^2)^2\). The Poisson mean of \(\log(1+a^2u^2)\) is \(2\log(1+a)\). This gives the
asserted factor \((1-a)/(2(1+a))\). These logarithmic integrals also follow by
differentiating with respect to \(a>0\) and taking the limit at zero.

\section{The relative tail for finite tables}\label{sec:tail}

For the two extrema under \(0\le\mu\le2\pi\) use subscripts \(m_2,M_2\).
Reflection \(\mu\mapsto2\pi-\mu\) gives
\(1-m_2(B)=M_2(B)-1\) at every finite index. Without the bound, the
two numbers can differ: two bits of bias \(1/4\), unit prices and
budget \(3/2\) give \(\mu(00)=1/2+\mu(11)\in[1/2,3/4]\), so that the
deviations are \(1/9\) and \(1/3\).

\begin{theorem}[Unrestricted relative tail]\label{thm:relative}
For \(U>0\), \(t=(B-D)/U\to\infty\) and \(b_0t^2/U\to0\), put
\(e_t=\tfrac12\exp(-2t^{3/2}/3)\). Then
\begin{equation}\label{tail:1}
 1-m(B)\sim M(B)-1\sim 1-m_2(B)=M_2(B)-1\sim e_t .
\end{equation}
No upper bound on the costs of sites with \(p_i\ge1/2\) is needed.
\end{theorem}

We construct two dominated laws first. Section~\ref{sec:unrestricted}
proves the upper bound on the deviations for arbitrary laws. By the
conditioning and signed lifting argument of Section~\ref{sec:moderate},
we may work throughout with \(p_i<1/2\). Set
\begin{equation}\label{eq:balance}
\begin{gathered}
 v_i=p_i(1-p_i),\quad \alpha_i=1-2p_i,\quad r_i=p_i/(1-p_i),\\
 h=\sqrt t/U,\quad x_i=hc_i,\quad \delta=\max_i x_i,\qquad
 R=\sum_i v_i\alpha_i x_i^3=t^{3/2}=h(B-D).
\end{gathered}
\end{equation}
Thus \(R\to\infty\) and \(\delta R\to0\).

\subsection{An amplitude and two signed competitors}
For every \(\eta>0\) there is a smooth complex function \(H\) on the real axis, analytic
in the upper half-plane, with
\begin{equation}\label{tail:2}
\begin{gathered}
 H(-u)=\overline{H(u)},\quad
 |H(u)|\le\sqrt{\pi |u|},\quad
 H(i)\ge (1-\eta)\sqrt\pi,\qquad H(u)=O(u^2)\quad(u\to0),\\
 H(u+ia)=O((1+|u|)^{-6})\quad(0\le a\le1).
 \end{gathered}
\end{equation}
Its boundary derivatives have the same decay at infinity, and its Fourier transform is
supported on \([0,\infty)\). Use Section~\ref{sub:amplitude} with \(m(u)=\sqrt{\pi|u|}\).
For example start at \(c(-iz)^2/(1-iz)^8\) below this modulus, and multiply by the
exponential of the analytic completion of a smooth even exhaustion from below of the log
modulus deficit. Its value at \(i\) tends to \(\sqrt\pi\) by the Poisson mean of
\(\log|u|\). This construction is independent of all finite lists.

Take \(H\) of \eqref{tail:2}, and set
\[
 V_i(w)=\frac{r_i+w}{1+r_i w},\qquad
 F_i(z)=e^{-i\alpha_i z}V_i(e^{iz}),\qquad
 z_A=\sum_{i\in A}\alpha_i x_i,\qquad R_A=\sum_{i\notin A}v_i\alpha_i x_i^3.
\]
Define real numbers and signed masses by
\begin{equation}\label{tail:6}
T_A=\frac{\sqrt R}{2\pi}\int_{\mathbb R}H(u)
    e^{i(R-z_A)u}\prod_{i\notin A}F_i(x_i u)\,du,\qquad
    \Delta(A)=\pi(A)(-1)^{|A|}T_A .
\end{equation}
Reality follows by conjugation. For an intersection \(J\), summing over \(A\supseteq J\)
gives, apart from constants and \(H\), the factor
\[
    e^{iu(R-\sum_i\alpha_i x_i)}
    \prod_{i\notin J}(V_i(e^{i x_i u})-r_i).
\]
The remaining factors have absolutely convergent series starting at frequency \(x_i\),
since \(r_i<1\). The minimal frequency is \(R+hD-hc(J)=h(B-c(J))\ge0\) for every measured
intersection. Since \(H\) is integrable with nonnegative Fourier support, \(\widehat
H(0)=0\) by continuity. This proves all the required cancellations, including exact ties
and the empty intersection.

We claim \(\sup_A|T_A|\le1+o(1)\). On the real line each \(F_i\) has modulus one. On
\(|x|\le c_0\) for a small absolute \(c_0\), writing \(F_i=e^{i\beta_i}\), one has
\[
 \beta_i'(x)=\frac{\alpha_i(1-\alpha_i^2)\sin^2(x/2)}
    {1-(1-\alpha_i^2)\sin^2(x/2)},\qquad
 \beta_i(x)=v_i\alpha_i x^3/3+O(v_i\alpha_i |x|^5).
\]
The Taylor bounds hold with any fixed number of derivatives on smaller compact sets, and
\(\beta_i''(x)\asymp v_i\alpha_i x\) on \(0<x\le c_0\). The integral outside \(|u|\le
c_0/\delta\) is \(O(\sqrt R\,\delta^5)=o(1)\).

If \(R_A<R/2\) then \(z_A\ge 2R/\delta^2\), since \(R-R_A\le\delta^2 z_A/4\). In the
remaining integral the derivative of the phase differs from \(R-z_A\) by at most \(C R
c_0^2/\delta^2\). Choose \(c_0\) small. On each half the derivative is monotone and its
absolute value is at least \(c R/\delta^2\), so the first derivative estimate times
\(\sqrt R\) gives \(o(1)\).

If \(R_A\ge R/2\), the absolute second derivative on a positive or negative dyadic annulus
of inner radius \(a\) within the retained range is at least \(cR a\). The tails near zero
and near infinity contribute uniformly little by the second derivative estimate, with
bounds \(O(a^{3/2})\) and \(O(a^{-11/2})\) respectively, using \eqref{tail:2} and the
derivative decay. A final partial annulus obeys the same bound. On any fixed compact
annulus one can pass to a subsequence with \(z_A/R\) bounded or tending to infinity. In
the latter case the derivative is bounded away from zero after division by \(R\), giving
\(o(1)\) by integration by parts. In the former case \(R_A/R=1+o(1)\), and the phase
divided by \(R\), apart from its linear part, converges smoothly to \(u^3/3\). The two
stationary points have opposite signs, equal curvature in modulus and conjugate
contributions. Uniform stationary phase with a smooth cutoff of modulus at most one on the
annulus, as in Section~\ref{sub:amplitude}, gives
\[
    |T_A|\le \frac{2|H(y)|}{\sqrt{2\pi(2y)}}+o(1)\le1+o(1)
\]
for a positive stationary point \(y\) in a slightly enlarged annulus, with only \(o(1)\)
from the compact portion if there is none. The omitted tails can be made arbitrarily small
independently of the subsequence. This proves the claim. In the displayed bound one takes
the compact portion first and then removes the cutoffs.

Finally let \(A=\varnothing\). Shift the line in \eqref{tail:6} to \(u+i\), using
analyticity in the upper half-plane, the decay of \eqref{tail:2}, and the maximum of
\(|V_i|\) on circles at the positive real point. On the shifted line,
\[
        \log\prod_i F_i(i x_i)=R/3+O(R\delta^2).
\]
The factors are positive there at the center. On \(|u|\le c_0/\delta\), the ratio of the
product modulus to its central value is at most \(e^{-c R u^2}\). Indeed for \(r=r_i,\
z=e^{-x_i}\) one has the exact identity
\[
   1-\frac{|V_i(ze^{ix_i u})|^2}{V_i(z)^2}
   =\frac{4rz(1-r^2)(1-z^2)\sin^2(x_i u/2)}
    {(r+z)^2((1+rz)^2-4rz\sin^2(x_i u/2))}.
\]
The right side is at least \(c v_i\alpha_i x_i^3 u^2\) in that range. Elsewhere the ratio
is at most one, so the omitted normalized tail is \(O(\sqrt R\,\delta^5)\). For
\(u=y/\sqrt R\) with fixed \(y\), the complex logarithm of the full phase factor is
\[
    iR(u+i)+iR(u+i)^3/3+O(R\delta^2)
    =-2R/3-y^2+o(1).
\]
Dominated convergence now gives
\begin{equation}\label{tail:7}
T_\varnothing=e^{-2R/3}
    \left(\frac{H(i)}{2\sqrt\pi}+o(1)\right).
\end{equation}
The two laws \(\pi\pm\Delta/\max(1,\sup_A|T_A|)\) are nonnegative, dominated by \(2\pi\),
with every measured marginal unchanged. By \eqref{tail:2} and \eqref{tail:7} let
\(\eta\downarrow0\) to obtain the lower bound for both deviations in \eqref{tail:1}.

\section{Recovering the unrestricted deviation}\label{sec:unrestricted}

For an arbitrary law the diagonal Fourier sum need not be bounded.
Truncating its coefficients restores boundedness but destroys the
spectral support. We therefore split the frequency into two variables
and use half the available budget in each. This permits two separate
operations: removing higher harmonics on the real axis and evaluating
the empty cell by a residue. The second operation requires a different
truncation at each order of an expansion in squares.

\subsection{Conditioning and uniform truncation}

Continue with \eqref{eq:balance}. In this section \(L\) is the standard
deviation in the rescaled table. Write
\[
 \begin{gathered}
 Y=\sum_i x_iX_i,\quad \lambda=\mathbb E_\pi Y,\quad
 L^2=\sum_i v_i x_i^2,\quad b=hB=2\lambda+R,\\
 x(A)=\sum_{i\in A}x_i,\quad z_A=\sum_{i\in A}\alpha_i x_i,\quad
 N_A=|A|,\qquad D_A=\mu(A)/\pi(A)-1.
 \end{gathered}
\]
Thus \(L^2\ge R/\delta\) and \(R/L\le\sqrt{\delta R}\to0\).
The subscript \(-J\) denotes deletion of the sites of \(J\).

\paragraph{Conditional squares.}
If \(x(J)\le b\), condition on all sites of \(J\) failing and write
\(b_J=(b-x(J))/2\). The conditional density on the complement at
\(A'\) is \(1+D_{J\cup A'}\). On this complement let
\(\pi_0=\pi_{-J}(\varnothing)\), and use \(P_f\) from
\eqref{word:T} with prices \(x_i\). If \(f(y)=g(b_J-y)\) with
\(\supp g\subset[\omega,\infty)\), then for \(T\subseteq J^c\) with
\(x(T)\le2\omega\) we have, under either the conditional or the
complementary product law,
\begin{equation}\label{eq:cond}
 \frac{\mathbb E X_T |P_f|^2}{\pi_0}
 =\left(\prod_{i\in T}v_i\right)
 \mathbb E_{\pi_{-(J\cup T)}}
   |\Delta_T f(Y_{-(J\cup T)})|^2 .
\end{equation}
Indeed the union of any two supports, together with \(J,T\), costs at
most \(x(J)+2(b_J-\omega)+x(T)\le b\). If \(b_J<\omega\) the
polynomial vanishes. The product-law identity is \eqref{word:T};
polarization gives the bilinear version.

\paragraph{Individual words.}
When \(L_{-A}^2\ge L^2/2\) and \(\delta z_A/L^2=o(1)\),
\begin{equation}\label{eq:cell}
 \frac{\mu(A)}{\pi(A)}
 \le \Pr_\pi\{Y_{-A}\le\lambda_{-A}+(R-z_A)/2\}^{-1}
 \le C\exp(C z_A^2/L^2).
\end{equation}
The cutoff is \(b_A\ge0\) since
\(\lambda_{-A}\ge L_{-A}^2/\delta\). Take the square on the complement
with input \(1_{(-\infty,b_A]}\), divided before squaring by its product
mean, and multiply by \(X_A\). This gives the first inequality.
For the second, tilt the complementary law by \(e^{-\theta Y_{-A}}\)
to lower its mean by \(z_A/2+4L\). This is possible with
\(0\le\theta\le C(z_A+L)/L^2\): throughout this interval
\(\theta\delta=o(1)\), so all variance ratios tend uniformly to one
and the derivative of the mean is minus the variance. Under the tilt
the interval of radius \(3L\) at the new mean has mass at least \(1-2/9\)
and lies below the cutoff. Changing back and using Jensen's inequality
gives probability at least
\((1-2/9)e^{-\theta(z_A/2+7L)}\). If \(z_A=o(L)\), the probability is
at least \(1/2-o(1)\) by Berry--Esseen with error \(O(\delta/L)\).

\paragraph{A maximum over subproblems.}
For a fixed table force all sites in any set \(A\) to fail, deduct
\(x(A)\) from the budget and allow every matching law on the remaining
table. Keep the subproblems with
\[
 R-z_A>0,\qquad R_A=\sum_{i\notin A}v_i\alpha_i x_i^3>0,\qquad
 R'=(R-z_A)^{3/2}/\sqrt{R_A}\ge1 .
\]
Let \(\mathcal M\) be the maximum of 1 and all
\(e^{2R'/3}|D'_\varnothing|\) on these subproblems. The original one
occurs for \(A=\varnothing\). The maximum is finite by compactness.
Rescale the remaining prices and budget by
\(\gamma=\sqrt{(R-z_A)/R_A}\le1\), since \(R-R_A\le\delta^2 z_A/4\).
The new excess and cubic sum both equal \(R'=\gamma(R-z_A)\le R\).
If a further set \(T\) is forced, the two quantities before rebalancing
are
\[
 \gamma(R-z_{A\cup T}),\qquad \gamma^3 R_{A\cup T}.
\]
Their powers \(3/2\) and \(1/2\) cancel the scale in the quotient.
Thus every nested problem may use the original \(\mathcal M\).

Under the variance condition in \eqref{eq:cell}, for \(z_A=o(L^2)\),
\begin{equation}\label{eq:absorb}
 e^{2R/3}|D_A|\le C\mathcal M e^{C z_A}.
\end{equation}
For \(z_A\le R/2\) condition on \(A\). The empty-word ratio on the
complement is the original word ratio, and
\(R'\ge R(1-z_A/R)^{3/2}\ge R-3z_A/2\), with \(R'\ge1\) eventually.
For \(z_A>R/2\) use \eqref{eq:cell} directly.

\paragraph{Two truncations.}
Choose \(\eta\to\infty\) with \(\eta R=o(L)\) and \(\eta\delta^2=o(1)\),
for instance \(\min(\sqrt{L/R},1/\delta)\), and set
\[
 w_i=\alpha_i x_i+R/L^2\le2\delta,\qquad
 W_A=\sum_{i\in A}w_i,\qquad \sum_i v_i x_i^2 w_i=2R .
\]
Group the sites into \(\mathcal I_j=\{i:2^{-j}\delta<w_i\le2^{1-j}\delta\}\),
\(j\ge0\), with \(L_j^2=\sum_{i\in\mathcal I_j}v_i x_i^2\).
Call a forced set \(J\) admissible for the expansion if
\[
 |J\cap\mathcal I_j|\le K_j=\lceil\eta(L_j^2+1+j)\rceil
 \quad\text{for all }j.
\]
Such \(J\) have \(N_J=O(\eta L^2)\) and \(W_J=O(\eta R)\).
Indeed \(w_i\ge R/L^2\) bounds the group indices by \(O(1+\log L)\),
and \(\sum_j2^{-j}\delta L_j^2\le2R\). Hence
\(L_{-J}^2\sim L^2\), and \(x(J)\le b\) since
\(b-x(J)=2\lambda_{-J}+R-z_J\) and \(z_J=o(L)\).
Take \(C_0\) large enough that \(N_J\le N_*/4,\ W_J\le Q/4\), where
\(N_*=C_0\eta L^2,\ Q=C_0\eta R\).

Separately truncate the output word at order \(k\):
\[
 D_A^k=D_A\,1_{\{N_A\le N_*,\ W_A\le Q+8\delta k\}} .
\]
Superscripts here denote truncation, not powers. For fixed \(C_1\)
and \(0\le k\le\lceil C_1 L^2\rceil\) the variance loss is
\(O(\eta\delta^2 L^2)\), and \(z_A\le Q+8\delta k=o(L^2)\) on the
retained words. Since \((Q+8\delta k)^2/L^2=o(1)+O_{C_1}(\delta^2 k)\),
\eqref{eq:cell} gives
\begin{equation}\label{eq:truncate}
 \|D^0\|_\infty\le1+o(1),\qquad
 \|D^k\|_\infty\le C\exp(C_{C_1}\delta^2 k).
\end{equation}

\subsection{A kernel with two frequency variables}

Put \(u=s+d,\ v=s-d\), and define
\[
 \begin{gathered}
 a_i(u)=1-p_i+p_i e^{ix_i u},\quad l_i(u)=\sqrt{v_i}(1-e^{ix_i u}),\\
 \beta_i=2v_i(\cosh x_i-1),\qquad \mathcal C_i=1+\beta_i .
 \end{gathered}
\]
For arbitrary word weights \(F_A\) form
\begin{equation}\label{eq:kernel}
 K_F(u,v)=e^{-ibs}\sum_A F_A
 \prod_{i\notin A}\frac{a_i(u)a_i(v)}{\mathcal C_i}
 \prod_{i\in A}\frac{l_i(u)l_i(v)-\beta_i e^{ix_i s}}{\mathcal C_i}.
\end{equation}
In the expansion let \(J\) collect the sites at which the negative term
was selected. If \(\rho\) selects sites independently with probabilities
\(\beta_i/\mathcal C_i\), then
\begin{equation}\label{eq:expand}
 K_F=\sum_J(-1)^{N_J}\rho(J)e^{-ib_J(u+v)}
 \sum_{A'\subseteq J^c} F_{J\cup A'}\xi_u^{(-J)}(A')\xi_v^{(-J)}(A').
\end{equation}
Here \(\xi_u^{(-J)}\) is the product vector on the complement with
entries \(a_i(u),l_i(u)\); its norm at real frequencies is one.
At \(A'\) its value is
\(\sqrt{\pi_{-J}(A')/\pi_0}\,P_{e^{iu\,\cdot}}(A')\).
Write \(K_F^g\) for \eqref{eq:expand} restricted to admissible \(J\).

We need two bounds, one for all frequencies and the other on compact
sets. First, for a fixed Schwartz seminorm \(\mathcal N\),
\begin{equation}\label{eq:schwartz}
 L\left|\iint K_F^g(u,v)\Psi(u,v)\,du\,dv\right|
 \le C\|F\|_\infty\mathcal N(\Psi).
\end{equation}
On any remaining table of variance comparable to \(L^2\), the cost
probability of a unit interval is \(O(1/L)\) by Berry--Esseen.
Summing the one-dimensional Sobolev bound over these intervals gives
\(\mathbb E|f(Y)|^2\ll \|f\|_{H^1}^2/L\), also for translations and
reflections. For a product \(\Psi=\phi_1\otimes\phi_2\), the isometry
in \eqref{word:T} and Cauchy--Schwarz give the right side with
\(\|\widehat\phi_1\|_{H^1}\|\widehat\phi_2\|_{H^1}\) in place of
\(\mathcal N\); the shift by \(b_J\) costs nothing. In general invert
\((1+u^2)^2(1+v^2)^2\Psi\) by Fourier inversion. The modulated factors
\((1+u^2)^{-2}\) have transforms with uniformly bounded \(H^1\) norm,
and the \(L^1\) norm of the inversion coefficients is controlled by
a fixed seminorm. This proves \eqref{eq:schwartz}.

Second, on each fixed real compact set,
\begin{equation}\label{eq:diag}
 |K_F^g|\le C\|F\|_\infty e^{-cL^2d^2},\qquad
 |K_F^g-K_F|\le o(1)\|F\|_\infty e^{-cL^2d^2}.
\end{equation}
To prove this before truncation put
\(C_s=\cos(x_i s), C_d=\cos(x_i d), H_i=\cosh x_i-1\).
Bounding \(|a_i(u)a_i(v)|\) by the mean of the two squares shows
that the deficit from one of the local sum of absolute coefficients
in \eqref{eq:kernel} is at least
\[
 \frac{2v_i}{\mathcal C_i}
 \min\{(1+C_s)(1-C_d),\ (1-C_s)(1+C_d)+2H_i\}.
\]
Indeed the minimum equals \(1+H_i-C_s C_d-|C_s-C_d-H_i|\).
Both branches dominate \(c x_i^2d^2\) on the compact set.

Truncate within each group before pairing with \(F\). Regard the
coefficients indexed by the output word as a vector with its \(\ell^1\)
norm. In a group the omitted vector has norm bounded using, for any
fixed \(C>0\),
\begin{equation}\label{eq:group}
 e^{C L_j^2}\!\!
 \sum_{\substack{J_j\subseteq\mathcal I_j\\|J_j|>K_j}}
 \prod_{i\in J_j} C v_i x_i^2
 \le e^{-K_j+(C+eC)L_j^2}\le e^{-c\eta(L_j^2+1+j)} .
\end{equation}
Insert \(e^{|J_j|-K_j}\) and sum all subsets. Each forced site costs
at most \(C v_i x_i^2\) and the remaining factors are bounded by
Cauchy--Schwarz. After division by the full group bound
\(e^{-cL_j^2d^2}\), the error is still at most \(e^{-c'\eta(1+j)}\).
In the tensor product the relative error, measured against the product
of the bounds, is at most \(\prod_j(1+e^{-c'\eta(1+j)})-1=o(1)\).
Pairing now with \(F\) proves \eqref{eq:diag} without a factorization
assumption on the word weights.

\subsection{The diagonal and its higher harmonics}

Write \(Z(s)=K_{D^0}(s,s)\). On the diagonal the absolute coefficients
form the product distribution \(\nu_s\) with failure probabilities
\[
 \nu_{i,s}=\frac{2v_i(\cosh x_i-\cos(x_i s))}{\mathcal C_i}
 =v_i x_i^2(1+s^2+O(\delta^2))
\]
on compact intervals. The probability identity holds on the entire
real line, so \(\|Z\|_\infty\le1+o(1)\). For bounded \(s,y\),
\begin{equation}\label{eq:realgauss}
 K_{D^0}^g(s+y/L,s-y/L)=e^{-2y^2}Z(s)+o(1).
\end{equation}
Indeed the ratios of the success and failure factors to their diagonal
values are respectively
\[
 1-\frac{2v_i e^{ix_i s}(1-C_d)}{a_i(s)^2},\qquad
 1-\frac{1-C_d}{\cosh x_i-C_s}.
\]
Under \(\nu_s\), \(N_A/L^2=1+s^2+o_{\Pr}(1)\) since the variance is
at most the mean, and \(\sum_{i\in A}v_i x_i^2/L^2\le
\delta^2 N_A/(4L^2)=o_{\Pr}(1)\). With \(d=y/L\), the two products
over successes and failures each tend in probability to \(e^{-y^2}\);
their moduli are bounded by \(e^{Cy^2}\) and 1. Use
\eqref{eq:truncate} and \eqref{eq:diag} to obtain \eqref{eq:realgauss}.

Let \(\tau_i=2\arg a_i(s)\) continuously from zero. Factoring out the
success phases in \eqref{eq:kernel} gives
\[
 Z(s)= e^{i(\sum_i\tau_i-bs)}
 \mathbb E_{\nu_s}\!\left[(-1)^{N_A} D_A^0
    \exp\left(i\sum_{i\in A}(x_i s-\tau_i)\right)\right].
\]
On compact sets
\(\tau_i=2p_i x_i s-v_i\alpha_i x_i^3 s^3/3+O(v_i\alpha_i x_i^5)\),
by the phase derivative in Section~\ref{sub:word3}. The random phase
has mean \(Rs(1+s^2)+O(R\delta^2)\) and variance at most
\(C\sum v_i\alpha_i^2 x_i^4\le C\delta R=o(1)\). Hence
\begin{equation}\label{eq:osc}
 Z(s)=e^{iR\Omega(s)}g(s)+o(1),\quad
 \Omega(s)=2s^3/3,\quad g(s)=\mathbb E_{\nu_s}(-1)^{N_A}D_A^0,
\end{equation}
uniformly on compact sets, with \(g\) real and \(|g|\le1+o(1)\).

We show that every weak-star limit \(A_1\) of \(Z\) satisfies
\begin{equation}\label{eq:first}
 |A_1(s)|\le1/2\quad\text{almost everywhere}.
\end{equation}
For an integer \(m\ge2\), choose smooth compactly supported
\(\psi_j\) away from zero and set
\(\phi_j(u)=\psi_j(u)e^{i(m-1)R\Omega(u)/2}\).
The functions \(f_j=\widehat\phi_j\) have uniformly bounded \(H^2\)
norms by Plancherel. For \(X\le2\) they and their first two derivatives
are \(O_N((R+|X|)^{-N})\) by integration by parts, since
\((m-1)Ru^2-X\gg R+|X|\) on the supports. Cut them off smoothly to
zero on \(X\le1\), retaining them on \(X\ge2\). The product estimate
in \eqref{eq:schwartz} costs \(o(1)\) for this change after multiplication
by \(L\).

At each admissible \(J\) the two resulting tests evaluated at
\(b_J-Y_{-J}\) give transformed polynomials whose product has matching
mean. Replacing \(D\) by \(D^0\) loses only words with \(W_{A'}>Q/2\)
or \(N_{A'}>N_*/2\). Under either law a single forced site is still
permitted in \eqref{eq:cond} since \(x_i\le2\). For either cutoff
function \(f\) we obtain
\[
 \frac{L}{\pi_0}\mathbb E
 \left[(W_{A'}/Q+N_{A'}/N_*)|P_{f(b_J-\,\cdot\,)}|^2\right]
 \ll 2R/Q+L^2/N_*=o(1).
\]
Indeed the first difference divided by \(x_i\) is an average of
translates of \(f'\), to which the unit-interval estimate applies.
Cauchy--Schwarz and \(\sum_{J\ {\rm admissible}}\rho(J)\le1\) now give
\(L\iint K_{D^0}^g\phi_1\phi_2=o(1)\).
On the other hand, by \eqref{eq:diag}--\eqref{eq:realgauss},
\(du\,dv=2\,ds\,dd\) and \(R/L\to0\), the same integral with its
factor \(L\) is
\[
 2\sqrt{\pi/2}\int Z(s)e^{i(m-1)R\Omega(s)}\psi_1(s)\psi_2(s)\,ds+o(1).
\]
Take \(\psi_2=1\) on the support of \(\psi_1\). By \eqref{eq:osc}
and reality, all modulations \(e^{imR\Omega}g\), \(|m|\ge2\), tend
weakly to zero away from zero. Apply the translated Fej\'er kernel
argument of Section~\ref{sub:harmonics} to \(g\) and its central
and first modes. The kernel alone has weak limit one because
\(\Omega'>0\) there. This gives \eqref{eq:first}; the omitted point is
null. We have used no spectral assertion about the truncated diagonal.

\subsection{Damped squares and the residue identity}

Fix a sufficiently small \(a>0\). All table limits in what follows
precede \(a\downarrow0\); write \(o_a(1)\) for a quantity tending
to zero with \(a\) fixed. Take a smooth probability density \(\psi\)
supported on \([a,2a]\) and put
\[
 \begin{gathered}
 \chi(u)=\int e^{iuy}\psi(y)\,dy,\qquad
 f_k=\psi*\left[1_{\{X\ge0\}}(1+a)^k e^{-aX}X^k/k!\right],\\
 V_{J,k}=P_{f_k(b_J-\,\cdot\,)},\quad
 T_k(F)=\sum_{J\ {\rm admissible}}(-1)^{N_J}\rho(J)
 \frac{\mathbb E_{\pi_{-J}}F_{J\cup A'}V_{J,k}(A')^2}
      {\pi_{-J}(\varnothing)},\quad
 S_k(F)=\sum_{\ell\ge k}T_\ell(F).
 \end{gathered}
\]
These series converge absolutely for each finite table by the factorial
denominator. In particular \(T_k(D)=0\) by \eqref{eq:cond}.
The estimate needed for the bounded diagonal is
\begin{equation}\label{eq:desired}
 L S_0(D^0)=o_a(1).
\end{equation}
The norms of the individual squares preclude simply discarding the
same words at all orders.

For \(u=s+d,\ v=s-d\) define
\[
 \begin{gathered}
 D_c=(a-iu)(a-iv)=(a-is)^2+d^2,\qquad
 G=(1+a)^2/D_c,\quad P=1/(D_c-(1+a)^2),\\
 d_a=\sqrt{1+2a},\qquad q=q(d)=\sqrt{(1+a)^2-d^2}-a\quad (|d|\le d_a),\\
 B_F(s,d)=\chi(s+d)\chi(s-d)K_F^g(s+d,s-d).
 \end{gathered}
\]
The exact identity is
\begin{equation}\label{eq:residue}
 \frac{(2\pi)^2}{2}S_k(F)
 =\iint_{\R^2}P G^k B_F(s,d)\,ds\,dd
    +\pi\int_{-d_a}^{d_a}\frac{B_F(iq,d)}{q+a}\,dd .
\end{equation}
For inversion with \(e^{-iuX}\), the multiplier of \(f_k\) is
\(\chi(u)(1+a)^k/(a-iu)^{k+1}\).
Take both variables at height 2. There \(|G|\le((1+a)/(2+a))^2<1\);
summing from \(k\) gives \(P G^k\). The two vectors in
\eqref{eq:expand} produce \(B_F\) and the Jacobian is 2.
At each fixed table the kernel is bounded on the closed strip, and
\(\chi\) decreases rapidly there.

Move the \(s\)-line down to the real axis. The poles of \(G\) lie
below it. For \(|d|<d_a\) the only pole crossed is \(s=iq\), where
\[
 G=1,\qquad \operatorname{Res}_{s=iq}P=\frac{i}{2(q+a)}.
\]
For \(|d|>d_a\) both roots lie below the axis. The upper integral
from left to right equals the lower integral minus \(2\pi i\) times
the residue, giving \(+\pi/(q+a)\) in \eqref{eq:residue}. At the
two real zeros \((0,\pm d_a)\), the absolute Jacobian of the real and
imaginary parts of the denominator is \(4a d_a>0\). Thus the inverse
is locally integrable in the plane. One moves the line for each
\(d\ne\pm d_a\) and then integrates; no principal value is involved.
Setting \(a=0\) beforehand would lose this transversality.

\subsection{The empty word and the complex Gaussian}

Let \(E(iq,d)\) be the coefficient of \(F_\varnothing\) in
\eqref{eq:kernel} at \(s=iq\). It is unchanged by restriction to
admissible \(J\), and
\[
 E(iq,d)=e^{bq}\prod_i\frac{|a_i(iq+d)|^2}{\mathcal C_i}>0.
\]
At the center use
\(\mathcal C_i=(1-p_i+p_i e^{x_i})(1-p_i+p_i e^{-x_i})\).
The expansion of \(\mathcal L\) in \eqref{mod:4} gives
\(\log E(i,0)=2R/3+O(R\delta^2)\).
Subtracting the central logarithm yields
\[
 \log\frac{E(iq,d)}{E(i,0)}
 = R(q-1)+L^2(q^2-1-d^2)+O(\delta L^2d^2).
\]
Indeed expand \(2\Re\log(1-p_i+p_i e^{x_i(-q+id)})\) through order
two. Its higher-order remainder and its first two derivatives with
respect to the independent variables \(q,d\) are \(O(v_i x_i^3)\);
the second derivative of \(\log(1-p_i+p_i e^z)\) is
\(v_i e^z/(1-p_i+p_i e^z)^2\). Compare first at fixed \(q\) using
evenness in \(d\), then use \(1-q=d^2/(1+q+2a)\).
This avoids differentiating \(q(d)\) at the endpoints. It follows that
\begin{align}
 E(iq,d)&\le C e^{2R/3-cL^2d^2},\label{eq:complexgauss}\\
 e^{-2R/3}E(iq(y/L),y/L)&\longrightarrow e^{-(1+1/(1+a))y^2}.
 \label{eq:central}
\end{align}
Here \(q=1-d^2/(2(1+a))+O(d^4)\) near zero and \(R/L^2=o(1)\).

At a failure the numerator is
\[
 2v_i e^{-qx_i}\big(\cosh(qx_i)-\cos(dx_i)-\cosh x_i+1\big).
\]
Since \(q^2+d^2-1=2a(1-q)\), comparison as above, now to order four,
bounds its modulus relative to the success numerator by
\(C(a+\delta^2)v_i x_i^2 d^2\). The success numerator is uniformly
bounded away from zero. Using \([F_A]\) to extract linear coefficients,
we obtain
\begin{equation}\label{eq:resmass}
 \sum_A e^{N_A}|[F_A]K_F^g(iq+d,iq-d)|
 \le (1+\varepsilon_n) E(iq,d)\exp(C(a+\delta^2)L^2d^2),
 \quad \varepsilon_n=o(1).
\end{equation}
In fact, after division by the empty-word coefficient within each
group, the full vector has weighted norm at most
\(\exp(C(a+\delta^2)L_j^2 d^2)\). For the discarded terms fix
\(J_j\) first. A forced site costs \(C v_i x_i^2\), each free site
at most \(1+C v_i x_i^2\). Apply \eqref{eq:group} and take tensor
products as in \eqref{eq:diag}. The empty-word coefficient itself
comes only from \(J=\varnothing\); subtract exactly \(E(iq,d)\)
from the bound when restricting to nonempty words.

The constants in these estimates are absolute for \(0<a\le a_0\),
with \(a_0\) small enough that \(C(a+\delta^2)\le c/2\) eventually
in \eqref{eq:complexgauss}--\eqref{eq:resmass}. We will also use
\begin{equation}\label{eq:arcsine}
 \int_{-d_a}^{d_a}\frac{dd}{q+a}
 \le\int_{-(1+a)}^{1+a}\frac{dd}{\sqrt{(1+a)^2-d^2}}=\pi .
\end{equation}

\subsection{The cost of each square}

Choose a large absolute \(C_1\) and let \(K_*=\lceil C_1L^2\rceil\).
We first prove
\begin{equation}\label{eq:squares}
 L\sum_{k<K_*}|T_k(D^k)|=o_a(1),\qquad
 L|S_{K_*}(D^{K_*})|=o_a(1).
\end{equation}
For the second assertion use \(X^\ell/\ell!\le e^{4X}/4^\ell\)
on \(X\ge0\), whence
\(|f_\ell(X)|\le((1+a)/4)^\ell e^{4X}\).
Since \(b_J-\lambda_{-J}\le R/2\) and
\(\log\mathbb E e^{-8x_i(X_i-p_i)}\le C v_i x_i^2\),
the unforced isometry and \eqref{eq:truncate} give
\[
 L|S_{K_*}(D^{K_*})|
 \le C L e^{4R+C L^2+O_{C_1}(\delta^2K_*)}
    ((1+a)/4)^{2K_*}=o(1)
\]
on fixing \(C_1\) sufficiently large before taking the table limit.

For \(k<K_*\), subtract \(T_k(D)=0\). It suffices to bound the square
on the discarded words under both laws since \(|D_A|\le1+\mu(A)/\pi(A)\).
At admissible \(J\) these words have
\[
 W_{A'}>Q/2+8\delta k\qquad\text{or}\qquad N_{A'}>N_*/2.
\]
With \(m=k+1\) the elementary symmetric function
\(e_m(w_i X_i)\) on the first event is at least \((Q/2)^m/m!\):
in ordered sampling without replacement each stage has lost at most
\(2\delta k\) of the original weight. On the second event
\(e_m(X_i)\ge(N_*/4)^m/m!\), since \(k/N_*\to0\) uniformly.

To leave sufficient budget for the \(m\) forced sites, decompose
\(f_k=g_k+r_k\) as follows. If \(m\delta\le a\), take \(g_k=f_k\),
\(r_k=0\). Otherwise \(k\to\infty\) uniformly in this range. Choose
a small absolute \(c_*>0\) with \(2e(1+a_0)c_*<1/2\). Convolve
\(1_{[c_*k,\infty)}\) with \(m+2\) uniform probabilities on
\([0,c_*k/(m+2)]\) to obtain \(\zeta\). Take
\(g_k=\zeta f_k,\ r_k=(1-\zeta)f_k\), supported respectively in
\(X\ge c_*k\) and \(a\le X\le2c_*k\). In both cases
\begin{equation}\label{eq:derivative}
 \|g_k^{(m)}\|_{H^1}\le C_a^{k+1},\qquad
 \|r_k\|_{H^1}\le C_a e^{-ck}.
\end{equation}
For \(j\le k+1\) the \(j\)-th distributional derivative of
\(1_{\{X\ge0\}}e^{-aX}X^k/k!\) has total variation at most
\(2^j a^{j-k-1}\) by Leibniz' rule, including the atom at the highest
order. Convolution with \(\psi,\psi'\) supplies the \(H^1\) bound.
Each derivative of \(\zeta\) uses a different uniform kernel, giving
the bound \([2(m+2)/(c_*k)]^j\le C_*^j\) through order \(m+1\).
The product rule therefore costs only an exponential. On the low part
use \(k!\ge(k/e)^k\); the input to the convolution is at most
\([2e(1+a)c_*]^k\), and the derivative can be placed on \(\psi\).
The factor \(O(\sqrt k)\) from the support is absorbed in the exponential.

For every \(m\)-set \(T\) in the complement, use \eqref{eq:cond}.
In the first case \(x(T)\le a\), in the second
\(x(T)\le m\delta\le2c_*k\) eventually. Removing \(J,T\) loses at most
\(C(\eta+C_1)\delta^2 L^2=o(L^2)\) in variance. Mixed differences are
averages of translates of the derivative times \(\prod_{i\in T}x_i\).
The unit-interval bound and \eqref{eq:derivative} now give, under
both laws,
\[
 \frac L{\pi_0}\mathbb E X_T |P_{g_k(b_J-\,\cdot\,)}|^2
 \le C_a^{k+1}\prod_{i\in T}v_i x_i^2 .
\]
Summing with the two elementary symmetric weights cancels their
factorials, by \(e_m(y)\le(\sum y_i)^m/m!\) for nonnegative entries.
The unforced square suffices for \(r_k\). Using
\(|P_{g+r}|^2\le2|P_g|^2+2|P_r|^2\), we find
\[
 L|T_k(D^k)|\le C_a^{k+1}
 \big[(4R/Q)^m+(4L^2/N_*)^m\big]+C_a e^{-2ck}1_{\{m\delta>a\}}.
\]
The first terms sum geometrically with ratio \(O_a(1/\eta)\); the
second start at indices tending to infinity. This proves \eqref{eq:squares}.

\subsection{Moving the truncation}

Set \(H_k=D^k-D^{k-1}\). In \(S_k=T_k+S_{k+1}\) replace the argument
\(D^k\) of \(S_{k+1}\) by \(D^{k+1}-H_{k+1}\). Telescoping gives
\begin{equation}\label{eq:telescope}
 S_0(D^0)=\sum_{k<K_*}T_k(D^k)+S_{K_*}(D^{K_*})
    -\sum_{k=1}^{K_*}S_k(H_k).
\end{equation}
The last sum includes the change at \(K_*\).
We prove \(L\sum_{k=1}^{K_*}|S_k(H_k)|=o_a(1)\) using
\eqref{eq:residue}. On the support of \(H_k\),
\(W_A>Q+8\delta(k-1)\), and
\(\|H_k\|_\infty\le C e^{C_{C_1}\delta^2 k}\).

\paragraph{Residues.}
As \(W_A\le2\delta N_A\), removing the weight in \eqref{eq:resmass}
gains \(e^{-Q/(2\delta)-4(k-1)}\). Here \(G=1\).
Use the Gaussian estimate at the center and \eqref{eq:arcsine} for
\(|d|\ge1/2\). After multiplication by \(L\) the contribution is at most
\[
 C\exp\{2R/3-Q/(2\delta)-4(k-1)+O_{C_1}(\delta^2 k)\}.
\]
Its sum tends to zero.

\paragraph{Compact real sets.}
On a fixed compact set insert \(e^{\Lambda W_A/\delta}\) in
\eqref{eq:expand}, for fixed \(\Lambda>0\), and take absolute values
allowing all \(J\). The unweighted sum at one site is
\[
 \frac{|a_i(u)a_i(v)|+|l_i(u)l_i(v)|+\beta_i}{\mathcal C_i}\le1
\]
by Cauchy--Schwarz. Its increase is at most
\(C_{\rm comp}v_i x_i^2(e^{\Lambda w_i/\delta}-1)\).
Use \(w_i/\delta\le2\) and \(\sum v_i x_i^2w_i=2R\) to obtain
\begin{equation}\label{eq:tight}
 |K_{H_k}^g|
 \le\|H_k\|_\infty
 e^{-\Lambda Q/\delta-8\Lambda(k-1)+C_{\Lambda,{\rm comp}}R/\delta}.
\end{equation}
Take the geometric mean of \eqref{eq:tight} and \eqref{eq:diag}.
This halves the exponent in \eqref{eq:tight} and preserves a factor
\(e^{-c_{\rm comp}L^2d^2}\). In particular,
\[
 L\iint_{\rm comp}|P|e^{-c_{\rm comp}L^2d^2}\,ds\,dd
 =O_{a,{\rm comp}}(1),
\]
because \(P\) is bounded for \(|d|\le1/2\) and its two singularities
off this strip are integrable. Take
\(4\Lambda>\log((1+a)^2/a^2)+1\) to absorb \(|G|^k\) and the norm of
\(H_k\). For fixed \(a,\Lambda\) and compact set,
\(Q/R=C_0\eta\to\infty\) absorbs \(C_{\Lambda,{\rm comp}}\), so the
sum of the absolute contributions tends to zero.

\paragraph{The rest of the real plane.}
Use a smooth cutoff to the exterior of a square large enough that
\(|G|\le1/2\), possible since both denominator factors have modulus
at least \(a\). There \(P=G/((1+a)^2(1-G))\); each fixed derivative of
\(G\) is \(O_a(|G|)\). Thus the seminorm in \eqref{eq:schwartz} of
the cutoff times \(P G^k\chi(u)\chi(v)\) is
\(O_a((1+k)^C2^{-k})\). Together with \eqref{eq:truncate} this is a
summable majorant after multiplying the integral by \(L\). For each
fixed \(k\), use the same geometric mean of \eqref{eq:tight} and
\eqref{eq:diag} on every enlarged compact set, then
\eqref{eq:schwartz} to remove the farther Schwartz tail. Dominated
convergence, setting terms beyond \(K_*\) to zero, completes the bound
for the last sum of \eqref{eq:telescope}. With \eqref{eq:squares} this
proves \eqref{eq:desired}.

The transverse Gaussian is essential here. For example, take
\(x_i=n^{-2}\), with \(n^7\) sites of bias \(1/4\) and
\(m_n=2^{2^n}\) sites of bias \((1-m_n^{-2})/2\).
Put \(b=2\lambda+R\). Then \(R\sim3n/32\),
\(L^2\sim m_n/(4n^4)\) and \(\delta R\to0\). Every choice with
\(\eta\delta^2\to0\) gives \(Q/\delta=o(n^7)\), whereas
\(\log L\asymp2^n\). Thus \(L e^{-cQ/\delta}\to\infty\) for every
fixed \(c>0\).

\subsection{Evaluation and absorption}

Multiply \eqref{eq:residue} at \(k=0,F=D^0\) by \(L\). The left side
tends to zero by \eqref{eq:desired}. In the real integral use
\eqref{eq:diag} at the two integrable singularities, set \(d=y/L\) at
the center and apply \eqref{eq:realgauss}. Remove the smooth cutoff by
\eqref{eq:schwartz}, using \(\|Z\|_\infty\le1+o(1)\) on the diagonal.
The result for the real term is
\begin{equation}\label{eq:realterm}
 -\sqrt{\pi/2}\int_{\R}
 \frac{\chi(s)^2 Z(s)}{1+2a+s^2+2ias}\,ds+o_a(1).
\end{equation}
The empty-word residue, by \eqref{eq:central} and \eqref{eq:arcsine}, is
\begin{equation}\label{eq:emptyterm}
 (C(a)+o_a(1)) e^{2R/3}D_\varnothing,\qquad
 C(a)=\frac{\pi\chi(i)^2}{1+a}\sqrt{\frac{\pi}{1+1/(1+a)}} .
\end{equation}
Indeed \(\chi(iq+d)\chi(iq-d)=|\chi(iq+d)|^2\le1\), and \(q(0)=1\).
Since \(e^{-2a}\le\chi(i)\le e^{-a}\), we have
\(C(a)\to\pi\sqrt{\pi/2}\).

For the nonempty words use \eqref{eq:absorb} on the support of \(D^0\),
where \(e^{Cz_A}\le e^{N_A}\) eventually. Subtracting the empty word
in \eqref{eq:resmass} bounds the absolute residue contribution by
\begin{equation}\label{eq:nonempty}
 \begin{aligned}
 &C\mathcal M L\int_{-d_a}^{d_a} e^{-cL^2d^2}
 \frac{(1+\varepsilon_n)e^{C(a+\delta^2)L^2d^2}-1}{q+a}\,dd\\
 &\hspace{42mm}\le (C'a+o_a(1))\mathcal M .
 \end{aligned}
\end{equation}
For \(|d|\le1/2\) use \(e^r-1\le re^r\) and the absolute lower
bound on \(q+a\); elsewhere use \eqref{eq:arcsine}. In particular
\(C'\) is independent of small \(a\), since no derivatives of
\(\psi\) enter this bound.

We first prove that \(\mathcal M\) stays bounded. Otherwise take a
subsequence on which it tends to infinity and choose a maximizing
subproblem and law at each index. Rebalance as above:
\[
 \delta'\le\delta,\quad 1\le R'\le R,\quad
 \delta'R'\le\delta R\to0,\qquad (L')^2\ge R'/\delta'\to\infty .
\]
Bounded \(R'\) is impossible by \eqref{eq:cell} at the empty word.
Pass to \(R'\to\infty\) and repeat the estimates with a new slow
parameter \(\eta\) for this sequence. The union formula for successive
forced sets permits the original \(\mathcal M\) in \eqref{eq:absorb}.
Fix \(a>0\) so small that \(C'a<C(a)/2\). Divide the identity by
\(\mathcal M\). The left side and \eqref{eq:realterm} tend to zero.
The absolute value of \eqref{eq:emptyterm} tends to \(C(a)\) by
maximality, while \eqref{eq:nonempty} has upper limit below its half.
This contradiction proves \(\mathcal M=O(1)\).

Return to the original tables and take a subsequence
\(Z\rightharpoonup^* A_1\). For any cluster point of the signed
normalized deviation take the table limit first and then \(a\downarrow0\).
The bound \eqref{eq:nonempty} vanishes and the kernel in
\eqref{eq:realterm} is dominated in modulus by \(1/(1+s^2)\).
All cluster points therefore agree:
\[
 e^{2R/3}D_\varnothing\longrightarrow
 \int_{\R}\frac{A_1(s)}{\pi(1+s^2)}\,ds .
\]
By \eqref{eq:first} every such limit has modulus at most \(1/2\).
Choosing either extremizing law and using \eqref{tail:7} for the
reverse estimates proves Theorem~\ref{thm:relative}. \qed

\section{Both optimal sieve errors above the transition}\label{sec:final}

We return to the individual remainders \eqref{eq:individual}. The limit
\(z\to\infty\) at fixed \(\kappa,K,s_\kappa\) always comes first. In
particular a fixed band of positive length in the price variable has
a positive limiting intensity. This makes it possible to transfer the
exponential precision directly through factorial moments.

\begin{theorem}[Moderate deviations and relative asymptotics]\label{thm:errors}
Let \(q=s_\kappa-2\kappa\) and \(q/\kappa^{1/3}\to\infty\).
For each of \(E_\kappa=1-f_\kappa(s_\kappa)\) and
\(E_\kappa=F_\kappa(s_\kappa)-1\), if \(q/\kappa\to0\) then
\begin{equation}\label{eq:log}
 -\log E_\kappa=(2/\sqrt3+o(1))\,q^{3/2}/\sqrt\kappa .
\end{equation}
If \(q/\sqrt\kappa\to0\), the sharper conclusion is
\begin{equation}\label{eq:relative}
 \boxed{\displaystyle
 1-f_\kappa(s_\kappa)\sim F_\kappa(s_\kappa)-1
 \sim \frac12\exp\left(-\frac{2q^{3/2}}{\sqrt{3\kappa}}\right).}
\end{equation}
\end{theorem}

\begin{proof}
Let \(t=q/L_\kappa,\ R=t^{3/2}=\sqrt3 q^{3/2}/\sqrt\kappa\).
In both ranges \(R\to\infty,\ R=o(\kappa)\). Consider a table with
\(b_0\le1\), budget \(u=s_\kappa+O(1)\), \(D'=2\kappa+O(1)\) and
\((U')^3=\kappa/3+O(1)\). Its level \(t'=(u-D')/U'\) tends to
infinity, and \(\sqrt{t'}/U'\to0\). By the mean value theorem,
\begin{equation}\label{eq:precision}
 |(t')^{3/2}-R|\ll\sqrt{q/\kappa}+(q/\kappa)^{3/2}=o(1),
 \qquad
 \frac{b_0(t')^2}{U'}\le\frac{(q+O(1))^2}{\kappa/3+O(1)} .
\end{equation}
The last expression tends to zero in the second range. Theorems
\ref{thm:log} and \ref{thm:relative} therefore give the required
precision for the two table errors, with or without domination.

\emph{Polynomials on fixed bands.}
Put \(\Delta=\kappa^{-3}\), \(H=\kappa\log(1/\Delta)\).
Divide \((\Delta,1]\) into a finite number of positive-length bands
\((r_{j-1},r_j]\) of mesh at most \((1+H)^{-1}\), and set
\(\theta_j=\kappa\log(r_j/r_{j-1})>0\).
For \(c_p=\log p/\log z\) and \(p<z\), partial summation gives
\[
 \sum_{r_{j-1}<c_p\le r_j}g(p)\longrightarrow\theta_j,\qquad
 \sum_{r_{j-1}<c_p\le r_j}g(p)^2\longrightarrow0 .
\]
Here \(g(p)\to0\) by the jump estimate in Section~\ref{sub:sieve3}.
Rounding costs up to \(r_j\) gives
\[
 \lambda'=\sum_j r_j\theta_j=\kappa(1-\Delta)+O(1),\quad
 (W')^3=\sum_j r_j^3\theta_j=\kappa(1-\Delta^3)/3+O(1).
\]
The two errors are at most \(H/(1+H)\) and \(3H/(1+H)\), by integration
against \(\kappa\,dr/r\).

Use \(n\) independent bits in each group with bias \(\theta_j/n\)
and price \(r_j\), at budget \(u=s_\kappa-1\).
Then \(D_n=2\lambda'\) for large \(n\), \(U_n^3\to(W')^3\), and the
empty-word mass tends to \(e^{-H}\). As in Section~\ref{sub:sieve2},
finite linear programming duality for \emph{unrestricted} laws gives
optimal lower and upper polynomials. Symmetrize within groups and take
a common subsequence of coefficients in the basis
\[
 \prod_j\binom{N_j}{m_j},\qquad \sum_jr_jm_j\le u .
\]
To see compactness directly, each node of the fixed interpolation grid
\(\{0,\ldots,\lceil u/\Delta\rceil\}^J\), with \(J\) the number of bands,
has positive limiting probability. The lower polynomial has expected
absolute value at most twice the empty-word mass, and the upper one
at most one. Thus the grid values and hence the coefficients are bounded
at fixed dimension and level. Every fixed nonnegative integer vector
eventually belongs to the binomial grid, so the limiting polynomials obey
\(\Phi^-(N)\le1_{\{N=0\}}\le\Phi^+(N)\) on the whole orthant of integer
vectors.

For independent \(T_j\sim{\rm Pois}(\theta_j)\), factorial moments now give
\[
 \frac{\mathbb E\Phi^\pm(T)}{e^{-H}}=1\pm E^\pm,\qquad
 -\log E^\pm=(2/3+o(1))R\quad(q/\kappa\to0).
\]
In the narrower range \(q/\sqrt\kappa\to0\) we have
\(E^\pm=(1+o(1))e_t\). Indeed for each outer index choose \(n\)
on the converging subsequence so that the normalized means are within
\(e^{-2R}/\kappa\) of their limits and \(|U_n^3-(W')^3|\le1\).
Then \eqref{eq:precision} applies to the resulting sequence of tables,
and the approximation error is negligible in both ranges.

Now take \(N_j\) to be the actual count of failed primes in band \(j\).
Each Boolean coefficient of \(Q_b^\pm=\Phi^\pm(N)\) is the corresponding
group coefficient, since \(\binom{N_j}{m}\) sums the monomials on the
\(m\)-subsets once each. Thus the cost is at most \(u\), and the
coefficient bound is independent of \(z\). In the product reference
\(\mathbb E\binom{N_j}{m}\to\theta_j^m/m!\), since repeated indices
in a fixed power of \(\sum g(p)\) contribute \(o_z(1)\) by the sum of
squares. The reference mass \(a_b\) tends to \(e^{-H}\), so the inner
limits of \(\mathbb E Q_b^\pm/a_b\) are exactly the preceding ratios.
This argument uses no auxiliary intensity. With the conditional Poisson
construction in Section~\ref{sub:sieve2}, the factor \(e^\rho\) on
\emph{both} tests gives the same normalization; a loss \(1-e^{-\rho}\)
on the lower side could exceed the entire deviation.

\emph{Remainders and sharpness.}
Use the small-prime factors of \eqref{sieve:9}. Their total cost is
\(O(1/\kappa)\), and after division by \(V(z)\) the additive loss in
the inner limit is at most \(2\exp(-c\kappa^2\log\kappa+H)\).
The multiplicative loss is smaller still. These losses are negligible
even relative to \(e^{-2R}\). The combined cost is at most
\(s_\kappa-1/2\); the individual remainders, including that for 1, cost
at most
\[
 C_{\kappa,s_\kappa}z^{-1/2}\prod_{p<z}(1+g(p))/V(z)=o_z(1)
\]
in the normalized mean. We take this limit before comparing with \(e_t\).
This gives the upper estimates on both errors.

For the reverse estimates use the full list of primes below \(z\),
omitting sites with \(g(p)=0\). Section~\ref{sub:sieve4} gives
\(D_z=2\kappa+o_z(1)\), \(U_z^3=\kappa/3+o_z(1)\), \(b_0\le1\).
At budget \(s_\kappa\) take the two dominated competitors of the table
theorems. Once again \eqref{eq:precision} applies, since in taking inner
cluster values one may insist that both parameter errors are at most
one. Put mass \(y\mu(A)\) at \(\prod_{p\in A}p\). At \(d\le y\) the
remainders vanish; at \(d>y\) their absolute values are at most
\(yg(d)\le K(d)\). The normalized sifted weights are exactly the target
ratios. This proves both estimates.
\end{proof}

\subsection{Relative comparison and the square-root boundary}

For an independent family of exponential spaces write \(D_e,L_e,\epsilon_e\)
for the quantities in Section~\ref{sec:rates}. At the same scaled excess
\(t\to\infty\), if \(\epsilon_e^2t^{5/2}\to0\), then \eqref{outer:3} gives
\[
 E(D_e+L_et)\sim e_t .
\]
Under their respective hypotheses, dividing either table error
in Theorem~\ref{thm:relative} or either sieve error in \eqref{eq:relative}
by this evaluation norm gives a ratio tending to one. A shift
\(o(t^{-1/2})\) in one level is harmless; a shift \(c/\sqrt t\)
multiplies its leading term by \(e^{-c}\).

At \(q/\sqrt\kappa\to c>0\) the variance estimate used to prove
\eqref{eq:osc} no longer gives concentration. On the full prime
table, at fixed real frequency \(s_0\ne0\), it has variance
\[
 \operatorname{Var}_{\nu_{s_0}}\sum_{i\in A}(x_i s_0-\tau_i)
 =s_0^2(1+s_0^2)(1+O_{s_0}(\delta^2))
    \sum_i v_i\alpha_i^2 x_i^4.
\]
This follows from the single-site probabilities and
\(x_i s_0-\tau_i=\alpha_i x_i s_0(1+O_{s_0}(\delta^2))\).
Partial summation on the sites below half gives
\(\sum v_i\alpha_i^2 c_i^4\to\kappa/4\) and \(h^2\to3q/\kappa\)
in the inner limit. For fixed large \(\kappa\) the variance itself
has an inner limit: after division by \(g(p)c_p\) the single-site
expression extends continuously to zero probability and zero cost.
Remove a finite initial set, use \(g(p)\to0\) and apply the weak limit
\(\sum g(p)c_p\delta_{c_p}\Rightarrow\kappa\,dr\) on \([0,1]\).
Since \(\limsup_z\delta^2\le3q/\kappa\), the iterated limit is
\[
 \frac94 c^2s_0^2(1+s_0^2)>0 .
\]
The logarithmic law \eqref{eq:log} still applies. The relative leading
term at this boundary remains open.

\clearpage
\phantomsection
\end{document}